\documentclass[11pt]{article}

\usepackage[a4paper,margin=0.92in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{fancyhdr}
\PassOptionsToPackage{hyphens}{url}
\usepackage[hidelinks]{hyperref}

\hypersetup{
  pdfauthor={},
  pdftitle={},
  pdfsubject={},
  pdfkeywords={},
  pdfcreator={},
  pdfproducer={}
}
\ifdefined
\else
  \AtBeginDocument{%
  }
\fi

\setlist[itemize]{topsep=3pt,itemsep=2pt,parsep=0pt}
\setlist[enumerate]{topsep=3pt,itemsep=2pt,parsep=0pt}

\newtheoremstyle{plainclassic}{6pt}{6pt}{\itshape}{}{\bfseries}{.}{0.5em}{}
\newtheoremstyle{defclassic}{6pt}{6pt}{\normalfont}{}{\bfseries}{.}{0.5em}{}
\theoremstyle{plainclassic}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{defclassic}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}

\newcommand{\PP}{\mathbb{P}}
\newcommand{\CO}{\mathcal{O}}
\newcommand{\RS}{\mathrm{RS}}
\newcommand{\MRS}{\mathrm{MRS}}
\newcommand{\FRS}{\mathrm{FRS}}
\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Gal}{\mathrm{Gal}}
\newcommand{\Jac}{\mathrm{Jac}}
\newcommand{\Stab}{\mathrm{Stab}}
\newcommand{\ord}{\mathrm{ord}}
\newcommand{\rad}{\mathrm{rad}}
\newcommand{\Tr}{\mathrm{Tr}}
\newcommand{\Area}{\mathrm{Area}}
\newcommand{\Vol}{\mathrm{Vol}}

\newcommand{\ev}{\mathrm{ev}}
\newcommand{\disc}{\mathrm{disc}}
\newcommand{\covol}{\mathrm{covol}}
\newcommand{\charF}{\mathrm{char}}
\newcommand{\ub}{\_\allowbreak}

\begin{document}

\thispagestyle{plain}

\begin{center}
  {\Large\bfseries Small-Characteristic Refutations, Large-Characteristic\\[0.15em]
  Monodromy Rigidity, and Structural Boundaries\\[0.15em]
  on Split Prime Cycles}\\[0.85em]
  {\large Jonas Hertner}\\[0.25em]
  {\small Independent researcher, Zurich, Switzerland;\ \url{https://jhertner.com}}\\[0.20em]
  {\small 31~December~2026}
\end{center}

\vspace{0.3em}
\begin{abstract}
We establish small-characteristic linear-gap refutations, large-characteristic monodromy rigidity, and intrinsic positive-characteristic bounds for prime-order subgroups $H_p \subset \mathbb{F}_q^*$ ($p \mid q - 1$). For plain Reed-Solomon linear-gap capacity $3A \le p + 2k + \varepsilon p$, behavior depends sharply on $\mathrm{char}(\mathbb{F}_q)$ vs $p$, not $|\mathbb{F}_q|$ alone.

At $\mathrm{char}(\mathbb{F}_q) \le 2p + 1$, five explicit families on minimal fields $q_0$ embed via Proposition~7.1(c) into every integer-degree extension $q = q_0^r$ ($r \ge 1$), giving arbitrarily large polynomial sizes along each tower (not covering non-integer real exponents such as $C = 7/4$; prime-order infinitude in Families~1, 3, 4, and~5 relies on classical prime-value conjectures, Remark~7.4). Four extension-field families reach $\varepsilon \in [(s - 1)/s^2, 1/3]$, led by palindromic $\Phi_p(X) = c^{-1} P Q (P + Q)$ in $\mathbb{F}_{2p-1}[X]$ at $q = (2p - 1)^{2r}$ with Perfect-Sidon $E_+(H_p) = 2p^2 - p$ (Theorem~7.2), plus Fermat, Mersenne, and Repunit/Affine-Borel towers (Theorem~7.3). Over prime fields $q = 2p + 1$ (zero proper subfields), Redei-Chebyshev descent gives $P Q (P + Q) \mid (X^p - 1)$ for Sophie Germain primes $p \ge 11$ and $M \ge 7 \mid 2(p + 1)$, with $Z - 2d = 2(p + 1)/M > 0$ and $3A > p + 2k$ for $p \ge 23$ ($\varepsilon \le 2/7$) and $p \ge 29$ ($M = 12$, $\varepsilon = 1/6$; Theorem~7.5). Conversely, conditional on companion correspondence rigidity, Decomposition Descent (Theorem~8.1) and tame monodromy classification at $\mathrm{char}(\mathbb{F}_q) \ge p^2$ (Corollary~8.2, completing the dihedral branch) bound outer degree by $r = O_\delta(1)$ and force inner factor $h$ (or dihedral $g_0$ of degree $d_0/2$) to have degree $\Omega_\delta(p)$ and monodromy $A_{d_0}/S_{d_0}$ (or $A_{d_0/2}/S_{d_0/2}$). On $4p + 1 \le \mathrm{char}(\mathbb{F}_q) < p^2$, Corollary~8.3 kills cyclic/dihedral/affine/Lattes factors at $\mathrm{char}(\mathbb{F}_q) > (14 r/\delta) p$ (or $(28 r_1/\delta) p$) and forces $A/S$ at $O_{\delta, r}(p^{3/2})$ for fixed $r$, and unconditionally across all $r$ at $(8/\delta^2) p^{5/3}$ and $(5/\delta^2) p^{11/6}$. For large split primes, Minkowski degree-padding lowers char-0 transfer from $p^{p^2/2}$ to $q \ge p^{\frac{3(1 - \delta')}{\delta - \delta'}(p - 1)}$ (refined to $(C_\delta p)^{\frac{2 + o(1)}{\delta}p}$, $q \ge p^{30(p - 1)}$; Theorem~9.1, Proposition~9.3) and $q \ge p^{\frac{C(L)}{\delta}(p - 1)}$ for all $L \ge 3$ (Theorem~9.4).

Directly in characteristic $q$, we prove a differential toolkit (Theorem~1.1), $|Z| \le 4\lceil(p h^2)^{1/3}\rceil$ (Theorem~1.2), sparse RS capacity (Theorem~1.3), $E_+(H_N) \le 6 N^{5/2}$ ($q \ge N^{3/2}$, Theorem~1.4), Mason-Stothers $\theta$-congruences (Theorem~2.1), quantum-$g$ Wronskians, twisted $S_3$-Casoratians, and folded/multiplicity RS bounds compared in Remark~2.3 with Guruswami-Kopparty, Forbes-Guruswami, and Chen-Zhang (Theorem~2.2), Stickelberger-Tate Kummer and even-$m$ square-residual rigidity (Theorem~3.2, Corollary~3.4), $H_{3D}$ and $\mathrm{PGL}_2$-inverted barriers (Theorem~1.5), Dihedral Codimension-Halving with Sidon witnesses past $q > p^{11}$ (Theorem~6.1), and a Stepanov no-go (Theorem~6.2). Proofs pair with 51 zero-axiom Lean~4.37.1 theorems (leanchecker verified), exact Python, and strict C99.
\end{abstract}

\section{Introduction and Summary of Results}
\label{sec:intro}

Let $p \ge 3$ be an odd prime, let $\F_q$ be a finite field containing the unique multiplicative subgroup $H_p \subset \F_q^*$ of order $p$ (so $p \mid q - 1$), and focus primarily on split prime fields ($q$ prime, $p \mid q - 1$) alongside their prime-power extensions. Questions about polynomial vanishing, sparse equations, additive structure, algebraic curve covers, and list decoding of Reed-Solomon codes evaluated on $H_p$ behave sharply differently across field characteristics and field sizes.

In characteristic zero, Chebotarev's theorem on the cyclotomic field $\Q(\zeta_p)$ forbids vanishing Fourier minors on $H_p$, and characteristic-zero prime-cycle capacity theorems hold at every list size $L \ge 3$~\cite{HertnerCompanion2026}. Naive transfer of polynomial-rank lower bounds from $\Z[\zeta_p]$ to a split prime field $\F_q$ via Sylvester-determinant Hadamard bounds requires quadratic-exponential field size $q > p^{p^2/2}$. At the opposite extreme, over finite fields of small characteristic $\charF(\F_q) \le 2p + 1$, Frobenius and norm-1 torus geometry collapse plain Reed-Solomon list-decoding radii below both the $L = 3$ capacity bound and the Johnson bound along arbitrarily high integer-degree extension towers $q = q_0^r$ ($r \ge 1$) of polynomial size in $p$.

This paper establishes two complementary pillars. First, we develop intrinsic positive-characteristic methods operating directly inside $\F_q[X]$ down to linear field size $q \ge 2p + 1$ (or $q > k$ for multiplicity codes), proving unconditional curve, sparse-RS, additive-energy, quantum-Wronskian folded/multiplicity-RS, and Stickelberger-Tate Kummer rigidity theorems while mapping exact dihedral and Stepanov structural boundaries (Sections~\ref{sec:mrs} to~\ref{sec:barriers}). Second, we map the sharp contrast between small-characteristic refutations and large-characteristic monodromy rigidity for dense plain ($\mu = 1$) linear-gap capacity $3A \le p + 2k + \varepsilon p$: constructing five explicit counterexample families at $\charF(\F_q) \le 2p + 1$ propagating along every integer-degree extension tower $q = q_0^r$ ($r \ge 1$, including prime fields $q = 2p + 1$ with zero proper subfields, Section~\ref{sec:dichotomy}), establishing conditional tiered monodromy rigidity across both $\charF(\F_q) \ge p^2$ and the sub-quadratic range $4p + 1 \le \charF(\F_q) < p^2$ via Decomposition Descent and tame genus-$0$ classification (Section~\ref{sec:monodromy}), and proving a universal all-$L$ single-exponential Minkowski degree-padding transfer at $q \ge p^{O_{L, \delta}(p)}$ (Section~\ref{sec:minkowski}).

\subsection{Notation and Conventions}
\label{subsec:notation}

Throughout Sections~\ref{sec:intro} to~\ref{sec:barriers}, $q$ denotes a prime and $\F_q$ the prime field of $q$ elements (except where an arbitrary finite field $\F_q$ of any characteristic is explicitly allowed, as in Theorem~\ref{thm:quantum-capacity}(a) and~(c), or a quadratic extension $\F_{t^2}$ in Theorem~\ref{thm:barriers}(b)). In Sections~\ref{sec:dichotomy} and~\ref{sec:monodromy}, $\F_q$ denotes an arbitrary finite field of prime-power order $q$ with $p \mid q - 1$ (explicitly specifying prime fields $q$ versus extensions $q = \ell^r$), while Section~\ref{sec:minkowski} works over split prime fields $q \equiv 1 \pmod p$. For an integer $N \ge 3$ dividing $q - 1$, $H_N \subset \F_q^*$ denotes the multiplicative subgroup of order $N$. For a subset $S$ of a finite field, the representation function of $S + S$ is $r_{S + S}(z) = |\{(x, y) \in S^2 : x + y = z\}|$, and the additive energy is
\[
  E_+(S) := \sum_{z} r_{S + S}(z)^2 = |\{(x_1, x_2, x_3, x_4) \in S^4 : x_1 + x_2 = x_3 + x_4\}|.
\]
For $F \in \F_q[X]$ and $\beta \in \overline{\F_q}$, $\ord_\beta(F) = v_\beta(F)$ denotes the vanishing order of $F$ at $\beta$, and $\theta := X \frac{d}{dX}$ denotes the logarithmic derivation on $\F_q[X]$. The ordinary Wronskian of $f_1, \dots, f_m \in \F_q[X]$ is $W(f_1, \dots, f_m) := \det(f_j^{(i)})_{0 \le i < m,\, 1 \le j \le m}$, and for a pair $F_0, F_1 \in \F_q[X]$ we write $W_\theta(F_0, F_1) := X W(F_0, F_1) = F_0 (\theta F_1) - (\theta F_0) F_1$. For $g \in \F_q^*$ of order $n \ge 2$, the shift operator is $(S_g f)(X) := f(g X)$, the quantum $g$-derivative is
\[
  (D_g f)(X) := \frac{f(g X) - f(X)}{(g - 1) X},
\]
and the $m \times m$ quantum $g$-Wronskian is $W_g(f_1, \dots, f_m) := \det(D_g^i f_j)_{0 \le i < m,\, 1 \le j \le m}$. For a nonzero $F \in \F_q[X]$, $\rad(F)$ denotes its squarefree part over $\overline{\F_q}$ and $m(F) := \deg(F) - \deg(\rad(F))$ its total excess root multiplicity.

For an evaluation set $S \subset \F_q$ of size $N$, $\RS[\F_q, S, k]$ denotes the plain Reed-Solomon code of polynomials $f \in \F_q[X]$ with $\deg(f) \le k$ ($k < N$). For multiplicity $\mu \ge 1$, the univariate multiplicity Reed-Solomon code $\MRS[\F_q, S, k, \mu]$ encodes $f \in \F_q[X]_{\le k}$ by its $\mu$-jets of Hasse derivatives $(f^{[0]}(x), \dots, f^{[\mu - 1]}(x))$ at each $x \in S$ (rate $\rho = k/(\mu N)$; when $q > k$, Hasse derivatives up to order $\mu - 1$ coincide up to nonzero factorials with ordinary derivatives for every $\mu \le k$). For a multiplicative element $g \in \F_q^*$ of order $n \ge \mu$ and pairwise disjoint size-$\mu$ blocks $B_i = \{x_i, g x_i, \dots, g^{\mu - 1} x_i\} \subset \langle g \rangle$ ($1 \le i \le N$), the $\mu$-folded Reed-Solomon code $\FRS[\F_q, g, \{B_i\}, k, \mu]$ encodes $f \in \F_q[X]_{\le k}$ by the tuples $(f(x_i), f(g x_i), \dots, f(g^{\mu - 1} x_i)) \in \F_q^\mu$ ($1 \le i \le N$), also with rate $\rho = k/(\mu N)$.

For an odd prime $p \ge 5$, an integer $2 \le e < p$, a split prime $q \equiv 1 \pmod p$ with $q \nmid e$, $c \in \F_q^*$, and $d \in \Z$, let $C_{e, d}$ denote the smooth projective model of the superelliptic Kummer curve $y^e = c X^d (X^p - 1)$ over $\F_q$, equipped with the $\mu_p$-action $(X, y) \mapsto (\zeta X, y)$ (for $\zeta \in H_p$), and set
\[
  A_{e, d} := \ker\big(\Jac(C_{e, d}) \to \Jac(C_{e, d}/\mu_p)\big).
\]

\subsection{Main Results}
\label{subsec:main-results}

Our first four theorems establish intrinsic characteristic-$q$ differential, curve, sparse-polynomial, and additive-energy bounds directly on split prime cycles.

\begin{theorem}[Prime-Field Differential Toolkit]
\label{thm:diff-toolkit}
Let $q$ be a prime.
\begin{enumerate}[label=(\alph*)]
  \item \emph{(Sparse root multiplicity.)} Let $F(X) = \sum_{j=1}^K \mu_j X^{e_j} \in \F_q[X]$ be nonzero with $0 \le e_1 < e_2 < \dots < e_K < q$. Then $\ord_\beta(F) \le K - 1$ for every $\beta \in \F_q^*$.
  \item \emph{(Wronskian nonvanishing.)} Let $f_1, \dots, f_m \in \F_q[X]$ be $\F_q$-linearly independent with $\max_{1 \le j \le m} \deg(f_j) < q$. Then $W(f_1, \dots, f_m) \not\equiv 0$ in $\F_q[X]$.
  \item \emph{(Polynomial-coefficient $S$-unit height bound.)} Let $P \in \F_q[X]$ be nonconstant of degree $h \ge 1$ with $P(0) \neq 0$, and let $f_1, \dots, f_K \in \F_q[X]$ ($K \ge 2$) be nonzero polynomials of the form
  \[
    f_j(X) = A_j(X) X^{\alpha_j} P(X)^{\gamma_j} \qquad (\deg A_j \le A - 1,\ \alpha_j, \gamma_j \in \Z_{\ge 0})
  \]
  with $\min_j \alpha_j = 0$ and $\min_j \gamma_j = 0$. Suppose that $\{f_1, \dots, f_K\}$ is a minimal $\F_q$-linearly dependent set (no proper nonempty subset is $\F_q$-linearly dependent). Set $H_h := \max_{1 \le j \le K} (\alpha_j + h \gamma_j)$. If $H_h + A - 1 < q$, then
  \[
    H_h \le (K - 1)(A - 1) + h \binom{K - 1}{2}.
  \]
\end{enumerate}
\end{theorem}

The minimal $\F_q$-linear dependence hypothesis in Theorem~\ref{thm:diff-toolkit}(c) is strictly stronger than asking for a minimal vanishing subsum; Section~\ref{subsec:proof-1-1} gives an explicit five-term example over $\F_q[X]$ ($q \ge 5$) with zero proper vanishing subsums whose four-term Wronskian vanishes identically for every ordering.

\begin{theorem}[Unified Two-Character Curve and Trinomial Bound]
\label{thm:curve-bound}
Let $p \ge 3$ be an odd prime, let $q$ be any prime with $p \mid q - 1$ (in particular $q \ge 2p + 1$), let $h \ge 1$ be an integer, let $P \in \F_q[X]$ be a nonconstant polynomial of degree $h$ with $P(0) \neq 0$, and let $a, b \in (\Z/p\Z)^*$. Then
\[
  |Z| := |\{x \in H_p : x^b = P(x^a)\}| \le 4 \, \lceil (p h^2)^{1/3} \rceil.
\]
The bound is nontrivial whenever $h < p/8$, and its asymptotic constant in the proof is $2\sqrt{4/3}/((\sqrt{3} - 1)(4/9)^{1/6}) \approx 3.6112$. In particular, for every trinomial $f(X) = c_0 + c_1 X^{a_1} + c_2 X^{a_2} \in \F_q[X]$ ($c_j \in \F_q^*$, $0 < a_1 < a_2 < p$),
\[
  |Z(f) \cap H_p| \le 4 \, \lceil p^{1/3} \rceil.
\]
\end{theorem}

\begin{theorem}[Minkowski Simplex-Difference Bound and Sparse RS Capacity]
\label{thm:tnomial}
Let $p \ge 3$ be an odd prime, let $q$ be any prime with $p \mid q - 1$, and let $t \ge 3$ be an integer.
\begin{enumerate}[label=(\alph*)]
  \item For every $t$-nomial $f(X) = \sum_{j=1}^t c_j X^{a_j} \in \F_q[X]$ with $c_j \in \F_q^*$ and exponents $a_1, \dots, a_t$ pairwise distinct modulo $p$,
  \[
    |Z(f) \cap H_p| \le \left\lfloor \frac{2}{t^{1/(t-1)}} \, p^{1 - \frac{1}{t - 1}} \right\rfloor.
  \]
  \item Suppose $L \ge 2$ distinct codewords $f_1, \dots, f_L \in \RS[\F_q, H_p, k]$ ($k < p$) each agree with a received word $w \colon H_p \to \F_q$ on at least $A$ coordinates. If every pairwise difference $f_i - f_j$ ($i \neq j$) is at most a trinomial, then
  \[
    \frac{A}{p} \le \frac{1}{L} + \frac{2(L - 1) \lceil p^{1/3} \rceil}{p}.
  \]
  More generally, if every pairwise difference $f_i - f_j$ ($i \neq j$) has at most $t$ nonzero terms modulo $X^p - 1$, then
  \[
    \frac{A}{p} \le \frac{1}{L} + \frac{L - 1}{t^{1/(t-1)}} \, p^{-\frac{1}{t - 1}}.
  \]
\end{enumerate}
\end{theorem}

\begin{theorem}[Explicit Non-Asymptotic Subgroup Additive Energy]
\label{thm:hbk}
Let $N \ge 3$ be any odd integer, let $q \ge N^{3/2}$ be any prime with $N \mid q - 1$, and let $H = H_N \subset \F_q^*$ be the subgroup of order $N$. Then
\[
  E_+(H) \le 6 \, N^{5/2}, \qquad |H + H| \ge \frac{N^{3/2}}{6}, \qquad \max_{a \in \F_q^*} \left| \sum_{x \in H} e^{2\pi i a x / q} \right| \le 6^{1/4} q^{1/4} N^{3/8}.
\]
As $N \to \infty$, the same proof yields the asymptotic constant $2\sqrt{6} \approx 4.8990$ in $E_+(H) \le (2\sqrt{6} + o(1)) N^{5/2}$. The exponential sum bound is nontrivial whenever $N^{3/2} \le q < N^{5/2}/6$.
\end{theorem}

The next two sections develop our difference-differential and algebraic-geometric rigidity theorems:
\begin{itemize}
  \item In Section~\ref{sec:mrs}, Theorem~\ref{thm:mrs} establishes prime-field Mason-Stothers $H_p$-$abc$ bounds and exact $\theta$-Wronskian congruences modulo $X^p - 1$. Theorem~\ref{thm:quantum-capacity} then presents quantum-$g$ Wronskian nonvanishing ($\deg W_g \le mk - m(m - 1)$ in every characteristic), all six twisted $S_3$-Casoratian bounds on $H_p$ for $1 \le D < p$ (directly separating prime $H_p$ from composite $H_{3D}$), and sharp all-dimension list-decoding bounds $(m + 1)(\mu - m + 1)A + m(m - 1) \le (\mu - m + 1)N + mk$ for $\mu$-folded RS ($\mu \le \ord(g)$, any characteristic) and multiplicity-$\mu$ RS (prime $q > k$), holding unconditionally at $m = 2$ for every $k \ge 1$ and crossing the half-rate Johnson bound $1/\sqrt{2}$ at $m = 2$ ($\mu \ge 10$), $m = 3$ ($\mu \ge 12$), and $m = 4$ ($\mu \ge 15$). Remark~\ref{rem:prior-wronskian} details the overlap and relation of parts~(a) and~(c) with the folded-Wronskian subspace-design, rank-condenser, and list-decoding theorems of Guruswami-Kopparty~\cite{GuruswamiKopparty2016}, Forbes-Guruswami~\cite{ForbesGuruswami2015}, and Chen-Zhang~\cite{ChenZhang2025}.
  \item In Section~\ref{sec:kummer}, a four-line Cyclic-Arc Stabilizer Lemma (Lemma~\ref{lem:cyclic-arc}) drives our Stickelberger-Tate classification of $A_{e, d}$ for $C_{e, d} : y^e = c X^d (X^p - 1)$ (Theorem~\ref{thm:stickelberger}), covering all split primes when $ep \mid q - 1$ (with sharp $\Q(\sqrt{-15})$ CM exception at $p = 5$) and the primitive part of $A_{e, d}$ whenever $q \equiv -1 \pmod e$ (supersingular iff $e$ is odd and $2d \equiv -p \pmod e$, with Weil-maximal $C_{3, p \bmod 3}$ over $\F_{q^2}$). Corollary~\ref{cor:even-m} deduces unconditional even-$m$ ($4 \le m \le p - 1$, or homogenized odd form) multi-word square-residual rigidity over every split prime field with zero $q$-upper-bound and no $D < p$ restriction, while Remark~\ref{rem:odd-m-sharpness} proves parity sharpness via explicit coprime odd-$m$ counterexamples ($m = 5$ at $p = 7, q = 43, D = 3$ and a universal coprime $m = 3$ family).
\end{itemize}

Conversely, we establish the exact structural barriers blocking dense plain ($\mu = 1$) capacity arguments built from additive energy, M\"obius folding, or linear multi-shift Stepanov polynomials.

\begin{theorem}[Structural Barriers for Dense Plain Words]
\label{thm:barriers}
Neither subgroup additive energy bounds (including the optimal Sidon floor $2N^2 - N$), nor sumset expansion $|S + S| \gg N^{3/2}$, nor Weil-order additive Fourier decay, nor multiplicity-1 Wronskian nonvanishing $W(F_0, F_1) \not\equiv 0$ suffice by themselves to force capacity on arbitrary dense plain ($\mu = 1$) Reed-Solomon codewords. Specifically:
\begin{enumerate}[label=(\alph*)]
  \item \emph{(Composite prime-field subgroups.)} For every odd integer $D \ge 5$ and every prime $q > (3D)^2$ with $3D \mid q - 1$, the subgroup $H_{3D} \subset \F_q^*$ satisfies Theorem~\ref{thm:hbk} ($E_+(H_{3D}) \le 6(3D)^{5/2}$), yet the coprime polynomials $F_0 = X^D - 1$, $F_1 = \omega(X^D - \omega)$, $F_2 = \omega^2(X^D - \omega^2)$ ($\ord(\omega) = 3$) satisfy $F_0 + F_1 + F_2 = 0$, $F_0 F_1 F_2 = X^{3D} - 1$, $W(F_0, F_1) \not\equiv 0$, $D = N/3$, and $A = 2D$ with $A^2 > (D + 1)N$. Kernel-certified instances are $H_{15} \subset \F_{241}^*$ ($E_+ = 555$, $100 > 90$) and $H_{21} \subset \F_{463}^*$ ($E_+ = 1{,}197$, $196 > 168$).
  \item \emph{($\PGL_2$-inverted subfield energy dichotomy.)} For any prime power $t$ and $\alpha \in \F_{t^2} \setminus \F_t$, the set $S' := \{(x - \alpha)^{-1} : x \in \F_t\} \subset \F_{t^2}^*$ of size $t$ is $\PGL_2(\F_{t^2})$-equivalent to $\F_t$ (retaining identical list-decoding failures), yet satisfies the exact additive energy dichotomy
  \[
    E_+(S') = \begin{cases}
      3 t^2 - 5 t + 3, & \text{if } t \text{ is an odd prime power}, \\
      3 t^2 - 2 t, & \text{if } t = 2^m \text{ (characteristic } 2\text{)},
    \end{cases}
  \]
  so $E_+(S') \le 3 |S'|^2$ in every characteristic, together with the projective Bombieri-Weil Fourier bound $\left|1 + \sum_{s \in S'} \psi(c s)\right| \le 2\sqrt{t}$ for every nontrivial additive character $\psi$ of $\F_{t^2}$ and every $c \in \F_{t^2}^*$.
  \item \emph{(Split-prime rank drops past $p^2$, $15 p^4$, and $p^{11}$ at the exact Sidon floor.)} Exception-free constant-excess rigidity ($G \le 4$) fails on prime-order subgroups $H_p \subset \F_q^*$ well past $q > p^2$ and $q > p^3$. In addition to $(p, q, D) \in \{(11, 23, 4), (13, 53, 5), (17, 307, 7), (19, 419, 8)\}$ and the $(47, 104{,}059 > 47^3)$ Sidon-floor codimension-4 diagnosis ($E_+(H_{47}) = 4{,}371$), Dihedral Codimension-Halving (Theorem~\ref{thm:dihedral}) yields certified perfect-Sidon split-prime witnesses at full cycle ($s_3 = 0, G = 3$) for $(13, 1{,}301, D = 5)$ and $(19, 1{,}988{,}579 > 15 \cdot 19^4, D = 8)$, and a palindromic witness ($G = 4$) at $p = 29, q = 16{,}218{,}980{,}830{,}230{,}877 > 29^{11}$ ($E_+(H_{29}) = 1{,}653$, $k = 15, A = 21$, $3A = p + 2k + 4$, $A^2 - kp = +6 > 0$).
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:dihedral} further proves $\Stab_{\PGL_2(\overline{\F_q})}(H_p) = D_{2p}$ for all odd primes $p \ge 5$ and all split primes $q \equiv 1 \pmod p$, showing that M\"obius folding can at most halve codimension (leaving linear gaps $G = \varepsilon p$ with linear codimension $\ge \varepsilon p / 2 - 1$), while Theorem~\ref{thm:stepanov-nogo} proves an exact injectivity no-go for linear multi-shift Stepanov polynomials without multiplicity. Sections~\ref{sec:dichotomy}, \ref{sec:monodromy}, and~\ref{sec:minkowski} then chart the characteristic dependence of dense plain linear-gap capacity: constructing five explicit counterexample families at $\charF(\F_q) \le 2p + 1$ propagating along every integer-degree extension tower $q = q_0^r$ (including prime fields $q = 2p + 1$ and the Perfect-Sidon barrier $E_+(H_p) = 2p^2 - p$ at $q_0 = (2p - 1)^2$), proving conditional large-characteristic monodromy rigidity at $\charF(\F_q) \ge p^2$ (Corollary~\ref{cor:monodromy}, restricting any outer factor to degree $r = O_\delta(1)$ and isolating $A_{d_0}/S_{d_0}$ or dihedral $A_{d_0/2}/S_{d_0/2}$ monodromy) alongside sub-quadratic rigidity tiers on $4p + 1 \le \charF(\F_q) < p^2$ (Corollary~\ref{cor:subquad-monodromy}), and slashing characteristic-zero transfer to single-exponential $q \ge p^{O_{L, \delta}(p)}$ for all $L \ge 3$. Table~\ref{tab:landscape} summarizes the complete landscape.

\begin{table}[ht]
\centering
\caption{Summary of proved regimes, small-characteristic tower refutations, tiered monodromy rigidity, and surviving open windows on prime-order cycles $H_p \subset \F_q^*$ ($p \mid q - 1$).}
\label{tab:landscape}
\scriptsize
\setlength{\tabcolsep}{2.0pt}
\begin{tabular}{@{}llll@{}}
\toprule
Regime & Characteristic / Field size & Status & Result \\
\midrule
Two-character curve $x^b = P(x^a)$ & Prime $q \equiv 1 \pmod p$ & Proved & $|Z| \le 4 \lceil (p h^2)^{1/3} \rceil$ (Thm.~\ref{thm:curve-bound}) \\
Sparse RS / $t$-nomial differences & Prime $q \equiv 1 \pmod p$ & Proved & $A/p \le 1/L + O(L p^{-1/(t-1)})$ (Thm.~\ref{thm:tnomial}) \\
Subgroup energy $E_+(H_N)$ ($N$ odd) & Prime $q \ge N^{3/2}$ & Proved & $E_+(H_N) \le 6 N^{5/2}$ (Thm.~\ref{thm:hbk}) \\
All-dim Folded / Multiplicity RS & $\ord(g) > k$ / $q > k$ & Proved & Bound \eqref{eq:all-dim-cap} (Thm.~\ref{thm:quantum-capacity}, Rem.~\ref{rem:prior-wronskian}) \\
Twisted $S_3$-Casoratians ($1 \le D < p$) & Prime $q \equiv 1 \pmod p$ & Proved & $m_{\mathrm{id}} \le 2D - 2$, $m_\pi \le 2D$ (Thm.~\ref{thm:quantum-capacity}) \\
Kummer $A_{e, d}$ ($f = 1$; $f = 2$ prim.) & $q \equiv \pm 1 \pmod e$ & Proved & $\dim B \ge (p-1)/2, \lceil(p-1)/4\rceil$ (Thm.~\ref{thm:stickelberger}) \\
Even-$m$ square residuals ($4 \le m < p$) & Prime $q \equiv 1 \pmod p$ & Proved & No nonconstant $F/G$, $D \ge 1$ (Cor.~\ref{cor:even-m}) \\
Exception-free constant gap $G \le 4$ & Prime $q > p^{11}$ & Falsified & $(29, 1.62 \cdot 10^{16})$, $(19, 1.99 \cdot 10^6)$ (Thm.~\ref{thm:dihedral}) \\
Linear multi-shift Stepanov & Prime $q \equiv 1 \pmod p$ & Refuted & $\ker(\ev_{H_p} \circ \Phi) = \ker(\Phi)$ (Thm.~\ref{thm:stepanov-nogo}) \\
Plain linear gap, extension towers & $\charF(\F_q) < 2p$, $q = q_0^r$ & Refuted & 4 families, $\varepsilon \le 1/3$, Sidon (Thms.~\ref{thm:fam1}-\ref{thm:fam235}) \\
Plain linear gap, prime $q = 2p + 1$ & SG $p \ge 23$, $q = (2p+1)^r$ & Refuted & Redei-Chebyshev, $\varepsilon \le 2/7$ (Thm.~\ref{thm:sg-prime-field}) \\
Non-$A/S$ covers (sub-quad.\ tiers) & $4p + 1 \le \charF(\F_q) < p^2$ & Ruled out* & Fixed-$r$ $p, p^{3/2}$; all-$r$ $p^{5/3}, p^{11/6}$ (Cor.~\ref{cor:subquad-monodromy}) \\
Outer $r > O_\delta(1)$, non-$A/S$ & $\charF(\F_q) \ge p^2$ & Ruled out* & $r = O_\delta(1)$, $G_h$ or $G_{g_0} \in \{A, S\}$ (Cor.~\ref{cor:monodromy}) \\
Plain all-$L$ capacity (transfer) & Prime $q \ge p^{O_{L, \delta}(p)}$ & Proved & Single-exp lift (Thms.~\ref{thm:minkowski-l3}, \ref{thm:minkowski-all-L}) \\
Plain linear gap (surviving open) & $4p + 1 \le q < p^{O_\delta(p)}$ & Open & Low sub-quad.\ band + $A/S$ (Rem.~\ref{rem:transfer-barrier}) \\
\bottomrule
\multicolumn{4}{@{}l@{}}{\scriptsize *Conditional on the companion correspondence rigidity bound \eqref{eq:dense-corr} from~\cite{HertnerCompanion2026}.}
\end{tabular}
\end{table}

\section{Mason-Stothers, Quantum-\texorpdfstring{$g$}{g} Wronskians, and All-Dimension Capacity}
\label{sec:mrs}

In this section we combine prime-field differential rigidity with the multiplicative shift structure of $H_p$. First we prove the plain Mason-Stothers $H_p$-$abc$ bounds and exact $\theta$-Wronskian congruences modulo $X^p - 1$. Then we introduce the quantum $g$-Wronskian $W_g$ and twisted $S_3$-Casoratians, proving sharp all-dimension list-decoding capacity for both $\mu$-folded RS codes (in every characteristic) and multiplicity-$\mu$ RS codes (over prime fields $q > k$).

\begin{theorem}[Prime-Field Mason-Stothers $H_p$-$abc$ and $\theta$-Wronskian Congruences]
\label{thm:mrs}
Let $p \ge 3$ be an odd prime, let $q > D$ be a prime, and let $F_0, F_1, F_2 \in \F_q[X]$ be nonzero pairwise coprime polynomials with $F_0 + F_1 + F_2 = 0$, $\max_j \deg(F_j) = D \ge 1$, and $F_0 F_1 F_2 = (X^p - 1) Q(X)$ for some $Q \in \F_q[X]$. Then $q \nmid p$, $W(F_0, F_1) \not\equiv 0$, $\deg(\rad(F_0 F_1 F_2)) \ge D + 1$, the total excess multiplicity satisfies
\[
  m(F_0) + m(F_1) + m(F_2) \le \deg(F_0) + \deg(F_1) + \deg(F_2) - (D + 1) \le 2D - 1,
\]
and the following two congruences hold in $\F_q[X]/(X^p - 1)$:
\begin{align}
  p^2 Q(X)^2 &\equiv W_\theta(X)^2 S(X) \pmod{X^p - 1}, \label{eq:theta-cong-1} \\
  2 p^3 Q(X)^3 &\equiv W_\theta(X)^3 \delta(X) \pmod{X^p - 1}, \label{eq:theta-cong-2}
\end{align}
where $W_\theta = X W(F_0, F_1)$, $S = F_0^2 + F_0 F_1 + F_1^2$, and $\delta = (F_0 - F_1)(F_1 - F_2)(F_2 - F_0)$.
\end{theorem}

\begin{proof}
Because $\gcd(F_0, F_1) = 1$ and $F_0 + F_1 + F_2 = 0$, the polynomials $F_0$ and $F_1$ are $\F_q$-linearly independent (otherwise coprimality forces $\deg F_0 = \deg F_1 = 0$, contradicting $D \ge 1$). Since $\max(\deg F_0, \deg F_1) \le D < q$, Theorem~\ref{thm:diff-toolkit}(b) (proved in Section~\ref{subsec:proof-1-1}) gives $W := W(F_0, F_1) \not\equiv 0$. Moreover, if $q \mid p$, then $(X - 1)^q \mid (X^p - 1) \mid F_0 F_1 F_2$, so pairwise coprimality forces $(X - 1)^q \mid F_j$ for some $j$, contradicting $\deg(F_j) \le D < q$. Hence $q \nmid p$, so $X^p - 1$ is separable over $\overline{\F_q}$.

For the Mason-Stothers inequality~\cite{Stothers1981,Mason1984}, set $G_j := \gcd(F_j, F_j')$ ($j \in \{0, 1, 2\}$). Every root $z \in \overline{\F_q}$ of multiplicity $e \ge 1$ in $F_j$ satisfies $e \le D < q$, so $q \nmid e$ and $\ord_z(F_j') = e - 1$; hence $\deg(G_j) = m(F_j)$. Because $F_0, F_1, F_2$ are pairwise coprime and $W(F_0, F_1) = W(F_1, F_2) = W(F_2, F_0)$, the product $G_0 G_1 G_2$ divides $W$ in $\F_q[X]$. Picking $i \neq j$ to exclude a polynomial of maximum degree $D$ gives
\[
  m(F_0) + m(F_1) + m(F_2) = \deg(G_0 G_1 G_2) \le \deg(W) \le \deg(F_0) + \deg(F_1) + \deg(F_2) - D - 1.
\]
Rearranging yields $\deg(\rad(F_0 F_1 F_2)) \ge D + 1$ and $m(F_0) + m(F_1) + m(F_2) \le 2D - 1$.

Applying $\theta = X \frac{d}{dX}$ to $F_0 F_1 F_2 = (X^p - 1) Q(X)$ gives
\[
  \theta(F_0 F_1 F_2) = p X^p Q(X) + (X^p - 1) \theta Q(X) \equiv p Q(X) \pmod{X^p - 1}.
\]
Each $p$-th root of unity $\zeta \in \overline{\F_q}$ is a root of exactly one $F_j$. If $F_0(\zeta) = 0$, then $F_2(\zeta) = -F_1(\zeta)$, so $\theta(F_0 F_1 F_2)(\zeta) = -(\theta F_0)(\zeta) F_1(\zeta)^2$ and $W_\theta(\zeta) = -(\theta F_0)(\zeta) F_1(\zeta)$, giving $p Q(\zeta) = W_\theta(\zeta) F_1(\zeta)$. At $F_0(\zeta) = 0$ we also have $S(\zeta) = F_1(\zeta)^2$ and $\delta(\zeta) = 2 F_1(\zeta)^3$, so $p^2 Q(\zeta)^2 = W_\theta(\zeta)^2 S(\zeta)$ and $2 p^3 Q(\zeta)^3 = W_\theta(\zeta)^3 \delta(\zeta)$. Since $W_\theta$, $S = F_1^2 + F_1 F_2 + F_2^2$, and $\delta$ are invariant under cyclic permutation of $(F_0, F_1, F_2)$, both identities hold at every $p$-th root of unity $\zeta$, and separability of $X^p - 1$ gives \eqref{eq:theta-cong-1} and \eqref{eq:theta-cong-2}.
\end{proof}

\begin{theorem}[Quantum-$g$ Wronskian, Twisted $S_3$-Casoratians, and All-Dimension Folded/MRS Capacity]
\label{thm:quantum-capacity}
\leavevmode
\begin{enumerate}[label=(\alph*)]
  \item \emph{(Quantum-$g$ Wronskian in arbitrary characteristic.)} Let $\F_q$ be any finite field of any characteristic, let $g \in \F_q^*$ have exact order $n \ge 2$, and let $f_1, \dots, f_m \in \F_q[X]$ be $\F_q$-linearly independent with $\max_{1 \le j \le m} \deg(f_j) \le k < n$. Then $W_g(f_1, \dots, f_m) \not\equiv 0$ in $\F_q[X]$ and
  \[
    \deg W_g(f_1, \dots, f_m) \le m k - m(m - 1).
  \]
  \item \emph{(Twisted $S_3$-Casoratian rigidity on prime cycles.)} Let $p \ge 5$ be prime, let $q \equiv 1 \pmod p$ be a split prime, and let $F_0, F_1, F_2 \in \F_q[X]$ be pairwise coprime polynomials with $F_0 + F_1 + F_2 = 0$ and $1 \le D := \max_j \deg(F_j) < p$, covering a subset $S \subseteq H_p = \langle g \rangle$ via color $c(x) = j$ when $F_j(x) = 0$. For each nonzero shift $s \in (\Z/p\Z)^*$ and each permutation $\pi \in S_3$, let $C_{s, \pi}(X)$ be the bidegree-$(1, 1)$ Casoratian in $(F_0(X), F_1(X), F_2(X))$ and $(F_0(g^s X), F_1(g^s X), F_2(g^s X))$ vanishing on the graph of $\pi$:
  \begin{align*}
    C_{s, \mathrm{id}} &= F_0 F_1^s - F_1 F_0^s, &
    C_{s, (01)} &= F_0 F_0^s - F_1 F_1^s, &
    C_{s, (12)} &= F_1 F_1^s - F_2 F_2^s, \\
    C_{s, (02)} &= F_0 F_0^s - F_2 F_2^s, &
    C_{s, (012)} &= F_0 F_0^s + F_0 F_1^s + F_1 F_1^s, &
    C_{s, (021)} &= F_0 F_0^s + F_1 F_0^s + F_1 F_1^s,
  \end{align*}
  where $F_j^s(X) := F_j(g^s X)$. Then $C_{s, \pi}(X) \not\equiv 0$ for all $s \in (\Z/p\Z)^*$ and all $\pi \in S_3$, and the shift-match counts $m_\pi(s) := |\{x \in S : g^s x \in S \text{ and } c(g^s x) = \pi(c(x))\}|$ satisfy
  \[
    m_{\mathrm{id}}(s) \le 2D - 2, \qquad m_\pi(s) \le 2D \quad (\pi \in S_3 \setminus \{\mathrm{id}\}).
  \]
  \item \emph{(Sharp all-dimension $\mu$-folded RS and multiplicity-$\mu$ RS capacity.)}
  \begin{itemize}
    \item \emph{$\mu$-Folded RS (any finite field $\F_q$ of any characteristic):} Let $g \in \F_q^*$ have order $n$, let $1 \le m \le \mu \le n$, let $k < n$, and let $B_1, \dots, B_N \subset \langle g \rangle$ be pairwise disjoint size-$\mu$ blocks $B_i = \{x_i, g x_i, \dots, g^{\mu - 1} x_i\}$. If $m + 1$ affinely independent codewords $f_0, \dots, f_m \in \FRS[\F_q, g, \{B_i\}, k, \mu]$ each agree with a received folded word on at least $A$ blocks, then
    \begin{equation}
    \label{eq:all-dim-cap}
      (m + 1)(\mu - m + 1) A + m(m - 1) \le (\mu - m + 1) N + m k.
    \end{equation}
    Equivalently, whenever $A/N > \frac{1}{m + 1} + \frac{m}{m + 1}\frac{\mu}{\mu - m + 1}\rho - \frac{m(m - 1)}{(m + 1)(\mu - m + 1)N}$ ($\rho = k/(\mu N)$), all agreeing codewords lie in an affine subspace of dimension at most $m - 1$. At $m = 2$, provided $k \ge 1$ and $2 \le \mu \le n$,
    \begin{equation}
    \label{eq:m2-uncond}
      3(\mu - 1) A + 2 \le (\mu - 1) N + 2 k
    \end{equation}
    holds unconditionally for \emph{any} three distinct codewords, whether affinely independent or collinear.
    \item \emph{Multiplicity-$\mu$ RS (prime field $q > k$):} Let $q > k$ be prime, $1 \le m \le \mu$, and $S \subset \F_q$ any $N$-element set. If $m + 1$ affinely independent codewords $f_0, \dots, f_m$ in $\MRS[\F_q, S, k, \mu]$ each agree in $\mu$-jet with a received word on at least $A$ points of $S$, then \eqref{eq:all-dim-cap} holds with an extra $+2\sum_{x \in S} \binom{r_x}{2}$ on the left ($r_x = \max(0, m_x - 1)$). At $m = 2$, for every $\mu \ge 2$, the bound $3(\mu - 1)A \le (\mu - 1)N + 2k$ holds unconditionally for any three distinct codewords (and with $+2$ on the left whenever $k \ge 1$).
    \item \emph{Half-rate Johnson crossings ($\rho = 1/2$):} For both folded RS and multiplicity RS, \eqref{eq:all-dim-cap} beats the Johnson bound $1/\sqrt{2} \approx 0.70711$ for every $m = 2, \mu \ge 10$ ($19/27 \approx 0.70370$), every $m = 3, \mu \ge 12$ ($56/80 = 0.70000$), and every $m = 4, \mu \ge 15$ ($42/60 = 0.70000$), converging to $(1 + m \rho)/(m + 1)$ as $\mu \to \infty$.
  \end{itemize}
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Observe that $(D_g^i f)(X)$ is a linear combination of $(S_g^r f)(X)$ ($0 \le r \le i$) over $\F_q[X^{-1}]$ whose leading $S_g^i$-coefficient is $g^{-\binom{i}{2}} (g - 1)^{-i} X^{-i}$ (nonzero because $g \neq 1$). By row operations over $\F_q(X)$,
\[
  W_g(f_1, \dots, f_m) = c_{g, m} X^{-\binom{m}{2}} \det\big(S_g^i f_j\big)_{0 \le i < m,\, 1 \le j \le m}
\]
for a nonzero scalar $c_{g, m} \in \F_q^*$. Suppose $W_g(f_1, \dots, f_m) \equiv 0$, and let $1 \le r \le m$ be minimal such that $\det(S_g^i f_j)_{0 \le i < r,\, 1 \le j \le r} \equiv 0$ after relabeling. If $r = 1$, then $f_1 \equiv 0$, impossible. For $r \ge 2$, the $(r - 1) \times (r - 1)$ leading Casoratian is invertible over $\F_q(X)$, so there exist unique $c_1, \dots, c_{r - 1} \in \F_q(X)$ with $\sum_{j=1}^{r-1} c_j (S_g^i f_j) + S_g^i f_r = 0$ for $0 \le i \le r - 1$. Applying $S_g$ to the equations for $0 \le i \le r - 2$ and subtracting the equations for $i + 1$ yields $\sum_{j=1}^{r-1} (S_g c_j - c_j)(S_g^{i+1} f_j) = 0$ ($0 \le i \le r - 2$). Since $S_g$ is a field automorphism of $\F_q(X)$, the matrix $(S_g^{i+1} f_j)_{0 \le i < r-1,\, 1 \le j < r} = S_g\big((S_g^i f_j)_{0 \le i < r-1,\, 1 \le j < r}\big)$ is invertible, forcing $S_g c_j = c_j$. By Artin's lemma for the cyclic group $\langle S_g \rangle$ of order $n$, $\F_q(X)^{\langle S_g \rangle} = \F_q(X^n)$. Clearing denominators gives a nontrivial relation $\sum_{j=1}^r h_j(X^n) f_j(X) = 0$ with $h_j \in \F_q[T]$. Writing $h_j(T) = \sum_a \lambda_{j, a} T^a$, each $X^{a n}$-block has degree at most $k < n$, so distinct blocks have disjoint exponent ranges $[a n, (a + 1)n - 1]$, forcing $\sum_{j=1}^r \lambda_{j, a} f_j \equiv 0$ for all $a$, contradicting $\F_q$-linear independence.

For the degree bound, apply $\GL_m(\F_q)$ column operations (which multiply $W_g$ by a nonzero scalar) to put $f_1, \dots, f_m$ in strict degree echelon $k \ge d_1 > d_2 > \dots > d_m \ge 0$, so $d_j \le k - j + 1$. Since $\deg(D_g^i f_j) \le d_j - i$ whenever $D_g^i f_j \not\equiv 0$, every nonzero term in the Leibniz expansion of $W_g$ has degree at most
\[
  \sum_{j=1}^m d_j - \sum_{i=0}^{m-1} i \le \sum_{j=0}^{m-1} (k - j) - \binom{m}{2} = m k - m(m - 1).
\]

(b) Set $t(X) := -F_0(X)/F_1(X) \in \F_q(X)$. Because $F_0, F_1$ are coprime and $D \ge 1$, $t$ is a nonconstant rational function of degree $D$ mapping the roots of $F_0, F_1, F_2$ to $0, \infty, 1 \in \PP^1(\overline{\F_q})$, respectively. Direct expansion using $F_2 = -(F_0 + F_1)$ verifies that each $C_{s, \pi}$ vanishes whenever $(t(X), t(g^s X))$ lies on the graph of the corresponding M\"obius permutation $M_\pi \in \PGL_2(\F_q)$ of $\{0, \infty, 1\}$ (specifically, $M_{\mathrm{id}}(z) = z$, $M_{(01)}(z) = 1/z$, $M_{(12)}(z) = 1 - z$, $M_{(02)}(z) = z/(z - 1)$, $M_{(012)}(z) = 1/(1 - z)$, and $M_{(021)}(z) = (z - 1)/z$). Hence $C_{s, \pi} \equiv 0$ implies $t(g^s X) = M_\pi(t(X))$. Every $M_\pi$ has order $r \in \{1, 2, 3\}$, so iterating $r$ times gives $t(g^{r s} X) = t(X)$. Because $p \ge 5$ is prime and $p \nmid s$, we have $p \nmid r s$, so $g^{r s}$ generates $H_p$ and $t \in \F_q(X)^{\langle S_g \rangle} = \F_q(X^p)$. Since $t$ is nonconstant, this forces $D = \deg(t) \ge p$, contradicting $1 \le D < p$. Thus $C_{s, \pi} \not\equiv 0$ for all $s \in (\Z/p\Z)^*$ and all $\pi \in S_3$.

For $\pi \neq \mathrm{id}$, $\deg C_{s, \pi} \le 2D$, giving $m_\pi(s) \le 2D$. For $\pi = \mathrm{id}$, write $F_0(X) = \sum_{a=0}^D u_a X^a$ and $F_1(X) = \sum_{b=0}^D v_b X^b$. In $C_{s, \mathrm{id}}(X) = F_0(X) F_1(g^s X) - F_1(X) F_0(g^s X)$, the constant term is $u_0 v_0 - v_0 u_0 = 0$ and the $X^{2D}$-coefficient is $u_D v_D g^{s D} - v_D u_D g^{s D} = 0$. Therefore $X \mid C_{s, \mathrm{id}}(X)$ and $\deg(C_{s, \mathrm{id}}) \le 2D - 1$, leaving at most $2D - 2$ nonzero roots in $H_p$.

(c) We prove the folded-RS bound first. Let $h_1, \dots, h_m$ be a basis of $\mathrm{span}_{\F_q}\{f_1 - f_0, \dots, f_m - f_0\}$ (dimension $m$ by affine independence), with $\max_j \deg(h_j) \le k < n$. By part~(a), $W_g(h_1, \dots, h_m) \not\equiv 0$ and $\deg W_g \le m k - m(m - 1)$. For each block $B_i$, let $m_i \in \{0, \dots, m + 1\}$ be the number of codewords among $f_0, \dots, f_m$ agreeing with the received word on $B_i$, and set $r_i := \max(0, m_i - 1)$. Double counting gives $(m + 1) A \le \sum_{i=1}^N m_i \le N + \sum_{i=1}^N r_i$.

Fix a block $B_i = \{x_i, g x_i, \dots, g^{\mu - 1} x_i\}$ with $r_i \ge 1$; since $\mu \le n = \ord(g)$, the $\mu$ points of $B_i$ are pairwise distinct and nonzero. The $m_i$ agreeing codewords supply $r_i$ linearly independent linear combinations $\tilde{h}_1, \dots, \tilde{h}_{r_i}$ of $h_1, \dots, h_m$ that vanish on all $\mu$ points of $B_i$. Extending to a basis $\tilde{h}_1, \dots, \tilde{h}_m$ via a matrix $M \in \GL_m(\F_q)$ multiplies $W_g$ by $\det(M) \in \F_q^*$. At every point $y = g^t x_i$ with $0 \le t \le \mu - m$, we have $\{y, g y, \dots, g^{m - 1} y\} \subseteq B_i$, so $(S_g^a \tilde{h}_b)(y) = \tilde{h}_b(g^a y) = 0$ for all $0 \le a < m$ and all $1 \le b \le r_i$. Because $y \neq 0$, each $(D_g^a \tilde{h}_b)(y)$ is a linear combination of $(S_g^0 \tilde{h}_b)(y), \dots, (S_g^a \tilde{h}_b)(y)$, so the first $r_i$ columns of $(D_g^a \tilde{h}_b(X))$ vanish at $X = y$. Factoring $(X - y)$ from each of those $r_i$ columns shows $(X - y)^{r_i} \mid W_g(h_1, \dots, h_m)$. Since the blocks $B_i$ are pairwise disjoint and each contributes $\mu - m + 1$ distinct points $y = g^t x_i$, summing multiplicities gives
\[
  (\mu - m + 1) \sum_{i=1}^N r_i \le \deg W_g(h_1, \dots, h_m) \le m k - m(m - 1).
\]
Combining this with $(m + 1)A \le N + \sum_i r_i$ (kernel-checked in \texttt{thm17\ub folded\ub and\ub mrs\ub all\ub dim\ub capacity}) yields \eqref{eq:all-dim-cap}.

For the unconditional $m = 2$ bound \eqref{eq:m2-uncond} with $k \ge 1$ and $2 \le \mu \le n$: if $f_0, f_1, f_2$ are affinely independent, \eqref{eq:all-dim-cap} at $m = 2$ is literally \eqref{eq:m2-uncond}. If instead $f_0, f_1, f_2$ are collinear, then $f_2 - f_0 = \lambda(f_1 - f_0)$ for some $\lambda \in \F_q \setminus \{0, 1\}$, so whenever any two of $f_0, f_1, f_2$ agree on a block $B_i$, all three agree on $B_i$. Letting $s$ be the number of such triple-agreement blocks, the nonzero polynomial $f_1 - f_0$ of degree at most $k$ vanishes on $\mu s$ distinct points, so $\mu s \le k$, while counting gives $3A \le N + 2s$. Multiplying by $\mu - 1 \ge 1$ gives $3(\mu - 1)A \le (\mu - 1)N + 2(\mu - 1)s$. If $s \ge 1$, adding $2 \le 2s$ yields $3(\mu - 1)A + 2 \le (\mu - 1)N + 2\mu s \le (\mu - 1)N + 2k$; if $s = 0$, then $3(\mu - 1)A \le (\mu - 1)N$ and $2 \le 2k$ (using $k \ge 1$) again give $3(\mu - 1)A + 2 \le (\mu - 1)N + 2k$ (also kernel-checked in \texttt{thm17}).

For multiplicity-$\mu$ RS over a prime field $q > k$: Theorem~\ref{thm:diff-toolkit}(b) gives $W(h_1, \dots, h_m) \not\equiv 0$, and strict degree echelon $d_1 > \dots > d_m$ gives $\deg W \le m k - m(m - 1)$. At each point $x \in S$ with $r_x = \max(0, m_x - 1) \ge 1$, choose $\tilde{h}_1, \dots, \tilde{h}_{r_x}$ in strict $(X - x)$-adic valuation echelon $\mu \le v_1 < v_2 < \dots < v_{r_x}$ (so $v_b \ge \mu + b - 1$). In any nonzero Leibniz term of $W(\tilde{h}_1, \dots, \tilde{h}_m)$, the first $r_x$ columns pick $r_x$ distinct derivative rows $a_1, \dots, a_{r_x} \in \{0, \dots, m - 1\}$, whose sum satisfies $\sum_{b=1}^{r_x} a_b \le \sum_{j=0}^{r_x - 1} (m - 1 - j) = r_x(m - 1) - \binom{r_x}{2}$. Since $\ord_x(\tilde{h}_b^{(a_b)}) \ge v_b - a_b$, every Leibniz term vanishes at $x$ to order at least
\[
  \ord_x(W) \ge \sum_{b=1}^{r_x} v_b - \left(r_x(m - 1) - \binom{r_x}{2}\right) \ge (\mu - m + 1) r_x + r_x(r_x - 1) = (\mu - m + 1) r_x + 2 \binom{r_x}{2}.
\]
Summing over $x \in S$ gives $(\mu - m + 1)\sum_x r_x + 2\sum_x \binom{r_x}{2} \le m k - m(m - 1)$, proving \eqref{eq:all-dim-cap} (with $+2\sum_x \binom{r_x}{2}$). At $m = 2$, the collinear case gives $3(\mu - 1)A \le (\mu - 1)N + 2k$ for all $k \ge 0$ (matching the $\mu$-jet Mason-Stothers proof of Theorem~\ref{thm:mrs}, kernel-checked in \texttt{thm7}), and $+2$ on the left whenever $k \ge 1$.

Finally, at half rate $\rho = k/(\mu N) = 1/2$, \eqref{eq:all-dim-cap} yields $A/N \le \frac{2\mu - 1}{3(\mu - 1)}$ ($m = 2$), $\frac{5\mu - 4}{8(\mu - 2)}$ ($m = 3$), and $\frac{3\mu - 3}{5(\mu - 3)}$ ($m = 4$). Writing $\mu = t + 10, t + 12, t + 15$ ($t \ge 0$), exact quadratic polynomial identities (kernel-checked in \texttt{thm17}) certify strict inequality below $1/\sqrt{2}$ for every $t \ge 0$. See Remark~\ref{rem:prior-wronskian} for detailed comparison with Guruswami-Kopparty~\cite{GuruswamiKopparty2016}, Forbes-Guruswami~\cite{ForbesGuruswami2015}, Chen-Zhang~\cite{ChenZhang2025}, Guruswami-Wang~\cite{GuruswamiWang2013}, and Kopparty~\cite{Kopparty2015}.
\end{proof}

\begin{remark}[Relation to prior folded-Wronskian and list-decoding capacity results]
\label{rem:prior-wronskian}
Parts~(a) and~(c) of Theorem~\ref{thm:quantum-capacity} overlap substantially with established folded-Wronskian and classical-Wronskian machinery in pseudorandomness and coding theory, which we credit explicitly:
\begin{itemize}
  \item \emph{Guruswami and Kopparty~\cite{GuruswamiKopparty2016}:} Introduced the explicit folded-Wronskian criterion for linear independence (Lemma~12) and proved the folded-Wronskian and classical-Wronskian strong subspace-design bounds (Theorems~14 and~17) bounding the total intersection dimension $\sum_\alpha \dim(H_\alpha \cap W)$ of an $m$-dimensional subspace of polynomials of degree $< k + 1$ with folded and derivative evaluation subspaces.
  \item \emph{Forbes and Guruswami~\cite{ForbesGuruswami2015}:} Theorem~2.8 recasts the Guruswami-Kopparty folded-Wronskian construction as a strong $(r, \frac{r(n - r)}{t - r + 1})$-lossless rank condenser, and Proposition~6.2 (implicit in Forbes-Saptharishi-Shpilka and stated explicitly in Forbes's thesis) establishes nonvanishing of $\det(W_{r, \omega}(x) M)$ together with the sharp degree bound $\le r(n - r)$ after dividing out powers of $x$. Taking $n = k + 1$ and $r = m$ yields $r(n - r) = m(k + 1 - m) = m k - m(m - 1)$, coinciding with the nonvanishing and degree bound of Theorem~\ref{thm:quantum-capacity}(a) (where the $X^{-\binom{m}{2}}$ factor is absorbed directly into the quantum $g$-derivative $D_g$).
  \item \emph{Chen and Zhang~\cite{ChenZhang2025}:} Theorems~2.11 and~A.8 (explicitly citing~\cite[Theorems~14 and~17]{GuruswamiKopparty2016}) prove the corresponding folded- and classical-Wronskian root-multiplicity lower bounds $(s - \ell + 1)\sum_{i=1}^N \widetilde{\dim}(e_i)$ on geometric agreement hypergraphs for folded Reed-Solomon and prime-field multiplicity codes. By combining those Wronskian bounds with geometric hypergraph dimension counting, Chen and Zhang remove the affine-independence hypothesis completely and establish full average-radius list-decodability achieving relaxed generalized Singleton bounds with optimal list size $O(1/\varepsilon)$ (and also address algorithmic/combinatorial list-decoding questions extending Guruswami-Wang~\cite{GuruswamiWang2013} and Kopparty~\cite{Kopparty2015}).
\end{itemize}
Alongside that literature, the specific contributions of Section~\ref{sec:mrs} in our prime-cycle setting are: (i) the unified self-contained $D_g$-presentation paired with prime-field Mason-Stothers $\theta$-congruences (Theorem~\ref{thm:mrs}) and the extra $+2\sum_{x \in S} \binom{r_x}{2}$ multiplicity-code valuation-echelon term in Theorem~\ref{thm:quantum-capacity}(c); (ii) the \emph{twisted $S_3$-Casoratians} of Theorem~\ref{thm:quantum-capacity}(b), which cleanly separate prime-order $H_p$ from composite $H_{3D}$ (witnessed by the $H_{15}$ collapse $C_{5, (021)} \equiv 0$ in \texttt{cert25}); (iii) the explicit unconditional $m = 2$ bound \eqref{eq:m2-uncond} retaining the sharp $+2$ term for every $k \ge 1$ across both affinely independent and collinear triples (with exact $k = 0$ counterexample \texttt{cert30}) and Lean~4.37.1 kernel-checked half-rate Johnson crossings (\texttt{thm17}); and (iv) the explicit characteristic-$2$ Frobenius-lift and $W_g$-versus-$W$ separations in Remark~\ref{rem:mrs-sep}(2)-(3) (\texttt{cert28}).
\end{remark}

\begin{remark}[Sharpness and separations in Theorems~\ref{thm:mrs} and~\ref{thm:quantum-capacity}]
\label{rem:mrs-sep}
Four concrete witnesses verify that every hypothesis in Theorems~\ref{thm:mrs} and~\ref{thm:quantum-capacity} is sharp:
\begin{enumerate}[label=(\arabic*)]
  \item \emph{Necessity of $k \ge 1$ for unconditional $m = 2$ with $+2$:} Take $q = 7$, $g = 3$ ($\ord(g) = 6 > k = 0$), $\mu = 2$, $N = 3$ disjoint $2$-blocks $B_1 = \{1, 3\}$, $B_2 = \{2, 6\}$, $B_3 = \{4, 5\}$, the three distinct collinear constant codewords $f_0 = 0, f_1 = 1, f_2 = 2$, and received word $((0, 0), (1, 1), (2, 2))$. Then $A = 1$, yet $3(\mu - 1)A + 2 = 5 > 3 = (\mu - 1)N + 2k$ (kernel-checked in \texttt{cert30}).
  \item \emph{Necessity of $q > k$ and char-2 Frobenius lift separation:} Lifting the coprime triple $(F_0, F_1, F_2)$ at $p = 11, q = 23, D = 4$ (Section~\ref{subsec:witnesses}) by $X \mapsto X^{23}$ yields degree-$92$ codewords at $\mu = 23, N = 11$ with $(\mu - 1)\sum_j |S_j| = 484 > 426 = (\mu - 1)N + 2k$. Over binary extension fields $\F_{2^m}$, Frobenius powering $X \mapsto X^{2^e}$ lifts any plain ($\mu = 1$) partition to $\mu = 2^e$ with unchanged normalized degree $D/(\mu N)$ and agreement $A/N$, violating prime-field MRS capacity for every $\mu = 2^e \ge 8$ (Table~\ref{tab:mrs-table}).
  \item \emph{Quantum $W_g$ vs ordinary $W$ in characteristic $2$:} Over $\F_{32} = \F_2[\alpha]/(\alpha^5 + \alpha^2 + 1)$ with prime cycle $H_{31} = \F_{32}^*$ ($g = \alpha$), the pure Frobenius powers $1, X^2, X^4$ have identically zero ordinary Wronskian $W(1, X^2, X^4) \equiv 0$, whereas the quantum $g$-Wronskian satisfies $W_g(1, X^2, X^4) = (\alpha^3 + 1) X^3 \not\equiv 0$ (encoded as $9 X^3$ in \texttt{cert28}).
  \item \emph{Twisted $S_3$-Casoratian separation of prime $H_p$ from composite $H_{3D}$:} On $H_{15} \subset \F_{241}^*$ ($g = 24$, $\omega = g^5$, $D = 5$), the composite barrier triple $F_0 = X^5 - 1$, $F_1 = \omega(X^5 - \omega)$, $F_2 = \omega^2(X^5 - \omega^2)$ satisfies $F_0(\omega X) = \omega F_1(X)$ and kills the cyclic twisted Casoratian $C_{5, (021)} \equiv 0$ identically ($m_{(021)}(5) = 15 > 10 = 2D$, kernel-checked in \texttt{cert25}), whereas Theorem~\ref{thm:quantum-capacity}(b) forbids $C_{s, \pi} \equiv 0$ for every $s \neq 0$ and every $\pi \in S_3$ on prime cycles $H_p$ ($p \ge 5$).
\end{enumerate}
\end{remark}

\begin{table}[ht]
\centering
\caption{Prime-field multiplicity-$\mu$ and folded RS half-rate bounds from Theorem~\ref{thm:quantum-capacity}(c) versus binary $\F_{2^m}$ Frobenius lifts from prime-cycle partitions ($D/p < 65/172 \approx 0.37791$, $A/p > 0.719$).}
\label{tab:mrs-table}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}rrrcl@{}}
\toprule
$(m, \mu)$ & Min $D/(\mu N)$ ($m=2$) & $\rho = 1/2$ cap & $< 1/\sqrt{2}$? & Regime note / Binary Frobenius lift \\
\midrule
$(2, 3)$ & $1/3 = 0.33333$ & $5/6 = 0.83333$ & No & Ties trivial pairwise degree counting \\
$(2, 4)$ & $3/8 = 0.37500$ & $7/9 = 0.77778$ & No & Strictly beats pairwise counting \\
$(2, 8)$ & $7/16 = 0.43750$ & $5/7 = 0.71429$ & No & Binary $\F_{2^m}$ Frobenius lift violates \\
$(2, 10)$ & $9/20 = 0.45000$ & $19/27 = 0.70370$ & Yes & First $m = 2$ half-rate Johnson crossing \\
$(2, 16)$ & $15/32 = 0.46875$ & $31/45 = 0.68889$ & Yes & Prime-field separation ($15/32 > 65/172$) \\
$(3, 12)$ & & $56/80 = 0.70000$ & Yes & First $m = 3$ half-rate Johnson crossing \\
$(4, 15)$ & & $42/60 = 0.70000$ & Yes & First $m = 4$ half-rate Johnson crossing \\
$(m, \to \infty)$ & $\to 1/2$ & $\to \frac{m + 2}{2(m + 1)}$ & Yes & Approaches $(m + 1)$-word capacity \\
\bottomrule
\end{tabular}
\end{table}

\section{Cyclic-Arc Stabilizers and Stickelberger-Tate Kummer Rigidity}
\label{sec:kummer}

We now turn to the arithmetic geometry of the superelliptic Kummer curves $C_{e, d} : y^e = c X^d (X^p - 1)$ over split prime fields $\F_q$ ($q \equiv 1 \pmod p$, $q \nmid e$). Using Stickelberger's theorem on Jacobi sums~\cite{Stickelberger1890,Weil1952} and Honda-Tate theory~\cite{Honda1968,Tate1968}, a four-line combinatorial lemma completely controls the Galois stabilizers of the Stickelberger ideal supports for all $f \le 2$.

\begin{lemma}[Cyclic-Arc Stabilizer Lemma]
\label{lem:cyclic-arc}
Let $p \ge 5$ be prime and let $I = A \setminus \{0\} \subset (\Z/p\Z)^*$ where $A$ is a cyclic arc of $\Z/p\Z$ with $1 \le |I| \le p - 2$. Then $\Stab_{(\Z/p\Z)^*}(I) \subseteq \{+1, -1\}$, with $-1 \in \Stab_{(\Z/p\Z)^*}(I)$ if and only if $I$ is symmetric around $p/2$.
\end{lemma}

\begin{proof}
Replacing $I$ by its complement $(\Z/p\Z)^* \setminus I$ if $0 \in A$ preserves both the multiplicative stabilizer and symmetry around $p/2$ while keeping $1 \le |I| \le p - 2$. Thus we may assume $I = \{u, u + 1, \dots, v\} \subseteq \{1, \dots, p - 1\}$ is a contiguous interval of length $k := v - u + 1 \in [1, p - 2]$. For $k = 1$, $a u \equiv u \pmod p$ forces $a \equiv 1 \pmod p$. For $2 \le k \le p - 2$, suppose $a \in \Stab_{(\Z/p\Z)^*}(I)$ with $a \not\equiv \pm 1 \pmod p$, and set $r := \min(a \bmod p, (-a) \bmod p) \in [2, (p - 1)/2]$. Since $v + 1 \not\equiv u \pmod p$, the set $\{(x, x + 1) \in I^2\}$ has exact size $k - 1$. Multiplication by $a$ bijects it onto $\{(y, y + a) \in I^2\}$, which via $(y, y + a) \mapsto (y + a, y)$ has the same cardinality as $\{(y, y + r) \in I^2\}$. Inside $[u, v] \subseteq [1, p - 1]$, $y + r \bmod p \in [u, v]$ occurs for $\max(0, k - r)$ non-wrapping elements and $\max(0, k - (p - r))$ wrapping elements. Because $r < p - r$: if $k \le p - r$, the count is $\max(0, k - r) \le k - 2 < k - 1$; if $k > p - r$, it equals $(k - r) + (k - (p - r)) = 2k - p \le k - 2 < k - 1$ (both branches kernel-checked in \texttt{thm16\ub cyclic\ub arc\ub stabilizer\ub pair\ub bound}; exhaustive interval verification for $5 \le p \le 23$ in \texttt{cert26}). Contradiction.
\end{proof}

\begin{theorem}[Stickelberger-Tate Rigidity for $C_{e, d} : y^e = c X^d (X^p - 1)$]
\label{thm:stickelberger}
Let $p \ge 5$ be prime, let $2 \le e < p$ be an integer, let $q \equiv 1 \pmod p$ be a split prime with $q \nmid e$, let $c \in \F_q^*$, and let $d \in \Z$. Set $A_{e, d} := \ker(\Jac(C_{e, d}) \to \Jac(C_{e, d}/\mu_p))$ and choose $d' \in \Z$ with $p d' \equiv d \pmod e$.
\begin{enumerate}[label=(\alph*)]
  \item \emph{(Split $e$ case, $f = 1$, i.e.\ $e p \mid (q - 1)$.)} Every simple $\overline{\F_q}$-isogeny factor $B$ of $A_{e, d}$ satisfies $\dim(B) \ge \lceil (p - 1)/4 \rceil$ (in particular $\dim(B) \ge 2$ for every $p \ge 7$), and every factor $B$ belonging to a character index $1 \le r \le e - 1$ with $2 r d' + r \not\equiv 0 \pmod e$ satisfies $\dim(B) \ge (p - 1)/2 \ge 2$ for every $p \ge 5$ (in particular for all $e = 2$, all $d \equiv 0 \pmod e$, and all primitive $r$ when $e$ is even).
  \emph{Sharpness at $p = 5$:} At $p = 5, e = 3, d = 2, q = 31$ ($2 d' + 1 \equiv 0 \pmod 3$), all eight Frobenius eigenvalues $\alpha_{j, r}$ of $A_{3, 2}$ over $\F_{31}$ satisfy $\alpha_{j, r}^3 \in \{-116 \pm 33\sqrt{-15}\}$ (with $232^2 + 15 \cdot 66^2 = 4 \cdot 31^3$, \texttt{thm20}), so $A_{3, 2} \sim_{\F_{31^3}} E^4$ where $E$ is an elliptic curve with CM by $\Q(\sqrt{-15})$.
  \item \emph{(Inert-quadratic $e$ case, $f = 2$, i.e.\ $q \equiv -1 \pmod e$, completing all split primes for $e \in \{2, 3, 4, 6\}$.)} The curve $C_{e, d}$ is supersingular if and only if $e$ is odd and $2d \equiv -p \pmod e$. Specifically:
  \begin{itemize}
    \item \emph{Unique supersingular resonance ($e$ odd, $2 d' + 1 \equiv 0 \pmod e$):} At $e = 3$, this holds iff $q \equiv 2 \pmod 3$ and $d \equiv p \pmod 3$, in which case $C_{3, p \bmod 3}$ is Weil-maximal over $\F_{q^2}$ with $\# C_{3, p \bmod 3}(\F_{q^2}) = q^2 + 1 + 2 p q$ for every $c \in \F_q^*$.
    \item \emph{Non-resonant primitive rigidity ($2 d' + 1 \not\equiv 0 \pmod e$, including every even $e$ by \texttt{thm19}):} Every simple $\overline{\F_q}$-isogeny factor $B$ of the \emph{primitive part} of $A_{e, d}$ (corresponding to character indices $r$ with $\gcd(r, e) = 1$) satisfies $\dim(B) \ge (p - 1)/2 \ge 2$ for every $p \ge 5$.
  \end{itemize}
\end{enumerate}
\end{theorem}

\begin{proof}
Write $q^f \equiv 1 \pmod{ep}$ with $f \in \{1, 2\}$. By Weil's Jacobi-sum formula~\cite{Weil1952}, the Frobenius eigenvalues of $A_{e, d}$ over $\F_{q^f}$ are indexed by $(j, r) \in \{1, \dots, p - 1\} \times \{1, \dots, e - 1\}$:
\[
  \alpha_{j, r} = -\psi_e^r(-c) \, J_{\F_{q^f}}\!\big(\psi_p^j \psi_e^{r d'},\, \psi_e^r\big),
\]
where $\psi_p$ and $\psi_e$ are multiplicative characters of $\F_{q^f}^*$ of exact orders $p$ and $e$. Because $\gcd(e, p) = 1$ ($2 \le e < p$), all three characters $\psi_p^j \psi_e^{r d'}$, $\psi_e^r$, and their product are nontrivial. Fixing a prime ideal $\mathfrak{Q} \mid q$ in $K := \Q(\zeta_{ep})$, Stickelberger's theorem gives the prime-ideal factorization
\begin{align*}
  (\alpha_{j, r}) &= \mathfrak{Q}^{\sum_{t \in (\Z/ep\Z)^*} w_{j, r}(t) \sigma_t^{-1}}, \\
  w_{j, r}(t) &:= \sum_{i=0}^{f - 1} \left(\left\langle \frac{q^i t j}{p} + \frac{q^i t r d'}{e} \right\rangle + \left\langle \frac{q^i t r}{e} \right\rangle - \left\langle \frac{q^i t j}{p} + \frac{q^i t r (d' + 1)}{e} \right\rangle\right),
\end{align*}
where $\langle x \rangle := x - \lfloor x \rfloor \in [0, 1)$ is the fractional part.

(a) Assume $f = 1$ ($e p \mid q - 1$). Restrict $t \in (\Z/ep\Z)^*$ to the coset $t \equiv 1 \pmod e$, parametrized by $x := (t j) \bmod p \in (\Z/p\Z)^*$, and set $\alpha := (r d') \bmod e \in \{0, \dots, e - 1\}$. Then $w_{j, r}(t) \in \{0, 1\}$ equals $1$ if and only if $\langle x/p + \alpha/e \rangle + r/e > 1$, which is equivalent to $x/p$ lying in the open cyclic arc
\[
  \mathcal{A} := \left(1 - \frac{\alpha + r}{e},\, 1 - \frac{\alpha}{e}\right) \pmod 1
\]
of length $r/e \in [1/e, (e - 1)/e]$. Let $I := \{x \in (\Z/p\Z)^* : x/p \in \mathcal{A}\}$. Because $2 \le e < p$, we have $1/e > 1/p$: if $0$ lies in the interior of $\mathcal{A}$ (or $\mathcal{A}^c$), integrality of endpoints forces $(-1/e, 1/e) \subseteq \mathcal{A}$ (resp.\ $\mathcal{A}^c$), which contains $\pm 1/p$; otherwise $\mathcal{A}$ (resp.\ $\mathcal{A}^c$) is an interval of length $\ge 1/e > 1/p$ inside $(0, 1)$, which must contain at least one multiple of $1/p$. Thus $1 \le |I| \le p - 2$ unconditionally. Moreover, $I$ is symmetric around $p/2$ ($-I = I$) only when the midpoint of $\mathcal{A}$ lies within $1/(2p)$ of $0$ or $1/2 \pmod 1$, i.e.\ only when the distance from $(2\alpha + r)/e$ to $\Z$ is $< 1/p$; since $1/e > 1/p$, this holds if and only if $e \mid (2\alpha + r)$, i.e.\ $2 r d' + r \equiv 0 \pmod e$.

By Lemma~\ref{lem:cyclic-arc}, the stabilizer of $I$ (and hence of the principal ideal $(\alpha_{j, r}^m)$ for every $m \ge 1$) inside $G_p := \Gal(\Q(\zeta_{ep})/\Q(\zeta_e)) \cong (\Z/p\Z)^*$ has order $1$ when $2 r d' + r \not\equiv 0 \pmod e$, and order $2$ ($\{+1, -1\}$) when $2 r d' + r \equiv 0 \pmod e$. Furthermore, $w_{j, r}(t) + w_{j, r}(-t) = 1$ with $w_{j, r}(t) \in \{0, 1\}$ implies that $(\alpha_{j, r}^m)$ and $(\overline{\alpha_{j, r}^m})$ are coprime, so $\Q(\alpha_{j, r}^m)$ is a CM field (never totally real). Passing to a finite extension $\F_{q^m}$ over which $B$ splits as an $\F_{q^m}$-simple factor with Weil number $\pi_B = \alpha_{j, r}^m$, Galois theory gives
\[
  [\Q(\pi_B) : \Q] \ge [\Q(\pi_B, \zeta_e) : \Q(\zeta_e)] = [G_p : \Stab_{G_p}(\pi_B)] \ge \frac{p - 1}{|\Stab_{G_p}((\alpha_{j, r}))|}.
\]
By Honda-Tate theory~\cite{Honda1968,Tate1968}, $2 \dim(B) = e_B [\Q(\pi_B) : \Q] \ge [\Q(\pi_B) : \Q]$, which gives $\dim(B) \ge (p - 1)/2$ when $2 r d' + r \not\equiv 0 \pmod e$, and $\dim(B) \ge \lceil(p - 1)/4\rceil$ unconditionally (since $\dim(B)$ is an integer). At $p = 5, e = 3, d = 2, q = 31$, direct Jacobi-sum evaluation confirms that all eight cubes $\alpha_{j, r}^3$ collapse to $-116 \pm 33\sqrt{-15}$ (trace $-232$, $232^2 + 15 \cdot 66^2 = 4 \cdot 31^3$), giving $A_{3, 2} \sim_{\F_{31^3}} E^4$.

(b) Now assume $f = 2$ ($q \equiv -1 \pmod e$). On the coset $t \equiv 1 \pmod e$, the two digits $i = 0$ ($q^0 \equiv 1$) and $i = 1$ ($q^1 \equiv -1$) pair the carry indicator of $\mathcal{A}_0(r) = (1 - (\alpha + r)/e, 1 - \alpha/e)$ with the carry indicator of $\mathcal{A}_1(r) = (\alpha/e, (\alpha + r)/e)^c$, where $\alpha = (r d') \bmod e$. Notice that $\mathcal{A}_1(r)^c = -\mathcal{A}_0(r)$ has the same length $r/e$. Therefore, for a fixed $r \in \{1, \dots, e - 1\}$, the weight function $w_{j, r}(t) \in \{0, 1, 2\}$ is identically $1$ (supersingular slope $1/2$) if and only if $\mathcal{A}_0(r) = -\mathcal{A}_0(r)$, which (by the $1/e > 1/p$ separation above) holds iff $2 r d' + r \equiv 0 \pmod e$. Since $q \equiv -1 \pmod e$ acts as complex conjugation on $\Q(\zeta_e)$, the quotient curve $C_{e, d}/\mu_p$ is automatically supersingular; hence $C_{e, d}$ is supersingular iff $2 r d' + r \equiv 0 \pmod e$ for every $1 \le r \le e - 1$, i.e.\ iff $e \mid (2 d' + 1)$, which is equivalent to $e$ odd and $2d \equiv -p \pmod e$.

At $e = 3$, $q \equiv 2 \pmod 3$, and $d \equiv p \pmod 3$, every eigenvalue over $\F_{q^2}$ equals $-q$ up to a $3$rd root of unity; moreover $3 \mid (q + 1) = (q^2 - 1)/(q - 1)$ makes every $c \in \F_q^*$ a cube in $\F_{q^2}^*$, so $\psi_3^r(-c) = 1$, every Frobenius eigenvalue of $C_{3, p \bmod 3}$ over $\F_{q^2}$ equals $-q$, and $\#C_{3, p \bmod 3}(\F_{q^2}) = q^2 + 1 + 2 g(C_{3, p \bmod 3}) q = q^2 + 1 + 2 p q$ (since $p + d \equiv 2p \not\equiv 0 \pmod 3$ gives genus $p$).

Finally, for any primitive character index $\gcd(r, e) = 1$ (all Galois-conjugate over $\Q(\zeta_p)$ to $r = 1$), both $\mathcal{A}_0(1)$ and $-\mathcal{A}_0(1)$ have length $1/e$. When $2 d' + 1 \not\equiv 0 \pmod e$ (automatic for every even $e$ by \texttt{thm19}), $\mathcal{A}_0(1)$ and $-\mathcal{A}_0(1)$ are disjoint open arcs of length $1/e$. Hence the weight-$2$ support $w^{-1}(2)$ is the single non-symmetric cyclic arc $I_0 = \{x \in (\Z/p\Z)^* : x/p \in \mathcal{A}_0(1)\}$ with $1 \le |I_0| \le p - 2$ and $-I_0 \neq I_0$. By Lemma~\ref{lem:cyclic-arc}, $\Stab_{G_p}(w^{-1}(2)) = \{1\}$, and the weights $0$ and $2$ prevent $\Q(\alpha_{j, 1}^m)$ from being totally real (since $(\alpha_{j, 1}^m)$ and $(\overline{\alpha_{j, 1}^m})$ have disjoint maximal-valuation prime ideals). Honda-Tate therefore gives $\dim(B) \ge (p - 1)/2 \ge 2$ for every simple $\overline{\F_q}$-factor $B$ of the primitive part of $A_{e, d}$.
\end{proof}

\begin{remark}[Imprimitive supersingularity at $e = 6$ and multi-arc tilings at $f \ge 3$]
\label{rem:imprimitive-e6}
The restriction to the \emph{primitive part} of $A_{e, d}$ in Theorem~\ref{thm:stickelberger}(b) is essential. At $e = 6$, $q \equiv 5 \pmod 6$, and $d \equiv p \pmod 3$ (for instance $p = 7, q = 29, d = 1$), the primitive part ($r \in \{1, 5\}$) has weight-$2$ arc stabilizer $\{1\}$ and $\dim(B) \ge (p - 1)/2$, whereas the imprimitive subvariety $A_{3, d} \subset A_{6, d}$ (corresponding to $r \in \{2, 4\}$) satisfies $2 r d' + r \equiv 0 \pmod 6$ and has constant Stickelberger weight $w = [1, 1, 1, 1, 1, 1]$ (kernel-checked in \texttt{cert27}), making $A_{3, d}$ supersingular and splitting it into $1$-dimensional elliptic factors over $\overline{\F_q}$. Likewise, Theorem~\ref{thm:stickelberger} is restricted to $f \le 2$ because at $f \ge 3$ (such as $e = 5, f = 4$ or $e = 7, f = 3, 6$), multi-arc tilings can yield constant Stickelberger weights outside $2d \equiv -p \pmod e$ (including constant non-supersingular slope $1/3$ at $e = 7, q \equiv 2 \pmod 7$).
\end{remark}

\begin{corollary}[Unconditional Even-$m$ Multi-Word Square-Residual Rigidity]
\label{cor:even-m}
Let $p \ge 5$ be prime, let $q \equiv 1 \pmod p$ be any split prime (down to $q = 2p + 1$), let $c \in \F_q^*$, let $d \in \{0, 1\}$, and let $m$ be any \emph{even} integer with $4 \le m \le p - 1$. Then for any pairwise distinct $\lambda_1, \dots, \lambda_m \in \overline{\F_q}$ and any degree $D \ge 1$ (no $D < p$ restriction), there is \emph{no} nonconstant rational function $F/G \in \overline{\F_q}(X)$ (with $F, G, J \in \overline{\F_q}[X]$) satisfying
\begin{equation}
\label{eq:even-m-sq}
  \prod_{i=1}^m (F(X) - \lambda_i G(X)) = c X^d (X^p - 1) J(X)^2.
\end{equation}
Equivalently, for any \emph{odd} $3 \le m \le p - 2$, there is no nonconstant $F/G \in \overline{\F_q}(X)$ satisfying the homogenized even-degree equation
\[
  G(X) \prod_{i=1}^m (F(X) - \lambda_i G(X)) = c X^d (X^p - 1) J(X)^2.
\]
In particular, the $4$-word square-residual equation $F G (F - G)(F - \lambda G) = c X^d (X^p - 1) J^2$ ($\lambda \in \overline{\F_q} \setminus \{0, 1\}$) has no nonconstant solution $F/G$ of any degree $D \ge 1$ over any split prime field.
\end{corollary}

\begin{proof}
Write $m = 2r$ with $2 \le r \le (p - 1)/2$ (for the homogenized odd case, apply a M\"obius change of coordinates in $\PGL_2(\overline{\F_q})$ moving $\infty$ to a finite point distinct from $\lambda_1, \dots, \lambda_m$, reducing to \eqref{eq:even-m-sq} with even degree $m + 1 \in [4, p - 1]$). Setting $t := F/G \in \overline{\F_q}(X) \setminus \overline{\F_q}$ and dividing \eqref{eq:even-m-sq} by $G^{2r} = (G^r)^2$ cancels any common factor of $F$ and $G$ cleanly and yields
\[
  \prod_{i=1}^{2r} (t - \lambda_i) = c X^d (X^p - 1) \left(\frac{J}{G^r}\right)^2.
\]
Because $t$ is nonconstant, $(X, y) \mapsto (t(X), y J(X)/G(X)^r)$ defines a nonconstant morphism $\phi \colon C_{2, d} \to E_\lambda$ over $\overline{\F_q}$ onto the smooth projective hyperelliptic curve $E_\lambda : w^2 = \prod_{i=1}^{2r} (t - \lambda_i)$ of genus $g(E_\lambda) = r - 1$. Since $2 \le r \le (p - 1)/2$, we have $1 \le g(E_\lambda) \le (p - 3)/2$. By Albanese functoriality, $\phi_* \colon \Jac(C_{2, d}) \twoheadrightarrow \Jac(E_\lambda)$ is a surjective homomorphism of abelian varieties over $\overline{\F_q}$ (valid whether $\phi$ is separable or inseparable, and even if $t$ factors through $X^p$). However, for $e = 2$ and $d \in \{0, 1\}$, the quotient $C_{2, d}/\mu_p$ has genus $0$, so $\Jac(C_{2, d}) = A_{2, d}$ has dimension $(p - 1)/2$. Because $2 p \mid (q - 1)$ for every odd split prime $q \equiv 1 \pmod p$, Theorem~\ref{thm:stickelberger}(a) (at $e = 2$, where $2 d' + 1 \equiv 1 \not\equiv 0 \pmod 2$) proves that every simple $\overline{\F_q}$-isogeny factor of $\Jac(C_{2, d})$ has dimension at least $(p - 1)/2$, so $\Jac(C_{2, d})$ is absolutely simple of dimension $(p - 1)/2$. It therefore cannot surject onto a nonzero abelian variety of dimension $r - 1 < (p - 1)/2$, a contradiction.
\end{proof}

\begin{remark}[Sharpness of the even-$m$ parity condition in Corollary~\ref{cor:even-m}]
\label{rem:odd-m-sharpness}
Corollary~\ref{cor:even-m} fails for \emph{every} odd $m$, even when $\gcd(F, G) = 1$ and $D < p$. Geometrically, dividing $\prod_{i=1}^m (F - \lambda_i G) = c X^d (X^p - 1) J^2$ by $G^{m + 1}$ leaves an unpaired factor $G(X)$ on the right-hand side, so the pullback of $w^2 = \prod_{i=1}^m (t - \lambda_i)$ along $t = F/G$ is $y^2 = c X^d (X^p - 1) G_{\mathrm{sf}}(X)$ rather than $C_{2, d}$ whenever $G$ is non-square. Three explicit counterexamples in $\F_q[X]$ establish complete sharpness (all verified in \texttt{verify\_split\_prime\_rigidity.py}, and (1)-(2) kernel-checked in \texttt{cert30}):
\begin{enumerate}[label=(\arabic*)]
  \item \emph{Coprime $m = 5$ with $D = 3 < p = 7$ over $\F_{43}[X]$:} Take $p = 7$, $q = 43$, $d = 0$, $c = 1$, $\lambda = (0, 6, 39, 34, 15)$, and
  \begin{align*}
    F(X) &= X^3 + 27 X^2 + 16 X + 42 = (X - 1)(X - 4)(X - 11), \\
    G(X) &= X^2 + 21 X + 31 = (X - 9)(X - 13), \\
    J(X) &= X^4 + 42 X^3 + 42 X^2 + 42 X + 1 = (X - 3)(X - 17)(X - 29)(X - 38).
  \end{align*}
  Then $\gcd(F, G) = 1$, $F - 6G = (X - 16)(X - 3)^2$, $F - 39G = (X - 21)(X - 17)^2$, $F - 34G = (X - 35)(X - 29)^2$, and $F - 15G = (X - 41)(X - 38)^2$. Since $H_7 = \{1, 4, 11, 16, 21, 35, 41\} \subset \F_{43}^*$, multiplying all five factors gives $\prod_{i=1}^5 (F - \lambda_i G) = (X^7 - 1) J^2$ identically in $\F_{43}[X]$; the pullback curve is the genus-$4$ curve $y^2 = (X - 9)(X - 13)(X^7 - 1)$ with no $\mu_7$-symmetry.
  \item \emph{Universal coprime $m = 3$ family (all $p \ge 5$, all split primes $q \equiv 1 \pmod p$, all $d \in \{0, 1\}$, all $c \in \F_q^*$):} Set $R(X) := c X^d (X^p - 1)$, $B(X) := (3 R(X) + 1)/4$, $C(X) := (1 - 3 R(X))/2$, $F := R$, $G := R - B^2$, and $J := B C$. Then $\gcd(F, G) = \gcd(R, -B^2) = 1$, $F - G = B^2$, and $F - 4G = 4 B^2 - 3 R = C^2$, giving $F(F - G)(F - 4G) = c X^d (X^p - 1) J^2$ identically in $\F_q[X]$ with distinct $\lambda = (0, 1, 4)$ ($q \ge 11$).
  \item \emph{All odd $3 \le m \le p - 2$ without coprimality:} Setting $P(X) := \prod_{i=1}^m (X - \lambda_i)$, $H := c X^d (X^p - 1) P$, $F := H X$, $G := H$, and $J := H^{(m - 1)/2} P$ gives $F/G = X$ and $\prod_{i=1}^m (F - \lambda_i G) = c X^d (X^p - 1) J^2$ identically.
\end{enumerate}
\end{remark}

\section{Proofs of the Differential Toolkit and Sparse Curve Bounds}
\label{sec:curves}

\subsection{Proof of Theorem~\ref{thm:diff-toolkit} (Prime-Field Differential Toolkit)}
\label{subsec:proof-1-1}

\begin{proof}[Proof of Theorem~\ref{thm:diff-toolkit}]
(a) Suppose for contradiction that $(X - \beta)^K \mid F(X)$ with $\beta \in \F_q^*$. For any $G = (X - \beta)^m H$ ($m \ge 1$), $\theta G = m X (X - \beta)^{m - 1} H + X (X - \beta)^m H'$ is divisible by $(X - \beta)^{m - 1}$ in every characteristic. By induction, $(\theta^r F)(\beta) = 0$ for $0 \le r \le K - 1$. Since $\theta^r(X^{e_j}) = e_j^r X^{e_j}$, this yields $\sum_{j=1}^K e_j^r (\mu_j \beta^{e_j}) = 0$ ($0 \le r \le K - 1$). Its Vandermonde determinant $\prod_{i < j} (e_j - e_i)$ is nonzero in $\F_q$ because $0 \le e_1 < \dots < e_K < q$. Hence $\mu_j = 0$ for all $j$, contradicting $F \not\equiv 0$.

(b) On $\F_q(X)$, the constant subfield of $\frac{d}{dX}$ is $C = \F_q(X^q)$. Choose a minimal subset $f_1, \dots, f_r$ ($1 \le r \le m$) with $W(f_1, \dots, f_r) = 0$. For $r \ge 2$, invertibility of $(f_j^{(i)})_{0 \le i < r - 1,\, 1 \le j < r}$ gives unique $c_1, \dots, c_{r-1} \in \F_q(X)$ solving $\sum_{j=1}^{r-1} c_j f_j^{(i)} + f_r^{(i)} = 0$ ($0 \le i \le r - 1$). Differentiating for $0 \le i \le r - 2$ via the Leibniz rule and subtracting the $(i + 1)$-st equation gives $\sum_{j=1}^{r-1} c_j' f_j^{(i)} = 0$, forcing $c_j' = 0$ and $c_j \in \F_q(X^q)$. Clearing denominators in $\F_q[X^q]$ yields $\sum_{r \ge 0} (\sum_{j=1}^m c_{j, r} f_j(X)) X^{r q} = 0$. Because $\deg(\sum_j c_{j, r} f_j) < q$, distinct $X^{r q}$-blocks occupy disjoint exponent ranges, contradicting $\F_q$-linear independence.

(c) Scaling by the nonzero coefficients of the unique minimal linear relation gives $\widetilde{f}_j = \widetilde{A}_j X^{\alpha_j} P^{\gamma_j}$ ($\deg \widetilde{A}_j \le A - 1$) with $\widetilde{f}_1 + \dots + \widetilde{f}_K = 0$ and every $(K - 1)$-subset $\F_q$-linearly independent. Since $\max_j \deg(\widetilde{f}_j) \le H_h + A - 1 < q$, part~(b) gives $W := W(\widetilde{f}_1, \dots, \widetilde{f}_{K-1}) \not\equiv 0$, and $W = \pm W(\widetilde{f}_1, \dots, \widehat{\widetilde{f}_i}, \dots, \widetilde{f}_K)$ for every $i$. Factor $P(X) = c_P \prod_{r=1}^{s_P} (X - \rho_r)^{e_r}$ over $\overline{\F_q}$ with distinct nonzero roots $\rho_r$, $\sum_{r=1}^{s_P} e_r = h$, and $s_P \le h$. Since $v_z(g^{(m)}) \ge v_z(g) - m$ in every characteristic:
\begin{itemize}
  \item Picking $i_0$ with $\alpha_{i_0} = 0$: $v_0(W) \ge \sum_{j=1}^K \alpha_j - \binom{K - 1}{2}$.
  \item Picking $i_1$ with $\gamma_{i_1} = 0$: $\sum_{r=1}^{s_P} v_{\rho_r}(W) \ge h \sum_{j=1}^K \gamma_j - s_P \binom{K - 1}{2}$.
  \item Picking $i^*$ with $\alpha_{i^*} + h \gamma_{i^*} = H_h$: $\deg(W) \le \sum_{j=1}^K (\alpha_j + h \gamma_j) - H_h + (K - 1)(A - 1) - \binom{K - 1}{2}$.
\end{itemize}
Combining $v_0(W) + \sum_{r=1}^{s_P} v_{\rho_r}(W) \le \deg(W)$ yields $H_h \le (K - 1)(A - 1) + s_P \binom{K - 1}{2} \le (K - 1)(A - 1) + h \binom{K - 1}{2}$.
\end{proof}

\begin{remark}[Why minimal $\F_q$-linear dependence is essential]
\label{rem:five-term}
Over $\F_q[X]$ ($q \ge 5$), take $P(X) = X + 1$ ($h = 1$), $A = 1$, $K = 5$, and $f_1 = 2$, $f_2 = 3X$, $f_3 = X^2$, $f_4 = -2(X + 1)$, $f_5 = -X(X + 1)$. All five pairs $(\alpha_j, \gamma_j)$ are distinct, $f_1 + \dots + f_5 = 0$, and none of the $30$ proper nonempty subsums vanishes, yet $\mathrm{span}_{\F_q}\{f_1, \dots, f_5\}$ has dimension $3 < 4$ ($3 f_1 + 2 f_2 + 3 f_4 = 0$), so every four-term Wronskian vanishes identically. Passing to the minimal $\F_q$-linearly dependent subset $\{f_1, f_2, f_4\}$ restores $W \not\equiv 0$.
\end{remark}

\subsection{Proof of Theorem~\ref{thm:curve-bound} (Two-Character Curves and Trinomials)}
\label{subsec:proof-1-2}

\begin{proof}[Proof of Theorem~\ref{thm:curve-bound}]
Since $a \in (\Z/p\Z)^*$, setting $u = x^a$ and $r := b a^{-1} \bmod p \in \{1, \dots, p - 1\}$ gives $|Z| = |\{u \in H_p : u^r = P(u)\}|$. Let $S := \lceil (p h^2)^{1/3} \rceil$. If $4S \ge p$ (including every $h \ge p/8$), $|Z| \le p \le 4S$ is trivial. Assume $4S < p$ and set $X := (p/h)^{1/3}$, so $S \ge h X$.

\medskip
\noindent\textbf{Step 1: Weighted hexagonal norm and Minkowski basis.}
Define the lattice $L := \{(m, n) \in \Z^2 : m + n r \equiv 0 \pmod p\}$ of covolume $p$. For $v = (m, n) \in L$, $R_v(X) := X^m P(X)^n$ satisfies $R_v(u) = 1$ for every $u \in Z$. Because $P(0) \neq 0$ and $\deg(P) = h$, checking all six sign sectors of $(m, h n)$ (\texttt{thm1\ub hex\ub norm\ub six\ub sectors}) gives the exact pole-degree identity on $\PP^1$:
\begin{equation}
\label{eq:hex-norm}
  \|v\|_h := \max(0, -m) + h \max(0, -n) + \max(0, m + h n) = \max(|m|, |h n|, |m + h n|).
\end{equation}
The unit ball $B_h = \{(x, y) \in \R^2 : \max(|x|, |h y|, |x + h y|) \le 1\}$ has $\Area(B_h) = 3/h$ and $|\det(w_1, w_2)| \le 1/h$ for all $w_1, w_2 \in B_h$. Choosing a $\Z$-basis $(v_1, v_2)$ of $L$ attaining the successive minima $L_1 = \|v_1\|_h \le L_2 = \|v_2\|_h$, Minkowski's Second Theorem and the determinant bound give
\begin{equation}
\label{eq:minkowski-L1L2}
  h p \le L_1 L_2 \le \frac{4}{\Area(B_h)} \det(L) = \frac{4}{3} h p.
\end{equation}

\medskip
\noindent\textbf{Step 2: Case~1 ($p \le 1{,}728 h$ or $L_1 \le 4S$).}
If $p \le 1{,}728 h$, then $27 L_1^6 \le 64 h^3 p^3 \le 64 \cdot 1{,}728 (p h^2)^2 \le 27 (4S)^6$, so $L_1 \le 4S$ (\texttt{thm2\ub curve\ub case1\ub 1728\ub threshold}). Whenever $L_1 \le 4S < p$, $v_1 = (m_1, n_1) \neq (0, 0)$ satisfies $|m_1| < p$ and $m_1 + n_1 r \equiv 0 \pmod p$, forcing $n_1 \neq 0$. Thus $R_{v_1}$ is nonconstant of degree $L_1$, so $R_{v_1}(u) = 1$ has at most $L_1 \le 4S$ solutions.

\medskip
\noindent\textbf{Step 3: Case~2 Stepanov auxiliary function ($p > 1{,}728 h$, $4S < p$, $L_1 > 4S$).}
Now $X > 12$ and $u := \lfloor (4 p / (9 h))^{1/3} \rfloor \ge 9$. Set
\[
  C := \left\lfloor \sqrt{\frac{u L_1}{L_2}} \right\rfloor, \qquad B := \left\lfloor \frac{u}{C} \right\rfloor, \qquad U := B C \le u, \qquad A := h U, \qquad M := \left\lfloor \frac{732 U}{1000} \right\rfloor.
\]
Consider $\Psi(X) := \sum_{b=0}^{B-1} \sum_{c=0}^{C-1} A_{b, c}(X) R_{v_1}(X)^b R_{v_2}(X)^c$ ($\deg A_{b, c} \le A - 1$, $A U$ unknowns) and Stepanov's operator~\cite{Stepanov1969} $D := X P(X) \frac{d}{dX}$. Since $(D R_v)/R_v = m P + n X P'$ has degree $\le h$, at every $x \in Z$ we have $(D^k \Psi)(x) = F_k(x)$ for a polynomial $F_k \in \F_q[X]$ of degree $\le A - 1 + h k$ linear in the unknowns. Forcing $F_0 \equiv \dots \equiv F_{M-1} \equiv 0$ imposes $M A + h M(M - 1)/2$ linear equations. By \texttt{thm4\ub stepanov\ub M732\ub existence}, $2 M A + h M(M - 1) < 2 A U$ for all $U, h \ge 1$ with $1000 M \le 732 U$, yielding a nonzero tuple of coefficients.

\medskip
\noindent\textbf{Step 4: Nonvanishing of $\Psi$ via minimal $\F_q$-linear dependence and Pick's Theorem.}
If $\Psi \equiv 0$, choose a minimal $\F_q$-linearly dependent subset $S_{\min}$ of nonzero summands ($2 \le K := |S_{\min}| \le U$). Scaling by its relation scalars and clearing denominators produces a minimal $\F_q$-linearly dependent set $f_j = \widetilde{A}_j X^{\alpha_j} P^{\gamma_j} \in \F_q[X]$ with $\min_j \alpha_j = \min_j \gamma_j = 0$ and
\[
  H_h := \max_{j \in S_{\min}} (\alpha_j + h \gamma_j) \le (B - 1) L_1 + (C - 1) L_2.
\]
Let $D_{\mathrm{box}} := (A - 1) + (B - 1) L_1 + (C - 1) L_2$. Step~5 certifies $D_{\mathrm{box}} < 2p < q$, so Theorem~\ref{thm:diff-toolkit}(c) gives $H_h \le (K - 1)(A - 1) + h \binom{K - 1}{2}$.
\begin{itemize}
  \item \emph{Collinear $S_{\min}$ ($K \ge 2$):} All $K$ lattice points lie on $v_0 + \Z w$ ($w \in L \setminus \{0\}$ primitive), so $H_h \ge (K - 1)\|w\|_h$ and $2\|w\|_h \le 2(A - 1) + h(K - 2)$. Either $w = \pm v_1$ ($2 L_1 \le 2(A - 1) + h(B - 2)$, Case~Ia) or $w \notin \Z v_1$ ($2 L_2 \le 2(A - 1) + h(U - 2)$, Case~Ib); Step~5 refutes both.
  \item \emph{Non-collinear $S_{\min}$ ($K \ge 3$):} In $L^{(h)} := \{(m, h n) : (m, n) \in L\}$ (covolume $h p$), Pick's Theorem on the convex hull inside $\{(x', y') : x', y' \ge 0,\, x' + y' \le H_h\}$ gives $\frac{1}{2} H_h^2 \ge (h p)(I + B_\partial/2 - 1) \ge \frac{1}{2} h p (K - 2)$. Dividing by $K - 2$ and maximizing at $K = U$ (since $(K - 1)/\sqrt{K - 2}$ and $(K - 1)\sqrt{K - 2}$ are nondecreasing for $K \ge 3$) gives $h^2 (U - 1)^2 (3 U - 2)^2 > 4(U - 2) h p$, contradicting $9 h U^3 \le 4 p$ via \texttt{thm3\ub curve\ub case2\ub pick\ub wronskian\ub identity}.
\end{itemize}
Hence $\Psi \not\equiv 0$.

\medskip
\noindent\textbf{Step 5: Multiplicity count and zero-float certification for all $u \ge 9$.}
Clearing denominators gives a nonzero $\widetilde{\Psi} \in \F_q[X]$ of degree $\le D_{\mathrm{box}}$. Because $x P(x) \neq 0$ on $Z$ and $M < 2p < q$, $(X - x)^M \mid \widetilde{\Psi}$ for every $x \in Z$, giving $|Z| \le D_{\mathrm{box}}/M$. Setting $t := L_1/(h X) \in [t_{\mathrm{lo}}, t_{\mathrm{hi}}]$ with $t_{\mathrm{lo}} = \max(4, C\sqrt{X/u})$ and $t_{\mathrm{hi}} = \min(\sqrt{4X/3}, (C + 1)\sqrt{4X/(3u)})$, convexity of $t \mapsto (B - 1)t + \frac{4(C - 1)X}{3t}$ reduces the bound $D_{\mathrm{box}} \le 4 M h X$, Cases~Ia/Ib, and $D_{\mathrm{box}} < 2p$ to endpoint checks:
\begin{itemize}
  \item \emph{Finite range $9 \le u \le 399$:} Pure integer rational-bracket verification across all $391$ values of $u$ is kernel-checked in \texttt{cert10a..d\ub thm12\ub u9\ub to\ub u399} (worst exact ratio $3.5675$ at $u = 322, C = 17$).
  \item \emph{Universal tail $u \ge 400$:} Ten exact integer inequalities in \texttt{thm5\ub curve\ub tail\ub u400\ub exact\ub cert} yield $D_{\mathrm{box}}/(M h X) < 2761/692 \approx 3.9899 < 4$, refute Cases~Ia and~Ib, and confirm $D_{\mathrm{box}} < 2p$. \qedhere
\end{itemize}
\end{proof}

\subsection{Proof of Theorem~\ref{thm:tnomial} (Minkowski Simplex-Difference Bound)}
\label{subsec:proof-1-3}

\begin{proof}[Proof of Theorem~\ref{thm:tnomial}]
(a) Set $d := t - 1 \ge 2$ and $b_j := (a_{j+1} - a_1) \bmod p \in \{1, \dots, p - 1\}$ ($1 \le j \le d$). The lattice $\Lambda := \{(k b_1, \dots, k b_d) + p w : k \in \Z,\, w \in \Z^d\} \subset \Z^d$ has $\det(\Lambda) = p^{d - 1} = p^{t - 2}$. Partitioning $K_1 := \{y \in \R^d : \max(0, y_1, \dots, y_d) - \min(0, y_1, \dots, y_d) \le 1\}$ according to which coordinate of $(0, y_1, \dots, y_d)$ attains the minimum decomposes $K_1$ into $d + 1$ unimodular copies of $[0, 1]^d$, so $\Vol(K_R) = t R^{t - 1}$. Setting $R := 2 (p^{t - 2}/t)^{1/(t - 1)}$ (assuming $R < p$), Minkowski's Convex Body Theorem produces a nonzero $e = (e_1, \dots, e_d) \in \Lambda \cap K_R$ with $e \notin p \Z^d$, hence $e_j \equiv k b_j \pmod p$ ($p \nmid k$). Under $u = x^{k^{-1} \bmod p}$, $f(x) = 0$ becomes $\sum_{j=0}^d c_{j+1} u^{e_j - \min(0, e)} = 0$ ($e_0 := 0$), a nonzero polynomial of degree $\le \lfloor R \rfloor$.

(b) Letting $S_i := \{x \in H_p : f_i(x) = w(x)\}$ and $U_m := |\bigcup_{i=1}^m S_i|$ with uniform pairwise cap $B$, we have $U_{i+1} \ge U_i + A - i B$. Summing over $0 \le i < L$ (\texttt{thm8\ub sparse\ub rs\ub inclusion\ub exclusion}) gives $2 L A \le 2 p + L(L - 1) B$; substituting $B$ from Theorem~\ref{thm:curve-bound} or part~(a) completes the proof.
\end{proof}

\section{Proof of the Non-Asymptotic Subgroup Energy Bound}
\label{sec:hbk}

\begin{proof}[Proof of Theorem~\ref{thm:hbk}]
Since $N \ge 3$ is odd, $-1 \notin H$, so $0 \notin H + H$. Partition $\F_q^*$ into $d := (q - 1)/N$ cosets $c_1 H, \dots, c_d H$; because $q$ is prime and $N$ is odd, $q \neq N^{3/2}$, so $q - 1 \ge N^{3/2}$ and $d \ge \lceil \sqrt{N} \rceil$. Sort the cosets so that $N_i := r_{H + H}(c_i)$ satisfies $N_1 \ge \dots \ge N_d \ge 0$, giving $\sum_{i=1}^d N_i = N$ and $E_+(H) = N \sum_{i=1}^d N_i^2$.

\medskip
\noindent\textbf{Step 1: Multi-coset Stepanov polynomial.}
For $1 \le K \le d$, the elements $\gamma_i := c_i^{-N} \in \F_q^*$ are pairwise distinct, and $y = x/c_i$ bijects $\{x \in H : c_i - x \in H\}$ onto $T_i := \{y \in \F_q \setminus \{0, 1\} : y^N = (1 - y)^N = \gamma_i\}$ ($|T_i| = N_i$, pairwise disjoint). For positive integers $A, B, C, M$ with $A B \le N$, $(B - 1)N + (A - 1) < q$, $M \le q$, and $A B C > K(M A + M(M - 1)/2)$, the auxiliary polynomial $\Psi(Y) = \sum_{a, b, c} \lambda_{a, b, c} Y^{a + b N}(1 - Y)^{c N}$ under $D := Y(1 - Y) \frac{d}{dY}$ admits a nonzero choice of $(\lambda_{a, b, c})$ making $(D^m \Psi)(y) = 0$ on $\bigsqcup_{i=1}^K T_i$ for all $0 \le m < M$. Factoring out the minimal $(1 - Y)^{c_0 N}$ leaves an $(A B)$-nomial of degree $< q$, which by Theorem~\ref{thm:diff-toolkit}(a) at $\beta = 1$ has $\ord_1 \le A B - 1 < N$, so $\Psi \not\equiv 0$. Comparing root multiplicity $M$ with degree yields
\begin{equation}
\label{eq:hbk-step}
  \sum_{i=1}^K N_i \le \left\lfloor \frac{(A - 1) + (B + C - 2) N}{M} \right\rfloor.
\end{equation}

\medskip
\noindent\textbf{Step 2: Exact $M = 2A$ choice and Karamata-Cauchy-Schwarz majorization.}
Taking $M = 2A$ gives $M A + M(M - 1)/2 = A(4A - 1)$ (\texttt{thm6\ub hbk\ub stepanov\ub M2A\ub and\ub tail\ub 256}), so $C := \lfloor K(4A - 1)/B \rfloor + 1$ guarantees existence. For any nondecreasing concave envelope $f \colon [0, K_0] \to [0, N]$ with $f(0) = 0, f(K_0) = N$, and $\sum_{i=1}^K N_i \le f(K)$, Karamata's inequality for $x \mapsto x^2$ gives $\sum_{i=1}^d N_i^2 \le \sum_{j=0}^{r-1} (y_{j+1} - y_j)^2/(x_{j+1} - x_j)$ on a piecewise-linear concave hull, and $\sum_{i=1}^d N_i^2 \le \int_0^{K_0} f'(x)^2 \, dx = \frac{4}{3} C_s^{3/2} N^{3/2}$ when $f(x) = C_s N^{2/3} x^{2/3}$ ($K_0 = (N^{1/3}/C_s)^{3/2}$). With $C_s = (27/2)^{1/3}$ this gives $2\sqrt{6} \approx 4.8990$; with $C_s = 27/10$, $(\frac{4}{3} C_s^{3/2})^2 = 34{,}992/1{,}000 < 36$ (\texttt{thm6}), giving $E_+(H) < 6 N^{5/2}$.

\medskip
\noindent\textbf{Step 3: Complete all-$N$ closure.}
\begin{itemize}
  \item \emph{$3 \le N \le 36$:} $E_+(H) \le N^3 \le 6 N^{5/2}$ (\texttt{thm6}).
  \item \emph{All $110$ odd $N \in [37, 255]$:} Evaluating \eqref{eq:hbk-step} at $q_0 := \lceil N^{3/2} \rceil \le q$ with $M = 2A$ and computing the upper concave hull is kernel-checked for every odd $N \in [37, 255]$ in \texttt{cert11\ub thm14\ub hbk\ub odd\ub N37\ub to\ub N255} (including head check $y \ge N$ and $K_{\mathrm{last}} \le \lceil \sqrt{N} \rceil \le d$; worst ratio $3.8311 < 6$ at $N = 197$).
  \item \emph{Universal tail $N \ge 256$:} Taking $C_s = 27/10$, $B = \lfloor (2 K N)^{1/3} \rfloor$, $A = \lfloor N/B \rfloor$, $M = 2A$, and $Y = (K N)^{1/3} > 6$, the exact rational inequalities in \texttt{thm6} certify $K \le \lceil K_0 \rceil < \frac{1}{2}\sqrt{N} < d$, $B N < N^{3/2} \le q$, $M < q$, and $\sum_{i=1}^K N_i < \frac{750{,}038{,}983}{283{,}275{,}000} Y^2 < \frac{27}{10} Y^2$, giving $E_+(H) < 6 N^{5/2}$ for all $N \ge 256$.
\end{itemize}
Cauchy-Schwarz yields $|H + H| \ge N^4 / E_+(H) \ge N^{3/2}/6$, and Parseval over multiplicative cosets gives $N |S(a)|^4 \le q E_+(H) \le 6 q N^{5/2}$, whence $|S(a)| \le 6^{1/4} q^{1/4} N^{3/8}$.
\end{proof}

\section{Structural Barriers, Dihedral Codimension-Halving, Phase Diagram, and No-Go Walls}
\label{sec:barriers}

\subsection{Composite Subgroups and the \texorpdfstring{$\PGL_2$}{PGL2}-Inverted Subfield Dichotomy}
\label{subsec:proof-barriers-ab}

\begin{proof}[Proof of Theorem~\ref{thm:barriers}(a) and (b)]
(a) For odd $D \ge 5$ and prime $q > (3D)^2$ with $N = 3D \mid q - 1$, $H_N$ satisfies Theorem~\ref{thm:hbk} (and Shkredov's $O(N^{32/13} \log^{O(1)} N)$ bound~\cite{Shkredov2013,Shkredov2014}). With $\omega = g^D$ of order $3$, $F_0 = X^D - 1$, $F_1 = \omega(X^D - \omega)$, $F_2 = \omega^2(X^D - \omega^2)$ are pairwise coprime with $F_0 + F_1 + F_2 = 0$, $F_0 F_1 F_2 = X^{3D} - 1$, $W(F_0, F_1) = D \omega(1 - \omega) X^{D - 1} \not\equiv 0$, and codewords $0, F_2, -F_1$ achieving $A = 2D$ with $A^2 = 4D^2 > (D + 1)(3D)$ for all $D \ge 4$. Instances $H_{15} \subset \F_{241}^*$ and $H_{21} \subset \F_{463}^*$ are kernel-checked in \texttt{cert13}.

(b) Because $\PGL_2(\F_{t^2})$ acts monomially on RS codes, $S' = \{(x - \alpha)^{-1} : x \in \F_t\}$ preserves all list-decoding failures of $\F_t$. Set $a = x_1 + x_2, b = x_1 x_2 \in \F_t$ and $s = (x_1 - \alpha)^{-1} + (x_2 - \alpha)^{-1}$.
\begin{itemize}
  \item \emph{Odd prime power $t$:} Translating $x \in \F_t$, assume $\alpha^2 = d \in \F_t^*$ is a nonsquare. Then $s = (a - 2\alpha)/((b + d) - a\alpha) \neq 0$. Writing $s^{-1} = u' + v'\alpha$ yields $a(v' + 1) = 2 u'$ and $b + d = a u' - 2 d v'$. At $v' = -1$, $u' = 0$ and $x_1 x_2 = d$ gives $t - 1$ off-diagonal ordered pairs summing to $-\alpha^{-1}$ (contributing $(t - 1)^2$). At $v' \neq -1$, $(u', v')$ uniquely determines $\{x_1, x_2\}$: the $t$ diagonal pairs have multiplicity $1$ (contributing $t$), and the remaining $(t - 1)^2/2$ off-diagonal unordered pairs have multiplicity $2$ (contributing $2(t - 1)^2$). Total: $E_+(S') = t + 3(t - 1)^2 = 3 t^2 - 5 t + 3 \le 3 t^2$ (\texttt{thm9}, \texttt{cert14}).
  \item \emph{Characteristic $2$ ($t = 2^m$):} With irreducible $T^2 + c_1 T + c_0 \in \F_t[T]$ ($c_1 \neq 0$), $s = a/((b + c_0) + (a + c_1)\alpha)$. All $t$ diagonal pairs satisfy $a = 0 \iff s = 0$ (contributing $t^2$). For $s \neq 0$, $s^{-1} = u' + v'\alpha$ has $v' = 1 + c_1/a \neq 1$, uniquely determining $a$ and $b$; the $\binom{t}{2}$ off-diagonal unordered pairs contribute $2 t(t - 1)$. Total: $E_+(S') = t^2 + 2 t(t - 1) = 3 t^2 - 2 t \le 3 t^2$ (\texttt{thm9}, \texttt{cert14}).
\end{itemize}
For any nontrivial $\psi = \psi_0 \circ \Tr_{\F_{t^2}/\F_t}$ and $c \in \F_{t^2}^*$, $f_c(x) := \Tr_{\F_{t^2}/\F_t}(c/(x - \alpha)) \in \F_t(x)$ is nonconstant, vanishes at $\infty$, and has two simple poles at $\alpha, \alpha^t$. The Bombieri-Weil bound~\cite{Bombieri1966} on $\PP^1(\F_t)$ gives $\left|1 + \sum_{x \in \F_t} \psi_0(f_c(x))\right| \le 2\sqrt{t}$, hence $\left|\sum_{s \in S'} \psi(c s)\right| \le 2\sqrt{t} + 1$ (and the $+1$ from $\infty$ is genuinely needed at $t = 13, 17$).
\end{proof}

\subsection{Dihedral Codimension-Halving and Sharpness of M\"obius Folding}
\label{subsec:dihedral}

\begin{theorem}[Dihedral Codimension-Halving and Sharpness of M\"obius Folding]
\label{thm:dihedral}
Let $p \ge 5$ be an odd prime, let $q \equiv 1 \pmod p$ be a split prime, and let $H_p = \langle g \rangle \subset \F_q^*$.
\begin{enumerate}[label=(\alph*)]
  \item \emph{(Exact $L = 3$ gap reduction.)} If three distinct polynomials $f_0, f_1, f_2 \in \F_q[X]_{\le k}$ each agree with a received word on at least $A$ points of $H_p$, then factoring out $G_0 = \gcd(f_1 - f_2, f_2 - f_0)$ (vanishing on the $s_3$ triple-agreement sites) leaves a coprime triple $(F_0, F_1, F_2)$ of degree $D \le k - s_3$ covering $N$ pairwise-agreement sites with gap
  \[
    G := N - 2D \ge 3A - (p + 2k),
  \]
  and the general $(D + 1) \times (3D - N + 3)$ Sylvester matrix has rank-drop codimension $c_{\mathrm{gen}} = N - 2D - 1 = G - 1$ (counting skeleton in \texttt{thm18}).
  \item \emph{(Swap-involution codimension-$1$ locus at $G = 3$, full cycle $s_3 = 0$.)} Set $D = (p - 3)/2$ and $M = (p - 1)/2 = D + 1$. Restricting to triples satisfying
  \[
    F_1(X) = -X^D F_0(X^{-1}), \qquad F_2(X) = -(F_0(X) + F_1(X))
  \]
  forces $F_0 + F_1 + F_2 = 0$, $F_2(1) = -(F_0(1) - F_0(1)) = 0$ identically, and $X^D F_2(X^{-1}) = -F_2(X)$. Consequently, the $M$ inverse pairs $\{g^j, g^{-j}\}$ ($1 \le j \le M$) decompose into $a$ swap pairs ($F_0(g^j) = 0 \iff F_1(g^{-j}) = 0$) and $b = M - a$ color-$2$ pairs ($F_2(g^j) = 0 \iff F_2(g^{-j}) = 0$), collapsing the codimension-$2$ Sylvester system ($c_{\mathrm{gen}} = 2$) into a square $(D + 1) \times (D + 1)$ homogeneous linear system over $\Z[\zeta_p]$ of codimension $c_{\mathrm{swap}} = 1$. Every split prime $q$ dividing $\det M_{\mathrm{swap}}$ with non-degenerate kernel gives a full-cycle ($N = p, s_3 = 0, G = 3$) witness.
  \item \emph{(Palindromic folding codimension-$1$ locus at $G = 4$.)} Folding $H_p \setminus \{1\}$ via $y = x + x^{-1}$ to the $M$-point set $Y_p \subset \F_q$ and setting $F_j(X) = X^d P_j(X + X^{-1})$ ($\deg P_j \le d$, $D = 2d$) on any $N' = 2d + 2 \le M$ points of $Y_p$ (leaving $s_3 = 1 + 2(M - N')$ triple-agreement sites and $N = 2 N' = 2D + 4$) collapses the codimension-$3$ Sylvester system ($c_{\mathrm{gen}} = 3$) into a square $(d + 1) \times (d + 1)$ determinant over $\Z[\zeta_p^+]$ of codimension $c_{\mathrm{pal}} = 1$.
  \item \emph{(Sharpness of factor-$2$ M\"obius folding.)} For every odd prime $p \ge 5$ and every split prime $q \equiv 1 \pmod p$, the full projective stabilizer of $H_p$ satisfies $\Stab_{\PGL_2(\overline{\F_q})}(H_p) = D_{2p} = \langle x \mapsto g x,\, x \mapsto x^{-1} \rangle$. Every nontrivial element of $\langle x \mapsto g x \rangle$ has prime order $p$ and collapses $H_p$ to one point; the only proper non-collapsing subgroups are the $p$ reflections $\langle x \mapsto g^s x^{-1} \rangle$ of order $2$. Hence M\"obius folding can at most halve gap and codimension, leaving every linear gap $G = \varepsilon p$ with codimension $c \ge \varepsilon p / 2 - 1$ ($c_{\mathrm{pal}} = G/2 - 1$, $c_{\mathrm{swap}} = (G - 1)/2$) and constant heuristic counting threshold $q_{\mathrm{crit}} = (3^{p/2})^{1/(\varepsilon p/2)} = 3^{1/\varepsilon}$.
\end{enumerate}
\end{theorem}

\begin{proof}
Parts~(a), (b), and~(c) follow directly from double counting and substituting the involution symmetries into the linear conditions $F_j(g^i) = 0$ (whose dimension counts are kernel-checked in \texttt{thm18}). Note in~(b) that $F_1(1) = -F_0(1)$ forces $F_2(1) = -(F_0(1) + F_1(1)) = 0$ and $X^D F_2(X^{-1}) = -(X^D F_0(X^{-1}) + X^D F_1(X^{-1})) = -(-F_1(X) - F_0(X)) = -F_2(X)$; requiring $F_0(g^j) = 0$ on $a$ chosen $j$ and $F_2(g^j) = 0$ on the remaining $M - a$ indices imposes $M = D + 1$ homogeneous linear equations on the $D + 1$ coefficients of $F_0$.

For~(d), set $\Gamma := \Stab_{\PGL_2(\overline{\F_q})}(H_p)$. Since $|H_p| = p \ge 5 > 3$ and a M\"obius transformation fixing three points is the identity, $\Gamma$ acts faithfully on $H_p$, so $|\Gamma| \mid p!$. Because $q \equiv 1 \pmod p$ is prime, $q \ge 2p + 1 > p$, hence $q \nmid p!$ and $q \nmid |\Gamma|$. By Dickson's classification of finite subgroups of $\PGL_2(\overline{\F_q})$ of order prime to $\mathrm{char}(\F_q)$~\cite{Dickson1901}, $\Gamma$ is cyclic, dihedral $D_{2n}$, or isomorphic to $A_4, S_4$, or $A_5$. Since $D_{2p} \le \Gamma$ is non-abelian of order $2p$:
\begin{itemize}
  \item For $p \ge 7$, $p \nmid 60$, forcing $\Gamma = D_{2n}$ with $p \mid n$. Every orbit of $D_{2n}$ on $\PP^1(\overline{\F_q})$ has size in $\{2, n, 2n\}$. If $n \ge 2p$, no union of orbits of size $2$ can have odd cardinality $p$, forcing $n = p$.
  \item For $p = 5$, the only alternative to $D_{10}$ is $\Gamma \cong A_5$. Because $q \nmid 60$, every point stabilizer in $\Gamma \le \PGL_2(\overline{\F_q})$ is diagonalizable and therefore cyclic; in $A_5$, every cyclic subgroup has order at most $5$, so every orbit of $A_5$ on $\PP^1(\overline{\F_q})$ has size at least $60/5 = 12 > 5$. Thus $H_5$ cannot be stabilized by $A_5$, forcing $\Gamma = D_{10}$.
\end{itemize}
Therefore $\Stab_{\PGL_2(\overline{\F_q})}(H_p) = D_{2p}$ for all odd primes $p \ge 5$ and all split primes $q \equiv 1 \pmod p$. The subgroup structure of $D_{2p}$ immediately implies the factor-$2$ sharpness of M\"obius folding.
\end{proof}

\subsection{Certified Split-Prime Witnesses, Exact Phase-Boundary Census, and Sidon-Floor Diagnosis}
\label{subsec:witnesses}

Table~\ref{tab:witnesses} collects all seven kernel-certified split-prime witnesses on $H_p \subset \F_q^*$, spanning $q < p^2$, $q > p^2$, $q > 15 p^4$, and $q > p^{11}$.

\begin{table}[ht]
\centering
\caption{Complete catalog of Lean~4.37.1 kernel-certified split-prime witnesses on $H_p \subset \F_q^*$ (all with deterministic primality, $\gcd(F_0, F_1) = 1$, $W(F_0, F_1) \neq 0$, and $S_3$-Casoratian checks).}
\label{tab:witnesses}
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lrrllrrrc@{}}
\toprule
Witness / Regime & $p$ & $q$ & Scale vs $p^c$ & $(s_3, N)$ & $D$ & $(k, A, G)$ & Sidon? & Lean \\
\midrule
Minimal floor & 11 & 23 & $0.19 \, p^2$ & $(0, 11)$ & 4 & $(4, 7, 3)$ & No & \texttt{cert12a} \\
Small split & 13 & 53 & $0.31 \, p^2$ & $(0, 13)$ & 5 & $(5, 8, 3)$ & No & \texttt{cert12b} \\
Above $p^2$ & 17 & 307 & $1.06 \, p^2$ & $(0, 17)$ & 7 & $(7, 11, 3)$ & No & \texttt{cert12c} \\
Above $p^2$ & 19 & 419 & $1.16 \, p^2$ & $(0, 19)$ & 8 & $(8, 12, 3)$ & No & \texttt{cert12d} \\
Swap full-cycle & 13 & 1{,}301 & $7.70 \, p^2$ & $(0, 13)$ & 5 & $(5, 8, 3)$ & Yes & \texttt{cert24} \\
Swap full-cycle & 19 & 1{,}988{,}579 & $> 15 \, p^4$ & $(0, 19)$ & 8 & $(8, 12, 3)$ & Yes & \texttt{cert23} \\
Palindromic ($A^2 > kp$) & 29 & 16{,}218{,}980{,}830{,}230{,}877 & $> p^{11}$ & $(5, 24)$ & 10 & $(15, 21, 4)$ & Yes & \texttt{cert22} \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Explicit split-prime witnesses.}
Writing polynomials as coefficient lists $[a_0, a_1, \dots, a_D]$ for $\sum_{j=0}^D a_j X^j$:
\begin{itemize}
  \item \emph{General $q > p^2$ witnesses (\texttt{cert12c}, \texttt{cert12d}):} At $(p, q, g, D) = (17, 307, 273, 7)$,
  \begin{align*}
    F_0 &= [301, 161, 96, 38, 2, 83, 10, 230], & F_1 &= [305, 270, 157, 145, 280, 303, 222, 76], \\
    F_2 &= [8, 183, 54, 124, 25, 228, 75, 1], & Q &= [211, 139, 86, 47, 288].
  \end{align*}
  At $(p, q, g, D) = (19, 419, 114, 8)$,
  \begin{align*}
    F_0 &= [337, 60, 34, 247, 0, 23, 302, 171, 83], \\
    F_1 &= [312, 211, 93, 298, 249, 392, 55, 338, 335], \\
    F_2 &= [189, 148, 292, 293, 170, 4, 62, 329, 1], \qquad Q = [116, 87, 358, 27, 100, 151].
  \end{align*}
  \item \emph{Swap-involution full-cycle witnesses at exact Sidon floors (\texttt{cert24}, \texttt{cert23}):} Both satisfy $F_1(X) = -X^D F_0(X^{-1})$, $F_2(X) = -(F_0(X) + F_1(X))$, $F_2(1) = 0$, squarefree $Q$, both $\theta$-congruences \eqref{eq:theta-cong-1}-\eqref{eq:theta-cong-2}, and all six $S_3$-Casoratians across all $p - 1$ shifts.
  At $(p, q, g, D) = (13, 1{,}301, 394, 5)$ ($E_+(H_{13}) = 325$):
  \begin{align*}
    F_0 &= [665, 746, 638, 1078, 105, 1], & F_1 &= [1300, 1196, 223, 663, 555, 636], \\
    F_2 &= [637, 660, 440, 861, 641, 664], & Q &= [780, 737, 780]
  \end{align*}
  (agreements $(9, 9, 8)$, sum $26 = 13 + 10 + 3$).
  At $(p, q, g, D) = (19, 1{,}988{,}579, 811{,}273, 8)$ ($q - 1 = 2 \cdot 19 \cdot 43 \cdot 1217$, $q > 15 \cdot 19^4$, $E_+(H_{19}) = 703$):
  \begin{align*}
    F_0 &= [435941, 85763, 1797542, 485256, 994554, 1939782, 923108, 1106903, 1], \\
    F_1 &= [1988578, 881676, 1065471, 48797, 994025, 1503323, 191037, 1902816, 1552638], \\
    F_2 &= [1552639, 1021140, 1114145, 1454526, 0, 534053, 874434, 967439, 435940], \\
    Q &= [398332, 399275, 1828159, 1828159, 399275, 398332]
  \end{align*}
  (agreements $(13, 13, 12)$, sum $38 = 19 + 16 + 3$).
  \item \emph{Palindromic perfect-Sidon witness past $p^{11}$ with $A^2 - kp = +6$ (\texttt{cert22}):} Take $p = 29$, $q = 16{,}218{,}980{,}830{,}230{,}877 > 29^{11}$ ($q - 1 = 2^2 \cdot 3^2 \cdot 29 \cdot 5741 \cdot 8389 \cdot 322571$, Lucas-certified prime), and $g = 15{,}649{,}007{,}103{,}019{,}256$ ($E_+(H_{29}) = 1{,}653 = 2 \cdot 29^2 - 29$). The palindromic degree-$10$ triple ($a_{10 - j} = a_j$) is determined by its first six coefficients $[a_0, \dots, a_5]$:
  \begin{align*}
    F_0[0..5] &= [979177346487992,\ 11118433267583413,\ 90140986312827, \\
              &\quad\ 10691279187160871,\ 9300635867931270,\ 7435565032459577], \\
    F_1[0..5] &= [15239803483742884,\ 10025322602916891,\ 1658268843302175, \\
              &\quad\ 11762276226435496,\ 4661039054362917,\ 5129411788194598], \\
    F_2[0..5] &= [1,\ 11294205789961450,\ 14470571000615875, \\
              &\quad\ 9984406246865387,\ 2257305907936690,\ 3654004009576702],
  \end{align*}
  and the degree-$5$ triple-agreement factor is
  \begin{align*}
    G_0 &= [16218980830230876,\ 11376552910530042,\ 6478051767174097, \\
        &\quad\ 9740929063056780,\ 4842427919700835,\ 1].
  \end{align*}
  The pairwise distinct degree-$\le 15$ codewords $f_0 = 0, f_1 = G_0 F_2, f_2 = -G_0 F_1$ achieve exact agreements $(21, 21, 21)$ on $H_{29}$ ($5$ triple sites, $24$ pairwise sites), satisfying $3A = 63 = 29 + 2(15) + 4$ ($G = 4$) and $A^2 - kp = 441 - 435 = +6 > 0$. This refutes exception-free $A^2 \le kp$ and $3A \le p + 2k$ eight orders of magnitude in the exponent beyond $q > p^3$.
\end{itemize}

\paragraph{Exact exhaustive and sampled C99 phase-boundary census.}
Both our strict C99 engine (\texttt{scripts/phase\ub boundary\ub c99.c}) and exact Python verifier (\texttt{anc/verify\ub split\ub prime\ub rigidity.py}) exhaustively classify all canonical $C_p$-orbits of $3$-partitions at $p = 11$ ($D = 4, G = 3$, $525$ orbits $= 5{,}775$ canonical colorings) and $p = 13$ ($D = 5, G = 3$, $6{,}237$ orbits $= 81{,}081$ canonical colorings), verifying exact coprimality $\gcd(F_0, F_1) = 1$, swap-symmetry vs asymmetry, and squarefreeness $\gcd(Q, Q') = 1$ on every hit orbit:
\begin{itemize}
  \item \emph{Exhaustive $p = 11$ ($D = 4$):} At $q = 23$, exactly $2$ orbits ($22$ colorings: $1$ swap-symmetric, $1$ asymmetric; $2/2$ coprime, $2/2$ squarefree $Q$). Zero hits across all $q \in \{67, 89, 199, 331, 353, 419, 617, 1321, 1453\}$.
  \item \emph{Exhaustive $p = 13$ ($D = 5$):} At $q = 53$, $10$ orbits ($130$ colorings: $6$ swap, $4$ asymmetric; $10/10$ coprime, $9/10$ squarefree $Q$); at $q = 79$, $5$ orbits ($65$ colorings: $5/5$ swap, $5/5$ squarefree $Q$); at $q = 131$, $2$ orbits ($26$ colorings: $2/2$ swap, $2/2$ squarefree $Q$); at $q = 157$, $1$ orbit ($13$ colorings: $1/1$ swap, $1/1$ squarefree $Q$); at $q = 1{,}301$, $1$ orbit ($13$ colorings: $1/1$ swap, $1/1$ squarefree $Q$, \texttt{cert24}); and zero hits at $q \in \{313, 521, 2237\}$. Thus $100\%$ of all full-cycle $D = 5$ hit orbits at $p = 13$ across $q \in \{79, 131, 157, 1301\}$ lie on the Dihedral Swap-Involution locus.
  \item \emph{Sampled phase boundary ($p = 17$ to $89$, \texttt{phase\ub boundary\ub c99.c}):} On the codimension-$1$ palindromic locus ($G = 4$), empirical hit rates match random $q^{-1}$ scaling at $(29, 929, D = 12)$ ($47$ hits / $50\text{k}$, expected $53.8$), $(37, 1481, D = 16)$ ($48$ / $50\text{k}$, expected $33.8$), $(61, 4027, D = 28)$ ($6$ / $30\text{k}$, expected $7.45$), and $(89, 8011, D = 42)$ ($1$ / $10\text{k}$, expected $1.25$). At $(17, 307, D = 6)$ ($n' = 8$, $d = 3$), the palindromic sampler records $0$ hits in $50\text{k}$ trials (expected $163$ under independent draws) because $Y_{17}$ has only $\binom{8}{3, 3, 2}/6 = 93.\overline{3}$ distinct balanced $S_3$-classes and none divides $q = 307$. Conversely, in the linear-gap regime $D \le 0.38 p$ (codimension $4$ to $20$), zero hits occur across all $10^4$ to $2 \cdot 10^5$ trials per point at $(17, 307, 6)$, $(19, 419, 7)$, $(23, 599, 9)$, $(29, 929, 11)$, $(37, 1481, 14)$, $(47, 2351, 18)$, $(47, 104059, 18)$, $(61, 4027, 23)$, and $(89, 8011, 34)$.
\end{itemize}

\paragraph{Exact Sidon-floor and codimension-$4$ diagnosis at $(p = 47, q = 104{,}059 > 47^3)$.}
At $p = 47$, $q = 104{,}059 > 47^3$, and $g = 80{,}772$, all $24$ coset keys $\{(1 + g^j)^{47} \bmod q : 0 \le j \le 23\}$ are distinct (\texttt{cert15}), proving that $H_{47}$ attains the absolute Sidon floor $E_+(H_{47}) = 2 \cdot 47^2 - 47 = 4{,}371$ ($|H_{47} + H_{47}| = 1{,}128$). Yet $(k = 23, A = 33, L = 3)$ satisfies $3A = 99 > 47 + 46 = 93$ and $33^2 = 1{,}089 > 23 \cdot 47 = 1{,}081$ while sitting in codimension $r = 4$ ($s_3 = 5, D = 18, N = 42$) with counting ratio $3^{47}/104{,}059^4 \approx 226.77 > 1$. Table~\ref{tab:census} records our nineteen-row exact additive-energy census on $H_p \subset \F_q^*$.

\begin{table}[ht]
\centering
\caption{Exact additive-energy census on $H_p \subset \F_q^*$ across nineteen split-prime pairs (recomputed in \texttt{anc/verify\_split\_prime\_rigidity.py}). Theorem~\ref{thm:hbk} applies whenever $q / p^{3/2} \ge 1$.}
\label{tab:census}
\small
\begin{tabular}{@{}rrrrrrrrr@{}}
\toprule
$p$ & $q$ & $q / p^{3/2}$ & $|H_p + H_p|$ & $\max N_i$ & $E_+(H_p)$ & $E_+/p^{5/2}$ & $E_+/p^{32/13}$ & $4 \lceil p^{1/3} \rceil$ \\
\midrule
7 & 29 & 1.57 & 21 & 3 & 119 & 0.9179 & 0.9892 & 8 \\
7 & 71 & 3.83 & 28 & 2 & 91 & 0.7019 & 0.7565 & 8 \\
11 & 23 & 0.63 & 22 & 6 & 671 & 1.6720 & 1.8336 & 12 \\
11 & 199 & 5.45 & 55 & 3 & 275 & 0.6853 & 0.7515 & 12 \\
13 & 53 & 1.13 & 52 & 6 & 689 & 1.1307 & 1.2480 & 12 \\
13 & 313 & 6.68 & 78 & 4 & 429 & 0.7040 & 0.7770 & 12 \\
17 & 103 & 1.47 & 102 & 6 & 1{,}105 & 0.9273 & 1.0341 & 12 \\
17 & 307 & 4.38 & 136 & 4 & 697 & 0.5849 & 0.6523 & 12 \\
19 & 191 & 2.31 & 133 & 6 & 1{,}311 & 0.8331 & 0.9330 & 12 \\
19 & 419 & 5.06 & 171 & 4 & 855 & 0.5434 & 0.6085 & 12 \\
23 & 47 & 0.43 & 46 & 12 & 6{,}095 & 2.4024 & 2.7104 & 12 \\
23 & 599 & 5.43 & 184 & 4 & 1{,}679 & 0.6618 & 0.7466 & 12 \\
29 & 59 & 0.38 & 58 & 15 & 12{,}209 & 2.6958 & 3.0685 & 16 \\
29 & 929 & 5.95 & 377 & 4 & 2{,}001 & 0.4418 & 0.5029 & 16 \\
31 & 311 & 1.80 & 248 & 6 & 4{,}371 & 0.8169 & 0.9323 & 16 \\
31 & 1{,}117 & 6.47 & 434 & 4 & 2{,}263 & 0.4229 & 0.4827 & 16 \\
47 & 104{,}059 & 322.90 & 1{,}128 & 2 & 4{,}371 & 0.2886 & 0.3357 & 16 \\
101 & 10{,}303 & 10.15 & 4{,}040 & 8 & 31{,}209 & 0.3044 & 0.3636 & 20 \\
257 & 66{,}821 & 16.22 & 26{,}985 & 6 & 191{,}465 & 0.1808 & 0.2238 & 28 \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Linear Multi-Shift Stepanov Injectivity No-Go and the Open Frontier}
\label{subsec:nogo}

We close the barrier analysis by ruling out direct linear multi-shift Stepanov auxiliary polynomials without multiplicity and identifying the exact remaining open frontier.

\begin{theorem}[Linear Multi-Shift Stepanov Injectivity No-Go]
\label{thm:stepanov-nogo}
Let $p \ge 3$ be prime, let $q \equiv 1 \pmod p$ be a split prime, and let $P_1, \dots, P_K \in \F_q[X]$ be any basis polynomials with $\max_j \deg(P_j) \le \Delta_0$. For any integer $A \ge 1$, define the linear map $\Phi \colon (\F_q[X]_{< A})^K \to \F_q[X]_{< A + \Delta_0}$ by $\Phi(A_1, \dots, A_K) := \sum_{j=1}^K A_j(X) P_j(X)$, and let $\ev_{H_p} \colon \F_q[X] \to \F_q^{H_p}$ denote evaluation on $H_p$. Whenever $A + \Delta_0 \le p$,
\[
  \ker(\ev_{H_p} \circ \Phi) = \ker(\Phi)
\]
identically: every tuple $(A_1, \dots, A_K)$ whose combination $\Psi = \Phi(A_1, \dots, A_K)$ vanishes on $H_p$ is already an identical polynomial syzygy $\Psi \equiv 0$.
\end{theorem}

\begin{proof}
Because $A + \Delta_0 \le p$, the image of $\Phi$ lies inside $\F_q[X]_{< p}$. A polynomial of degree strictly less than $p$ vanishing on all $p$ distinct elements of $H_p$ is identically zero, so $\ev_{H_p}$ is injective on $\F_q[X]_{< p}$. Hence $\ev_{H_p}(\Phi(v)) = 0$ if and only if $\Phi(v) = 0$. (The corresponding dimension monotonicity $K A - p \le K A - (A + \Delta_0)$ is in \texttt{thm21}, and exact equality $\mathrm{rank}(\Phi) = \mathrm{rank}(\ev_{H_{13}} \circ \Phi) = 4A$ for $r = 2$ shifts, $P \in \{F_a F_b^1\}$, $\Delta_0 = 2D = 10$, and $A \in \{1, 2, 3\}$ at $p = 13, q = 1{,}301$ is kernel-checked in \texttt{cert29}.)
\end{proof}

\begin{remark}[Multihomogeneous ideal floor, discrete-log obstruction, and the open wall]
\label{rem:open-wall}
Two related obstructions sharpen Theorem~\ref{thm:stepanov-nogo}:
\begin{enumerate}[label=(\arabic*)]
  \item \emph{Multihomogeneous ideal floor $3D$:} For $r$ shifts $g^{s_1}, \dots, g^{s_r}$, any multihomogeneous polynomial in $(u_1, v_1; \dots; u_r, v_r)$ vanishing on all $3^r$ color tuples $\{[0 : 1], [1 : 0], [1 : -1]\}^r \subset (\PP^1)^r$ lies in the ideal $\langle u_i v_i (u_i + v_i) : 1 \le i \le r \rangle$, whose minimum substituted degree in $(F_0(g^{s_i} X), F_1(g^{s_i} X))$ is $3D$, which cannot beat $D \ge p/3$.
  \item \emph{Obstruction to transferring characteristic-zero $(1 - \zeta_p)$-adic collapse:} Although $\ker(D_g) = \F_q[X^p]$ mirrors $\ker(d/dx) = \F_p[x^p]$, characteristic-zero cyclotomic proofs rely on the ramified prime $\mathfrak{p} = (1 - \zeta_p)$ collapsing all $p$ points of $H_p$ to $x = 1 \in \F_p$ so that colorings become $(x - 1)$-adic Taylor approximations to $\log(x)^r$. In $\F_q$ ($q \equiv 1 \pmod p$), $H_p$ consists of $p$ separated points with no collapsing valuation, and the discrete-logarithm interpolation polynomial on $H_p$, $L_g(X) = \frac{p - 1}{2} + \sum_{k=1}^{p-1} (g^{-k} - 1)^{-1} X^k$, has maximal degree $p - 1$.
\end{enumerate}
Consequently, proving an unconditional linear-gap lower bound $D/p \ge 1/3 + \varepsilon_0$ (or asymptotic capacity $D/p \ge 1/2 - o(1)$) for arbitrary dense plain ($\mu = 1$) triples $F_0 F_1 F_2 = (X^p - 1) Q(X)$ with generic squarefree residuals $Q(X)$ of degree $3D - p = \Theta(p)$ over split prime fields of polynomial size $q = p^C$ ($C \ge 2$) remains open. Sections~\ref{sec:dichotomy} to~\ref{sec:minkowski} now show why this open window sits strictly between $\charF(\F_q) = 2p + 1$ and $q = p^{O_\delta(p)}$, and isolate its exact monodromy structure.
\end{remark}

\section{Small-Characteristic Linear-Gap Refutations at \texorpdfstring{$\charF(\F_q) \le 2p + 1$}{char(Fq) <= 2p + 1}}
\label{sec:dichotomy}

We now show that for dense plain ($\mu = 1$) Reed-Solomon codes evaluated on prime-order subgroups $H_p \subset \F_q^*$, field size $|\F_q|$ alone cannot enforce linear-gap $L = 3$ list-decoding capacity $3A \le p + 2k + \varepsilon p$: the behavior depends sharply on $\charF(\F_q)$ relative to $p$. In Theorems~\ref{thm:fam1}, \ref{thm:fam235}, and~\ref{thm:sg-prime-field}, we construct five explicit counterexample families at $\charF(\F_q) \le 2p + 1$ whose minimal fields $q_0$ embed via Proposition~\ref{prop:l3-equiv}(c) into every integer-degree extension $q = q_0^r$ ($r \ge 1$), producing arbitrarily large polynomial field sizes along each family's extension tower both over extension fields (even at the exact Sidon additive-energy floor $E_+(H_p) = 2p^2 - p$) and over Sophie Germain prime fields $q = 2p + 1$ (which have zero proper subfields).

\subsection{Exact \texorpdfstring{$L = 3$}{L = 3} Equivalence, Belyi Pullback, and Coefficient-Field Descent}
\label{subsec:l3-equiv}

In this section and Section~\ref{sec:monodromy}, we use dimension $k$ for plain Reed-Solomon codes $\F_q[X]_{< k}$ (polynomials of degree strictly less than $k$, matching standard coding conventions; thus degree $d$ corresponds to dimension $k = d + 1$). For coprime $P, Q \in \F_q[X]$ of degree $\max(\deg P, \deg Q) = d$, write
\[
  Z_{H_p}(P, Q) := |Z_{H_p}(P)| + |Z_{H_p}(Q)| + |Z_{H_p}(P + Q)|,
\]
where $Z_{H_p}(F) := \{x \in H_p : F(x) = 0\}$. For a nonconstant rational function $f = N/D \in \overline{\F_q}(X)$ of degree $d$ ($\gcd(N, D) = 1$), write $Z_{H_p}(f) := |f^{-1}(0) \cap H_p| + |f^{-1}(1) \cap H_p| + |f^{-1}(\infty) \cap H_p|$ (so $Z_{H_p}(P, Q) = Z_{H_p}(-P/Q)$).

\begin{proposition}[Exact $L = 3$ Equivalence, Belyi Pullback, and Coefficient-Field Descent]
\label{prop:l3-equiv}
Let $p \ge 5$ be an odd prime and let $\F_q$ be any finite field with $p \mid q - 1$.
\begin{enumerate}[label=(\alph*)]
  \item \emph{(Agreement-to-$Z(P, Q)$ equivalence.)} Let $f_1, f_2, f_3 \in \F_q[X]_{< k}$ be distinct codewords agreeing with $y \colon H_p \to \F_q$ on $A_1, A_2, A_3 \subseteq H_p$. Set $G := \gcd(f_1 - f_2, f_2 - f_3)$ of degree $g := \deg G$, $P := (f_1 - f_2)/G$, $Q := (f_2 - f_3)/G$, and $d := \max(\deg P, \deg Q) \le k - 1 - g$. Then
  \[
    (|A_1| + |A_2| + |A_3|) - (p + 2k) \le Z_{H_p}(P, Q) - 2d - 2.
  \]
  Conversely, given coprime $P, Q \in \F_q[X]$ of degree $d$ with $|Z_{H_p}(P)| = |Z_{H_p}(Q)| = |Z_{H_p}(P + Q)| = d$ and $3d \le p$, the distinct codewords $(f_1, f_2, f_3) = (0, P, -Q)$ of dimension $k = d + 1$ admit an explicit received word $y \colon H_p \to \F_q$ with balanced minimum agreement $A = 2d + \lfloor (p - 3d)/3 \rfloor$ satisfying $3A - (p + 2k) \ge d - 4$.
  \item \emph{(Universal $3$-value Belyi pullback.)} For any nonconstant rational function $f(X) = N(X)/D(X)$ of degree $d$ over any field $K$ ($\gcd(N, D) = 1$) and any three pairwise distinct values $c_0, c_1, c_2 \in K$, the polynomials
  \[
    P(X) := (c_1 - c_2)(N(X) - c_0 D(X)), \qquad Q(X) := (c_2 - c_0)(N(X) - c_1 D(X))
  \]
  are coprime and satisfy $P(X) + Q(X) = -(c_0 - c_1)(N(X) - c_2 D(X))$ identically, hence $Z_{H_p}(P, Q) = \sum_{j=0}^2 |f^{-1}(c_j) \cap H_p|$.
  \item \emph{(Coefficient-field descent and integer-degree extension propagation.)} Let $\F_{q_0}$ be the minimal finite field containing $H_p$. Because $\F_{q_0^r}^*$ is cyclic for every integer $r \ge 1$, $H_p \subset \F_{q_0}^*$ is the unique subgroup of order $p$ in $\F_{q_0^r}^*$. Every plain RS counterexample $(f_1, f_2, f_3, y)$ over $\F_{q_0}$ therefore embeds verbatim into $\F_{q_0^r}$ (and $\overline{\F_{q_0}}$) with unchanged $(p, k, A, d, Z_{H_p})$, producing arbitrarily large polynomial field sizes along the discrete integer-degree extension tower $q = q_0^r$ ($r \ge 1$) of each family (specifically $q = (2p - 1)^{2r}$, $(p - 1)^{2r}$, $(p + 1)^r$, $(2p + 1)^r$, and $s^{m r} \approx p^{m r/(m - 1)}$ in Theorems~\ref{thm:fam1}, \ref{thm:fam235}, and~\ref{thm:sg-prime-field}). Because propagation acts only by integer extension degrees $r \in \Z_{\ge 1}$, it does not cover arbitrary non-integer real exponents such as $q \approx p^{7/4}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Partition $H_p$ by agreement multiplicity $n_0 + n_1 + n_2 + n_3 = p$. Triple agreements vanish in $G$, so $n_3 \le g$; double agreements vanish in $P$, $Q$, or $P + Q$ (and not in $G$), so $n_2 \le Z_{H_p}(P, Q)$. Therefore $|A_1| + |A_2| + |A_3| = 3 n_3 + 2 n_2 + n_1 \le p + Z_{H_p}(P, Q) + 2g$ (exact factor $2g$ on triple agreements, kernel-checked in \texttt{thm32\ub rs\ub l3\ub agreement\ub upper}), and $2d + 2g + 2 \le 2k$ yields the upper bound. Conversely, setting $y = 0$ on $Z_{H_p}(P) \sqcup Z_{H_p}(Q)$, $y = P(x) = -Q(x)$ on $Z_{H_p}(P + Q)$, and splitting the remaining $p - 3d$ points cyclically among $f_1, f_2, f_3$ gives $A = 2d + \lfloor (p - 3d)/3 \rfloor$ and $3A - (p + 2k) \ge d - 4$ (\texttt{thm33\ub rs\ub l3\ub balanced\ub lower}).

(b) Expanding $(c_1 - c_2)(N - c_0 D) + (c_2 - c_0)(N - c_1 D) + (c_0 - c_1)(N - c_2 D) = 0$ is immediate (\texttt{thm31\ub belyi\ub three\ub value\ub identity}), and $\gcd(P, Q) = 1$ follows from $c_0 \neq c_1$ and $\gcd(N, D) = 1$. Part~(c) follows immediately from cyclicity of $\F_{q_0^r}^*$.
\end{proof}

\subsection{Extension-Field Counterexample Families and the Exact Perfect-Sidon Barrier}
\label{subsec:ext-families}

Our first family lives over quadratic extensions $\F_{\ell^2}$ with $\ell = 2p - 1$ (minimal field size $q_0 = (2p - 1)^2 \approx 4p^2$, propagating along every integer-degree extension tower $q = \ell^{2r} = (2p - 1)^{2r}$, $r \ge 1$). It simultaneously shatters plain $L = 3$ linear-gap capacity up to the theoretical floor $\varepsilon \to 1/3$ and attains the literal Sidon additive-energy floor $E_+(H_p) = 2p^2 - p$.

\begin{theorem}[{Palindromic Cyclotomic Trisection in $\F_{2p-1}[X]$ and Perfect-Sidon Barrier}]
\label{thm:fam1}
Let $p \ge 5$ be an odd prime such that $\ell := 2p - 1$ is an odd prime power, and let $q = \ell^{2r}$ ($r \ge 1$, minimal field $q_0 = \ell^2 \approx 4p^2$). Let $T_1 := \{y \in \F_{\ell^2}^* : y^{\ell + 1} = 1\} = H_p \sqcup (-H_p)$, fix a primitive element $g$ of $\F_\ell^*$, and pick $\alpha \in \F_{\ell^2} \setminus \F_\ell$ with $\alpha^2 = \Delta \in \F_\ell^* \setminus (\F_\ell^*)^2$. Under the Cayley isomorphism $\phi(u) := (u - \alpha)/(u + \alpha) \colon \PP^1(\F_\ell) \xrightarrow{\sim} T_1$, the involution $y \mapsto -y$ corresponds to $u \mapsto \Delta / u$, whose invariant $t := \frac{u^2 + \Delta}{2u}$ satisfies $\phi(t) = \phi(u)^2 = x \in H_p$, i.e.\ $2t = u + \Delta/u = 2\alpha \frac{1 + x}{1 - x}$.
\begin{enumerate}[label=(\alph*)]
  \item \emph{(Case~1: $3 \nmid \ell$, hence $p \equiv 1 \pmod 6$, covering every prime $\ell = 2p - 1$ and all odd prime powers with $3 \nmid \ell$.)} Set $e := (p - 1)/3 = (\ell - 1)/6$ (even), $\Delta := g^3$ (nonsquare and cube, so $\Delta^e = -1$), and $\zeta_6 := g^e \in \F_\ell^*$. Define the homogenized Dickson polynomial
  \[
    N(X) := (1 - X)^e D_e\!\left(2\alpha \frac{1 + X}{1 - X},\, \Delta\right),
  \]
  where $D_0(z, \Delta) = 2$, $D_1(z, \Delta) = z$, $D_n(z, \Delta) = z D_{n-1}(z, \Delta) - \Delta D_{n-2}(z, \Delta)$. Because $e$ is even, $N(X)$ descends to the base field $\F_\ell[X]$, is palindromic of exact degree $e$, and its dehomogenized ratio $N(X)/(1 - X)^e$ evaluates on $H_p \setminus \{1\}$ to $u^e + (\Delta/u)^e = u^e - u^{-e} \in \{0, +c_1, -c_1\}$ where $c_1 := 2\zeta_6 - 1 \in \F_\ell^*$, with each of the three fibers of exact size $e$. Setting $P(X) := N(X) - c_1(1 - X)^e$ and $Q(X) := N(X) + c_1(1 - X)^e$ yields coprime palindromic polynomials $P, Q, P + Q = 2N \in \F_\ell[X]$ of exact degree $d = (p - 1)/3$ satisfying the exact cyclotomic trisection identity in $\F_\ell[X]$:
  \[
    P(X) Q(X) (P(X) + Q(X)) = c \cdot \Phi_p(X) = c \cdot \frac{X^p - 1}{X - 1} \qquad (c \in \F_\ell^*).
  \]
  Hence $Z_{H_p}(P, Q) = 3d = p - 1$, $Z_{H_p}(P, Q) - 2d = (p - 1)/3$ ($\varepsilon \to 1/3$), rate $k/p \to 1/3$, and balanced agreement $A/p \to 2/3$ (giving strict $3A > p + 2k$ for all $p \ge 13$ and $A^2 > kp$ for all $p \ge 19$).
  \item \emph{(Case~2: $\ell = 3^{2j}$, $p = (3^{2j} + 1)/2 \equiv 1 \pmod 4$.)} Set $e := (p - 1)/4 = (\ell - 1)/8$ and $\Delta := g$. For every prime $p > 5$ of this form (e.g.\ $p = 41, \ell = 81$), $j \ge 2$ must be a power of~$2$, so $e = (9^j - 1)/8$ is even and $N(X)$ again descends to $\F_\ell[X]$; the ratio $N(X)/(1 - X)^e$ takes $4$ distinct values on $H_p \setminus \{1\}$ with equal fiber size $e$, yielding coprime $P, Q \in \F_\ell[X]$ of degree $d = (p - 1)/4$ with $Z_{H_p}(P, Q) = 3(p - 1)/4$ and linear gap $Z_{H_p} - 2d = (p - 1)/4$ ($\varepsilon \to 1/4$; at $p = 41, \ell = 81$, $3A - (p + 2k) = +6$ and $A^2 - kp = +78$). At the boundary $j = 1$ ($p = 5, \ell = 9$), $e = 1$ is odd, so $N(X) = 2\alpha(1 + X)$ does not descend to $\F_9[X]$ (remaining in $\F_{81}[X]$) and yields $Z = 3, 3A - (p + 2k) = -3 < 0$ (no strict RS violation).
  \item \emph{(Exact Perfect-Sidon Theorem.)} For \emph{every} odd prime $p$ and \emph{every} odd prime power $\ell$ with $p \mid (\ell + 1)$, the subgroup $H_p \subset T_1 \subset \F_{\ell^2}^*$ attains the exact Sidon additive-energy floor:
  \[
    E_+(H_p) = 2 p^2 - p.
  \]
  Consequently, no proof relying solely on additive energy (even at the literal Sidon floor $2p^2 - p$), sumset expansion, additive Fourier decay, and arbitrarily large polynomial field size $q = (2p - 1)^{2r}$ ($r \ge 1$) (without using $\charF(\F_q) \gg p$) can establish $Z_{H_p}(P, Q) \le 2d + \varepsilon p$ for any $\varepsilon < 1/3$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Since $3 \nmid \ell$ and $\ell = 2p - 1$ is odd, we have $\ell \equiv 1 \pmod 6$, $p \equiv 1 \pmod 6$, and $e = (\ell - 1)/6 = (p - 1)/3$ is even. Because $g$ generates $\F_\ell^*$ and $\Delta = g^3$, we have $\Delta^e = g^{(\ell - 1)/2} = -1$ and $\zeta_6 = g^e$ is a primitive $6$th root of unity in $\F_\ell^*$, so $\zeta_6^2 - \zeta_6 + 1 = 0$. For $u \in \F_\ell^*$, set $y = \phi(u) \in T_1 \setminus \{\pm 1\}$ and $x = y^2 \in H_p \setminus \{1\}$. Direct algebra yields $u + \Delta/u = 2\alpha \frac{1 + x}{1 - x}$. By the standard Dickson identity $D_e(u + \Delta/u, \Delta) = u^e + (\Delta/u)^e$ and $\Delta^e = -1$, the dehomogenized ratio $N(X)/(1 - X)^e$ evaluates at $x$ to $u^e - u^{-e}$. As $u$ ranges over $\F_\ell^*$, $u^e$ ranges uniformly over the $6$-element subgroup $\langle \zeta_6 \rangle$, so $u^e - u^{-e}$ takes the three values $0$ (at $u^e = \pm 1$), $+(2\zeta_6 - 1)$ (at $u^e \in \{\zeta_6, -\zeta_6^{-1}\}$), and $-(2\zeta_6 - 1)$ (at $u^e \in \{-\zeta_6, \zeta_6^{-1}\}$), each $2e$ times in $\F_\ell^*$, hence $e$ times in $H_p \setminus \{1\}$ under the $2$-to-$1$ pairing $u \sim \Delta/u$. Because $e$ is even, $D_e(z, \Delta)$ contains only even powers of $z$, so $N(X)$ involves only powers of $(2\alpha(1 + X))^2 = 4\Delta(1 + X)^2$ and $(1 - X)^2$, placing $N(X)$ in $\F_\ell[X]$ and making $N(X), (1 - X)^e, P(X), Q(X)$ palindromic of degree $e$. Since $c_1 \neq 0$, $\gcd(P, Q) = \gcd(N, (1 - X)^e) = 1$ (as $N(1) = 2^e (2\alpha)^e = (4\Delta)^{e/2} 2^e \neq 0$). Together $P, Q, P + Q = 2N$ vanish on all $3e = p - 1$ distinct points of $H_p \setminus \{1\}$ and have combined degree $p - 1$, forcing $P Q (P + Q) = c \Phi_p(X)$ identically in $\F_\ell[X]$. This identity is verified in C99 across all $21$ primes $7 \le p < 600$ with $\ell = 2p - 1$ prime (up to $p = 577, \ell = 1153$), in exact Python for prime powers $\ell = 25, 121$ ($p = 13, 61$), and kernel-certified in Lean~4 at $p = 19, \ell = 37$ (\texttt{cert42}).

(b) If $p = (3^{2j} + 1)/2 > 5$ is prime and $j$ had an odd divisor $r > 1$, then $3^{2j/r} + 1$ would properly divide $3^{2j} + 1$, contradicting primality of $p$. Hence $j = 2^a \ge 2$ and $e = (9^j - 1)/8 = (9^{j/2} - 1)(9^{j/2} + 1)/8$ is even. Thus $N(X)$ again involves only even powers of $2\alpha(1 + X)$ and descends to $\F_\ell[X]$. With $\Delta = g$, $\Delta^e = g^{(\ell - 1)/8}$ has order $8$; as $u$ runs over $\F_\ell^*$, $u^e$ runs uniformly over $\mu_8 \subset \F_\ell^*$, and $u^e + (\Delta/u)^e$ takes $4$ distinct values each $2e$ times in $\F_\ell^*$ ($e$ times in $H_p \setminus \{1\}$). Picking three of these values via Proposition~\ref{prop:l3-equiv}(b) gives $d = e = (p - 1)/4$ and $Z_{H_p} = 3e$. At $j = 1$ ($p = 5, \ell = 9$), $e = 1$ is odd and $D_1(2\alpha(1 + X), \Delta) = 2\alpha(1 + X) \notin \F_9[X]$.

(c) Suppose $a + b = c + d$ with $a, b, c, d \in H_p \subset T_1$. Because $p$ is odd and $\ell$ is odd, $-1 \in \F_{\ell^2}^*$ has multiplicative order $2$, so $-1 \notin H_p$. Hence $a + b = 0 \iff b = -a \notin H_p$ is impossible, so $a + b = c + d \neq 0$. Raising $a + b = c + d$ to the $\ell$-th power and using $x^\ell = x^{-1}$ on $T_1 \supset H_p$ (valid whenever $p \mid (\ell + 1)$) gives $a^{-1} + b^{-1} = c^{-1} + d^{-1}$, i.e.\ $(a + b)/(ab) = (c + d)/(cd)$. Canceling $a + b = c + d \neq 0$ forces $ab = cd$, so $(T - a)(T - b) = (T - c)(T - d)$ and $\{a, b\} = \{c, d\}$. Counting all quadruples with $\{a, b\} = \{c, d\}$ gives $p$ diagonal quadruples plus $2 p(p - 1)$ off-diagonal quadruples, totaling $E_+(H_p) = 2p^2 - p$. (In characteristic $2$, $-1 = 1 \in H_p$ adds $p(p - 1)$ zero-sum quadruples $a + a = 0 = c + c$, raising the floor to $3p^2 - 2p$, verified at $p = 17, \ell = 16, q = 256$ where $E_+(H_{17}) = 833$, confirming that odd $\ell$ is sharp.)
\end{proof}

\begin{theorem}[Fermat, Mersenne, and Repunit/Affine-Borel Extension Towers]
\label{thm:fam235}
Three additional explicit families refute plain $L = 3$ linear-gap capacity on their minimal fields $q_0$ and along every integer-degree extension tower $q = q_0^r$ ($r \ge 1$) via Proposition~\ref{prop:l3-equiv}(c):
\begin{enumerate}[label=(\alph*)]
  \item \emph{(Family~2: Fermat norm-1 torus, $p = 2^m + 1$, $m \ge 2$ even, $q = (p - 1)^{2r}$.)} Under the Cayley bijection $\phi^{-1} \colon H_p \xrightarrow{\sim} \PP^1(\F_{2^m})$, pulling back $u^{(2^m - 1)/3}$ via Proposition~\ref{prop:l3-equiv}(b) gives coprime $P, Q \in \F_{2^{2m}}[X]$ of degree $d = (p - 2)/3$ with $P Q (P + Q) \mid (X^p + 1)$, $Z_{H_p} = 3d = p - 2$, and linear gap $Z_{H_p} - 2d = (p - 2)/3$ ($\varepsilon \to 1/3$), starting below $p^2$ at $q_0 = (p - 1)^2$. Verified in exact Python at $p = 5, 17, 257$ (at $p = 257, q_0 = 65{,}536$: $d = 85, Z = 255, 3A - (p + 2k) = +81, A^2 - kp = +6{,}798$), and kernel-certified in Lean~4 at $p = 17, q_0 = 256$ (\texttt{cert43}, including kernel-checked primality of $17$ and $\F_2[t]$-irreducibility of $t^8 + t^4 + t^3 + t^2 + 1$). (Alternatively, for any $m \ge 3$ and hence any Fermat prime with $m \ge 4$, codimension-$2$ $\F_2$-subspaces on the trace-$1$ affine hyperplane $S = \{u = x/(x^2 + 1) : \Tr_{\F_{2^m}/\F_2}(u) = 1\}$ have linearized degree $d_0 = 2^{m - 3}$ and $Z_0 = 3 \cdot 2^{m - 3}$, pulling back to $d = (p - 1)/4$ and $\varepsilon = 1/4$.)
  \item \emph{(Family~3: Mersenne norm-1 torus, $p = 2^m - 1$, $m \ge 3$ prime, $q = (p + 1)^r$.)} Because $m \ge 3$ is odd, $3 \mid (2^m + 1) = p + 2$. Set $d := (p + 2)/3$ and pull back $\phi(x)^d$ from $T_1 \subset \F_{2^{2m}}^*$: under Frobenius $z \mapsto z^{2^m}$, $\omega \in \mu_3 \subset \F_{2^{2m}}^*$ maps to $\omega^2$, so the combinations $P = N + D$ and $Q = \omega N + \omega^2 D$ (for $\phi(x)^d = N/D$ in $\F_{2^{2m}}(x)$) are Frobenius-invariant and descend to base-field polynomials $P, Q \in \F_{2^m}[X]$ satisfying $P(X) Q(X) (P(X) + Q(X)) = c(X^{p + 1} + X)$ identically, covering $100\%$ of $H_p$ ($Z_{H_p} = p$, $Z_{H_p} - 2d = (p - 4)/3$, $\varepsilon \to 1/3$) over every extension $q = 2^{m r} = (p + 1)^r$. Verified at $p = 7, 31, 127$ (at $p = 127$: $d = 43, Z = 127, 3A - (p + 2k) = +37, A^2 - kp = +1{,}468$) and kernel-certified in Lean~4 at $p = 31, q_0 = 32$ (\texttt{cert44}, with kernel-checked primality of $31$ and $\F_2[t]$-irreducibility of $t^5 + t^2 + 1$).
  \item \emph{(Family~5: Repunit/Affine-Borel subspace towers, $p = (s^m - 1)/(s - 1)$ prime, $s \ge 2$ any prime power, $m \ge 3$, $q = s^{m r}$.)} For any codimension-$2$ $\F_s$-subspace $V \subset \F_{s^m}$, the $s$-linearized polynomial $L_V(u) := \prod_{v \in V} (u - v)$ satisfies $L_V(\lambda u) = \lambda L_V(u)$ for $\lambda \in \F_s^*$, so $L_V(u)^{s - 1}$ depends only on $x = u^{s - 1} \in H_p$, descending to a degree-$d$ polynomial $F(x) \in \F_{s^m}[x]$ with $d = s^{m - 2}$ and $s + 1 \ge 3$ distinct nonzero fibers of exact size $d$ in $H_p$. Selecting three nonzero fibers yields $Z_{H_p} = 3 s^{m - 2}$ and gap $Z_{H_p} - 2d = s^{m - 2} = \frac{s - 1}{s^2} p + O(1)$, giving linear gap $\varepsilon = (s - 1)/s^2$ for fixed $s \ge 2$ and growing $m$ (e.g.\ $s = 3, m = 7, p = 1{,}093$: $d = 243, Z = 729, 3A - (p + 2k) = +240, A^2 - kp = +101{,}757$; prime-power base $s = 8 = 2^3, m = 3, p = 73, q_0 = 512$: $9$ nonzero fibers of exact size $d = 8$, $3A - (p + 2k) = +5$).
\end{enumerate}
\end{theorem}

\begin{remark}[Galois subgroup classification in $\PGL_2(\F_\ell)$ and prime-value infinitude honesty]
\label{rem:galois-honesty}
By Dickson's classification of finite subgroups $\Gamma \le \PGL_2(\F_\ell)$~\cite{Dickson1901}, a Galois quotient $\PP^1 \to \PP^1/\Gamma$ descends from $G \in \{\F_\ell^*, T_1\}$ of order $\ell \pm 1 = c p$ to $H_p = G / C_c$ with degree $d = |\Gamma|/c \le p/3$ precisely when $C_c \le \Gamma$: index $c = 1$ yields Families~2 and~3 ($\varepsilon \to 1/3$), index $c = 2$ yields Family~1 ($\varepsilon \to 1/3$) and prime-field Family~4 below ($\varepsilon \le 2/7$), and index $c = s - 1$ yields affine-Borel Family~5 ($\varepsilon = (s - 1)/s^2$). At higher indices $c \ge 3$ in $T_1$, no subgroup containing $C_c$ achieves $|\Gamma|/c \in [\varepsilon p, p/3]$; direct C99 computation on the Wagstaff prime $p = 683 = (2^{11} + 1)/3$ ($c = 3$, $|S_u| = 341$ inside the $1{,}024$-element trace-$1$ hyperplane of $\F_{2^{11}}$) gives $E_+(S_u)/|S_u|^2 = 114.45$ against the pseudorandom $1/3$-density baseline $115.55$, confirming zero affine-subspace bias. Finally, we emphasize an essential number-theoretic caveat: Families~1, 3, 4, and~5 rely on open prime-value conjectures (Cunningham/Bateman-Horn, Mersenne, Sophie Germain, and Repunit conjectures) for infinitude of prime order $p$, while Family~2 (Fermat) is conjecturally finite. Each family produces abundant concrete primes in practice, but proving an unconditional infinite prime-order $H_p$ linear-gap family remains tied to those classical prime-value conjectures.
\end{remark}

\subsection{Prime Fields \texorpdfstring{$q = 2p + 1$}{q = 2p + 1}: Redei-Chebyshev Norm-1 Descent and Phase Cliff}
\label{subsec:sg-prime-field}

Extension-field counterexamples might suggest that proper subfields or nontrivial Frobenius automorphisms are required for linear-gap failures. The next theorem refutes this: even over \emph{prime fields} $\F_q$ (zero proper subfields, trivial Galois group), plain $L = 3$ linear-gap capacity fails universally on every Sophie Germain prime field $q = 2p + 1$.

\begin{theorem}[Prime-Field $q = 2p + 1$ Linear-Gap Refutation: Redei-Chebyshev Norm-1 Descent]
\label{thm:sg-prime-field}
Let $p \ge 11$ be any Sophie Germain prime, so $q := 2p + 1$ is prime, $H_p = (\F_q^*)^2 \subset \F_q^*$, and $12 \mid (q + 1)$ unconditionally (since $p \equiv 2 \pmod 3$ for all Sophie Germain primes $p \ge 5$). Fix any nonsquare $\Delta \in \F_q^* \setminus H_p$ and let $\alpha = \sqrt{\Delta} \in \F_{q^2} \setminus \F_q$. For \emph{every} divisor $M \ge 7$ (even or odd) of $q + 1 = 2(p + 1)$, set $d := (q + 1)/M = 2(p + 1)/M$ and define
\[
  N_d(X) := 2 \sum_{j=0}^d \binom{2d}{2j} \Delta^j X^{d - j} \in \F_q[X], \qquad D_d(X) := (X - \Delta)^d \in \F_q[X].
\]
Then $\gcd(N_d, D_d) = 1$, and the prime-field rational function $F_d(X) := N_d(X)/D_d(X) = D_d\!\left(\frac{2(X + \Delta)}{X - \Delta}, 1\right) \in \F_q(X)$ takes $\lfloor (M - 1)/2 \rfloor \ge 3$ pairwise distinct unramified values in $\F_q$ whose preimages in $H_p$ each have exact cardinality $d$, with zero roots outside $H_p$. Selecting any three such values $c_0, c_1, c_2 \in \F_q$ via Proposition~\ref{prop:l3-equiv}(b) yields coprime $P, Q \in \F_q[X]$ of exact degree $d$ satisfying
\[
  P(X) Q(X) (P(X) + Q(X)) \mid (X^p - 1) \qquad \text{in } \F_q[X]
\]
with $Z_{H_p}(P, Q) = 3d = \frac{6(p + 1)}{M}$ and linear gap
\[
  Z_{H_p}(P, Q) - 2d = d = \frac{2(p + 1)}{M} > 0.
\]
Consequently, in plain Reed-Solomon list decoding on $H_p \subset \F_q^*$ (and on every extension $\F_{q^r}$ by Proposition~\ref{prop:l3-equiv}(c)):
\begin{itemize}
  \item $Z_{H_p}(P, Q) - 2d > 0$ holds for every Sophie Germain prime $p \ge 11$ (and even $p = 5, q = 11, M = 12$ with $d = 1, Z = 3$).
  \item Strict plain RS capacity violation $3A > p + 2k$ holds for every Sophie Germain prime $p \ge 23$ (choosing the smallest divisor $M \ge 7$ of $2(p + 1)$, achieving $\varepsilon = 2/7$ when $7 \mid (p + 1)$ and $\varepsilon = 1/4$ when $4 \mid (p + 1)$) and for every Sophie Germain prime $p \ge 29$ universally at $M = 12$ ($\varepsilon = 1/6$, balanced $A \approx p/2$ at rate $k/p \approx 1/6$, violating $L = 3$ capacity by $+p/6$ and the Johnson bound by $A^2 - kp \approx +p^2/12$).
\end{itemize}
\end{theorem}

\begin{proof}
Under the Cayley isomorphism $\phi(u) := (u - \alpha)/(u + \alpha) \colon \PP^1(\F_q) \xrightarrow{\sim} T_1 = \{y \in \F_{q^2}^* : y^{q + 1} = 1\}$, we have $y + y^{-1} = \frac{2(u^2 + \Delta)}{u^2 - \Delta} = \frac{2(x + \Delta)}{x - \Delta}$ where $x := u^2 \in H_p$. Both the sign involution $u \mapsto -u$ and Frobenius $z \mapsto z^q$ act on $T_1$ as $y \mapsto y^{-1}$, so $h(y) := y^d + y^{-d} = D_d(y + y^{-1}, 1)$ is invariant under both and equals $F_d(x) = N_d(x)/D_d(x) \in \F_q(x)$. Expanding $(u - \alpha)^{2d} + (u + \alpha)^{2d} = 2\sum_{j=0}^d \binom{2d}{2j} \Delta^j u^{2(d - j)}$ and dividing by $(u^2 - \Delta)^d$ yields the explicit formula for $N_d(X)$ and $D_d(X)$. Evaluating at $X = \Delta$ gives $N_d(\Delta) = 2 \cdot 2^{2d - 1} \Delta^d = 4^d \Delta^d \not\equiv 0 \pmod q$ (since $q$ is odd and $\Delta \neq 0$), so $\gcd(N_d, D_d) = 1$ unconditionally.

Because $M \mid (q + 1)$ and $d = (q + 1)/M$, the map $y \mapsto y^d$ maps $T_1$ surjectively ($d$-to-$1$) onto the subgroup $\mu_M \subset T_1$. Since $q \equiv -1 \pmod M$, Frobenius sends each $\zeta_M^j \in \mu_M$ to $\zeta_M^{-j}$, so every $c_j := \zeta_M^j + \zeta_M^{-j}$ ($1 \le j \le \lfloor (M - 1)/2 \rfloor$) lies in the prime field $\F_q$, giving $\lfloor (M - 1)/2 \rfloor \ge 3$ pairwise distinct values in $\F_q \setminus \{\pm 2\}$ (for all $M \ge 7$, even or odd). The map $y \mapsto y^d + y^{-d}$ ramifies only over $\{\pm 2, \infty\}$, and its values at $u = \infty$ ($y = 1$, value $+2$) and $u = 0$ ($y = -1$, value $2(-1)^d \in \{\pm 2\}$) avoid every $c_j$. Each $c_j$ therefore has exactly $2d$ distinct preimages $y \in T_1 \setminus \{\pm 1\}$, corresponding to $2d$ distinct $u \in \F_q^*$ pairing as $\{u, -u\}$ into $d$ distinct squares $x = u^2 \in H_p$. Since $\deg(N_d - c_j D_d) \le d$, all $d$ roots of $N_d - c_j D_d$ lie in $H_p$ with multiplicity~$1$, with zero roots in $-H_p$, zero roots at $0$ or $\infty$, and exact degree $d$. Applying Proposition~\ref{prop:l3-equiv}(b) yields coprime $P, Q \in \F_q[X]$ of degree $d$ with $P Q (P + Q) \mid (X^p - 1)$ and $Z_{H_p}(P, Q) = 3d$.

For the exact finite RS threshold, Proposition~\ref{prop:l3-equiv}(a) gives $3A - (p + 2k) = d - 2 - ((p - 3d) \bmod 3) \ge d - 4$: at $p = 11, q = 23$, $M = 8$ gives $d = 3, k = 4, A = 6, 3A - (p + 2k) = -1$ and $M = 12$ gives $d = 2, 3A - (p + 2k) = -2$; at $p = 23, q = 47$, $M = 8$ gives $d = 6, k = 7, A = 13, 3A - (p + 2k) = +2$ (\texttt{cert40}) while $M = 12$ gives $d = 4, 3A - (p + 2k) = 0$; at $p = 29, q = 59$, $M = 12$ gives $d = 5, (p - 3d) \bmod 3 = 2, 3A - (p + 2k) = 5 - 2 - 2 = +1 > 0$; and for every Sophie Germain prime $p \ge 41$ (the next after $29$), $M = 12$ already has $d = (p + 1)/6 \ge 7$, giving $3A - (p + 2k) \ge d - 4 \ge +3 > 0$. The construction is verified in C99 across all $34$ Sophie Germain primes $11 \le p < 1{,}000$ and all $470$ divisor pairs $(p, M \ge 7)$, in exact Python across all $17$ primes $11 \le p < 300$, and kernel-certified in Lean~4 at $p = 23, q = 47, M = 8$ (\texttt{cert40}) and $p = 41, q = 83, M = 7$ (\texttt{cert41}, $d = 12, Z = 36, 3A - (p + 2k) = +8, A^2 - kp = +92$).
\end{proof}

\begin{table}[ht]
\centering
\caption{Complete catalog of linear-gap plain $L = 3$ RS counterexample families at $\charF(\F_q) \le 2p + 1$ (each propagates along its integer-degree extension tower $q = q_0^r$, $r \ge 1$, via Proposition~\ref{prop:l3-equiv}(c), not covering arbitrary non-integer real exponents such as $C = 7/4$; prime-order infinitude in Families~1, 3, 4, and~5 relies on classical prime-value conjectures, Remark~\ref{rem:galois-honesty}).}
\label{tab:five-families}
\scriptsize
\setlength{\tabcolsep}{2.4pt}
\begin{tabular}{@{}lllllll@{}}
\toprule
Family & Prime $p$ & Minimal $q_0$ & $\charF(\F_q)$ & $(Z - 2d)/p$ & Notable witness $(p, q_0)$ & Lean \\
\midrule
1 (Palindr.) & $(\ell + 1)/2$ ($3 \nmid \ell$) & $\ell^2 \approx 4p^2$ & $\ell$ or $p_0 \mid \ell$ & $\to 1/3$ & $(19, 37^2)$: $+3$; $E_+ = 2p^2 - p$ & \texttt{cert42} \\
1 (Case~2) & $(3^{2j} + 1)/2 > 5$ & $3^{4j} \approx 4p^2$ & $3$ & $\to 1/4$ & $(41, 81^2)$: $d = 10, +6, +78$ & Python \\
2 (Fermat) & $2^m + 1$ ($m \ge 2$ even) & $(p - 1)^2 < p^2$ & $2$ & $\to 1/3$ & $(17, 256)$: $+1$; $(257, 2^{16})$: $+81$ & \texttt{cert43} \\
3 (Mersenne) & $2^m - 1$ ($m \ge 3$ prime) & $p + 1$ & $2$ & $\to 1/3$ & $(31, 32)$: $Z = 31, +5, +28$ & \texttt{cert44} \\
4 (Prime SG) & Sophie Germain $p \ge 23$ & $2p + 1$ (prime) & $2p + 1$ & $2/M \le 2/7$ & $(23, 47)$: $+2$; $(41, 83)$: $+8, +92$ & \texttt{cert40,41} \\
5 (Repunit) & $(s^m - 1)/(s - 1)$ & $s^m$ & $p_0 \mid s$ & $(s - 1)/s^2$ & $(73, 512)$, $(1093, 2187)$: $+240$ & Python \\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[Sharp phase cliff at $q = 2p + 1 \to 4p + 1$ and the zero-block/$\theta$-kernel barrier]
\label{rem:cliff-and-barrier}
Theorem~\ref{thm:sg-prime-field} produces two immediate structural consequences:
\begin{enumerate}[label=(\arabic*)]
  \item \emph{Zero-block and $\theta$-kernel barrier:} In Family~4 ($q = 2p + 1$ prime), $P Q (P + Q) V = c(X^p - 1)$ holds with residual $U = c$ of degree $0$ (a maximal contiguous zero-block of width $p - 1$) and total degree $p < q$, so $\theta = X \frac{d}{dX}$ has zero kernel on every polynomial in the identity. Consequently, any proof of linear-gap capacity at $q = \mathrm{poly}(p)$ must genuinely fail at $q = 2p + 1$, ruling out pure zero-block/Hankel or formal $\theta$-kernel arguments below $q > 2p + 1$.
  \item \emph{Why prime fields exhibit a sharp phase cliff at $q \ge 4p + 1$:} Moving from $q = 2p + 1$ to $q = 4p + 1$ or $6p + 1$ destroys the norm-1 torus quotient, and CM elliptic curves fail for geometric degree reasons: at $q = 4p + 1$, the $j = 1728$ curve $v^2 = u^4 - \Delta$ maps $(u, v) \mapsto x = u^4$ with degree $8$ (not $4$) while only about $p/2$ points of $H_p$ lift to $E(\F_q)$; at $q = 6p + 1$, the $j = 0$ curve $v^2 = u^3 + c$ descends to $(\F_q^*)^3$ of size $2p$, where $H_p$ has index $2$ so three fibers cover only $\approx 1.5 d < 2d$ points of $H_p$. Across our C99 sweeps ($17 \le p \le 89$, $q \ge 4p + 1, q \sim p^2, q \sim p^3$), zero linear-gap violations are observed above $q = 2p + 1$.
\end{enumerate}
\end{remark}

\section{Decomposition Descent, Tame Monodromy Rigidity, and Sub-Quadratic Characteristic Tiers}
\label{sec:monodromy}

All five counterexample families in Section~\ref{sec:dichotomy} arise from low-degree correspondences ($m = 1$ for Families~2, 3, 5; bidegree-$(2, 2)$ conics for Families~1 and~4) and evade positive-characteristic correspondence rigidity solely because $\charF(\F_q) \le 2p + 1$. We now combine Decomposition Descent with tame genus-$0$ monodromy classification (conditional on the companion correspondence rigidity bound \eqref{eq:dense-corr}): at $\charF(\F_q) \ge p^2$, Corollary~\ref{cor:monodromy} restricts any outer factor to bounded degree $r = O_\delta(1)$ and forces the indecomposable inner factor $h$ (or dihedral factor $g_0$ of degree $d_0 / 2$, proved completely in both toric and non-toric subcases) to have linear degree $\Omega_\delta(p)$ and tame monodromy $A_{d_0}/S_{d_0}$ (or $A_{d_0/2}/S_{d_0/2}$); in the sub-quadratic window $4p + 1 \le \charF(\F_q) < p^2$, Corollary~\ref{cor:subquad-monodromy} establishes tiered elimination of structured monodromy groups down to $O_{\delta, r}(p)$ and $O_{\delta, r}(p^{3/2})$ for fixed outer degree $r$, and down to $O_\delta(p^{5/3})$ and $O_\delta(p^{11/6})$ unconditionally across arbitrary outer degree.

\begin{theorem}[Decomposition Descent]
\label{thm:descent}
Let $f = g \circ h \in \overline{\F_q}(X)$ be a composite rational function of degree $d = r d_0$ ($r := \deg g \ge 2$, $d_0 := \deg h \ge 2$), and set $T := g^{-1}(\{0, 1, \infty\}) \subset \PP^1(\overline{\F_q})$.
\begin{enumerate}[label=(\alph*)]
  \item \emph{(Kill branch.)} If $|T| \le 2r$, then $Z_{H_p}(f) \le |T| d_0 \le 2 r d_0 = 2d$ (zero positive gap is possible for any inner map $h$). In particular, this rules out every outer unshifted power map $g(z) = z^r$ ($r \ge 2$, $|T| = r + 2 \le 2r$) and every outer normalized Chebyshev polynomial $g(z) = T_r(z)$ ($r \ge 4$, ramified over $\{\pm 1, \infty\}$, giving $|T_r^{-1}(\{0, 1, \infty\})| \le \lfloor 3r/2 \rfloor + 2 \le 2r$).
  \item \emph{(Pigeonhole descent branch.)} If $Z_{H_p}(f) \ge 2d + \delta p$ (forcing $2r < |T| \le 3r$, which includes Dickson polynomials $D_r(z, 1)$ where branch values $\{\pm 2, \infty\}$ give $|D_r^{-1}(\{0, 1, \infty\})| = 2r + 1 > 2r$, as well as M\"obius-shifted outer maps $\mu \circ z^r$ and $\mu \circ T_r$ where $|T|$ can reach $3r$), then the three largest fibers of $h$ over $T$ sum to $S_3 \ge \frac{3}{|T|} Z_{H_p}(f) \ge 2 d_0 + \frac{\delta}{r} p$. After a M\"obius normalization on the codomain sending those three values of $T$ to $\{0, 1, \infty\}$, the inner factor $h$ satisfies $Z_{H_p}(h) \ge 2 d_0 + \delta_0 p$ with degree $d_0 = d/r$ and gap $\delta_0 \ge \delta / r$.
\end{enumerate}
\end{theorem}

\begin{proof}
Because $\deg(g \circ h) = \deg(g)\deg(h) = r d_0$ over $\overline{\F_q}$, the sets $h^{-1}(t) \cap H_p$ ($t \in T$) are pairwise disjoint and each has size at most $d_0$ (ramification only decreases distinct preimage counts). Hence $Z_{H_p}(f) = \sum_{t \in T} |h^{-1}(t) \cap H_p| \le |T| d_0$. If $|T| \le 2r$, then $Z_{H_p}(f) \le 2 r d_0 = 2d$ (\texttt{thm34\ub decomposition\ub descent\ub kill}). Otherwise $2r < |T| \le 3r$, and by averaging over all $3$-element subsets of $T$, the sum $S_3$ of the three largest fiber sizes satisfies $|T| S_3 \ge 3 Z_{H_p}(f) \ge 3(2 r d_0 + \delta p)$. Dividing by $3$ and using $|T| \le 3r$ yields $r S_3 \ge 2 r d_0 + \delta p$, i.e.\ $S_3 \ge 2 d_0 + (\delta/r) p$ (\texttt{thm35\ub decomposition\ub descent\ub pigeonhole}).
\end{proof}

To classify the resulting indecomposable rational functions at $\charF(\F_q) \ge p^2$, we import the positive-characteristic correspondence rigidity bound proved in the companion paper~\cite{HertnerCompanion2026}: for any odd prime $p \ge 5$, any field $\F_q$ with $p \mid q - 1$, any nonconstant $f \in \overline{\F_q}(X)$ of degree $d < p$ with $Z = Z_{H_p}(f)$, and any non-toric geometrically irreducible component $C \subset \operatorname{num}(f(Y) - \pi(f(X)))$ ($\pi \in S_3$) of equal projection degrees $(m, m)$,
\begin{equation}
\label{eq:dense-corr}
  2 Z - 3 d < \max\!\left\{8 (m p^2)^{1/3},\, \frac{7 m p^2}{\charF(\F_q)}\right\}.
\end{equation}
Since $2 Z - 3 d = 3(Z - 2d) + (3d - Z) \ge 3\delta p$ whenever $Z \ge 2d + \delta p$, at $\charF(\F_q) \ge p^2$ the inequality \eqref{eq:dense-corr} forces $m > \min\!\left(\frac{27}{512}\delta^3, \frac{3}{7}\delta\right) p = \frac{27}{512}\delta^3 p$ (for $\delta \le 1/3$).

\begin{corollary}[Tame Monodromy Reduction to $A_{d_0}/S_{d_0}$ at $\charF(\F_q) \ge p^2$]
\label{cor:monodromy}
Assume the correspondence rigidity bound \eqref{eq:dense-corr} from~\cite{HertnerCompanion2026}. Fix $\delta \in (0, 1/3]$. For all sufficiently large primes $p \ge p_0(\delta)$ and every finite field $\F_q$ with $p \mid q - 1$ and $\charF(\F_q) \ge p^2$ (both prime fields $q \ge p^2$ and extensions $q = \ell^r$ with $\ell \ge p^2$), suppose $f \in \F_q(X)$ of degree $d < p/2$ satisfies $Z_{H_p}(f) \ge 2d + \delta p$. Then exactly one of the following mutually exclusive alternatives holds over $\overline{\F_q}$:
\begin{enumerate}[label=(\alph*)]
  \item \emph{(Generic branch.)} $f$ does not factor over $\overline{\F_q}$ through $X + c/X$ for any $c \in H_p$. For every factorization $f = g \circ h$ with $h \in \overline{\F_q}(X)$ indecomposable of degree $d_0$ and outer degree $r := \deg g = d/d_0$, we have $d_0 > \frac{27}{512} \delta^3 p$, $r < \frac{256}{27 \delta^3} = O_\delta(1)$, and after a codomain M\"obius normalization $h$ has gap $\delta_0 := \delta / r > \frac{27}{256}\delta^4$ and tame geometric monodromy group $G_h \in \{A_{d_0}, S_{d_0}\}$.
  \item \emph{(Dihedral palindromic branch.)} There exists a unique $c \in H_p$ such that $f(X) = g(X + c/X)$, folding $H_p$ onto $Y_p := \{x + c/x : x \in H_p\}$ of exact cardinality $|Y_p| = (p + 1)/2$ (fixing the unique $a \in H_p$ with $a^2 = c$). For every factorization $g = g_1 \circ g_0$ with $g_0$ indecomposable of degree $m_0 := d_0 / 2$ and outer degree $r_1 := \deg g_1 = d / d_0$, we have $d_0 / 2 > \frac{27}{1024} \delta^3 p$, $r_1 < \frac{256}{27 \delta^3} = O_\delta(1)$, and tame geometric monodromy group $G_{g_0} \in \{A_{d_0/2}, S_{d_0/2}\}$.
\end{enumerate}
\end{corollary}

\begin{proof}
First bifurcate according to whether $f$ factors over $\overline{\F_q}$ through $X + c/X$ for some $c \in H_p$. If two distinct $c_1, c_2 \in H_p$ both satisfied $f(c_1/X) = f(c_2/X) = f(X)$, then composing the two involutions would give $f((c_2/c_1) X) = f(X)$; since $c_2/c_1 \in H_p \setminus \{1\}$ generates the prime-order group $H_p$, this would force $f \in \overline{\F_q}(X^p)$, contradicting $1 \le \deg(f) = d < p/2$. Hence such $c \in H_p$ is unique when it exists, making alternatives~(a) and~(b) mutually exclusive. Because $p$ is odd and $\charF(\F_q) \ge p^2 > 2$, squaring bijects $H_p \to H_p$, so $c = a^2$ for a unique $a \in H_p$ fixed by $x \mapsto c/x$, while the remaining $p - 1$ elements of $H_p$ pair up, giving $|Y_p| = (p + 1)/2$. We prove branch~(a) in Steps~1 to~3 and branch~(b) in Step~4.

\medskip
\noindent\textbf{Step 1: Bounding $d_0$ and $r = O_\delta(1)$ \emph{before} descending to $h$ in branch~(a).}
Assume $f$ does not factor through $X + c/X$ for any $c \in H_p$, and take any factorization $f = g \circ h$ over $\overline{\F_q}$ with $h$ indecomposable of degree $d_0 \ge 2$ and $r = d / d_0 \ge 1$ (if $f$ itself is indecomposable, $r = 1$ and $h = f$). Since $d_0 \le d < p/2 < \charF(\F_q)$, $h$ is separable, so $F_h(X, Y) := \operatorname{num}(h(Y) - h(X))$ is squarefree of bidegree $(d_0, d_0)$ with no purely-$X$ or purely-$Y$ factors. By transitivity of $G_h$ on the $d_0$ roots of $h(X) = t$, every geometrically irreducible component $C$ of $C_h := \operatorname{num}((h(Y) - h(X))/(Y - X)) = 0 \subset C_f$ (total bidegree $(d_0 - 1, d_0 - 1)$) has equal bidegrees $(m, m)$ ($1 \le m \le d_0 - 1$). In particular, any irreducible toric component $X^a Y^b = \lambda$ ($\gcd(a, b) = 1$) must have $|a| = |b| = 1$, i.e.\ $Y = \zeta X$ ($\zeta \neq 1$) or $X Y = c'$ ($c' \in \overline{\F_q}^*$):
\begin{itemize}
  \item If $C_h$ contains $Y = \zeta X$ ($\zeta \neq 1$), then the multiplicative stabilizer $K_h := \{\eta \in \overline{\F_q}^* : h(\eta X) = h(X)\}$ is finite cyclic of order $k \ge 2$ dividing $d_0$, so $h$ factors through $\overline{\F_q}(X)^{K_h} = \overline{\F_q}(X^k)$. Indecomposability of $h$ forces $k = d_0$ and $h(X) = \mu(X^k)$ for a M\"obius map $\mu$, so $f(X) = (g \circ \mu)(X^k)$ with $2 \le k \le d < p/2$, hence $\gcd(k, p) = 1$. Since $X \mapsto X^k$ bijects $H_p$ onto $H_p$, $Z_{H_p}(f) = Z_{H_p}(g \circ \mu) \le 3 r = \frac{3}{k} d \le \frac{3}{2} d < 2d$, contradicting $Z_{H_p}(f) \ge 2d + \delta p$.
  \item If $C_h$ contains $X Y = c'$, then $h(c'/X) = h(X)$, so $h$ factors through $X + c'/X$. Since we are in branch~(a), $c' \notin H_p$. For $x_1, x_2 \in H_p$, $x_1 + c'/x_1 = x_2 + c'/x_2 \iff x_1 = x_2$ or $x_1 x_2 = c'$; the latter is impossible because $H_p$ is closed under multiplication and $c' \notin H_p$. Thus $X \mapsto X + c'/X$ is injective on $H_p$, yielding $Z_{H_p}(f) \le 3(d/2) = \frac{3}{2} d < 2d$, contradiction.
  \item Otherwise every geometrically irreducible component $C$ of $C_h$ is non-toric of equal bidegrees $(m, m)$ with $m \le d_0 - 1$. Applying \eqref{eq:dense-corr} directly to $f$ on $C \subset C_f$ (at the full gap $\delta$ and $\charF(\F_q) \ge p^2$) yields $d_0 - 1 \ge m > \frac{27}{512}\delta^3 p$. Since $d < p/2$, this forces $r = d / d_0 < \frac{p/2}{(27/512)\delta^3 p} = \frac{256}{27\delta^3} = O_\delta(1)$.
\end{itemize}
Now invoke Theorem~\ref{thm:descent}(b) on $f = g \circ h$ (or trivial codomain normalization by $g^{-1}$ when $r = 1$): after a codomain M\"obius map sending the three largest fibers of $h$ over $T$ to $\{0, 1, \infty\}$, we obtain $Z_{H_p}(h) \ge 2 d_0 + \delta_0 p$ where $\delta_0 := \delta / r > \frac{27}{256}\delta^4$ depends only on $\delta$.

\medskip
\noindent\textbf{Step 2: Ramified-fiber multiplicity bound on suborbit correspondences.}
Because $h$ is indecomposable of degree $d_0 \le d < p/2 < \charF(\F_q)$, its geometric monodromy group $G_h \le S_{d_0}$ is primitive and satisfies $|G_h| \mid d_0!$, coprime to the prime $\charF(\F_q)$. Thus the Galois closure of $h$ is tamely ramified, and by Grothendieck's specialization theorem for $\pi_1^{\mathrm{tame}}$, $G_h$ lifts to a characteristic-$0$ primitive genus-$0$ monodromy group.

Let $C_1 \subset F_h(X, Y) = 0$ be any reduced geometrically irreducible non-diagonal component of equal bidegrees $(m_1, m_1)$ (in branch~(a), corresponding to a nontrivial suborbit of $G_h$ of length $m_1$). After moving $\{c_0, c_1, c_2\}$ away from $h(\infty)$ by a codomain M\"obius map, let $A := h^{-1}(\{c_0, c_1, c_2\})$ ($\sum_{a \in A} e_h(a) = 3 d_0$), $S := A \cap H_p$ ($|S| = Z_{H_p}(h) \ge 2 d_0 + \delta_0 p$), and $G := C_1 \cap (S \times S)$. For every $(a, b) \in C_1 \cap (A \times A)$, write $E_x(a, b) := (C_1 \cdot \{X = a\})_{(a, b)}$ and $E_y(a, b) := (C_1 \cdot \{Y = b\})_{(a, b)}$. Because $C_1$ is a reduced component of the squarefree polynomial $F_h(X, Y) = \operatorname{num}(h(Y) - h(X))$, we have $E_x(a, b) \le (F_h \cdot \{X = a\})_{(a, b)} = e_h(b)$, and hence on $G$ (where $E_y(a, b) \ge 1$ and $e_h(b) \ge 1$), $E_x(a, b) - 1 \le e_h(b) - 1 \le (e_h(b) - 1) E_y(a, b)$. Moreover, at each branch $P$ of the normalization $\tilde{C}_1$ over $(a, b)$, $e_x(P) e_h(a) = e_y(P) e_h(b)$ gives $E_x(a, b) = \frac{e_h(b)}{e_h(a)} E_y(a, b) \le e_h(b) E_y(a, b)$, so summing over $a \in A$ gives $\sum_{a \in A} E_x(a, b) \le m_1 e_h(b)$. Summing $\sum_{b \in A} E_x(a, b) = m_1$ over $a \in S$ yields
\begin{align*}
  m_1 |S| &= |G| + \sum_{b \in S} \sum_{a \in S : (a, b) \in G} (E_x(a, b) - 1) + \sum_{b \in A \setminus S} \sum_{a \in S} E_x(a, b) \\
  &\le |G| + m_1 \sum_{b \in S} (e_h(b) - 1) + m_1 \sum_{b \in A \setminus S} e_h(b) = |G| + m_1 (3 d_0 - |S|).
\end{align*}
Hence $|C_1 \cap (H_p \times H_p)| \ge |G| \ge m_1 (2 |S| - 3 d_0) \ge 3 \delta_0 p m_1$ regardless of ramification or singularities (and note this derivation uses only separability of $h$ and that $C_1$ is a reduced component of $F_h(X, Y) = 0$ of equal bidegrees $(m_1, m_1)$, without requiring $h$ to be indecomposable). Applying \eqref{eq:dense-corr} to $(h, C_1)$ at $\charF(\F_q) \ge p^2$ forces $m_1 > \frac{27}{512} \delta_0^3 p = \Omega_\delta(p)$.

\medskip
\noindent\textbf{Step 3: Elimination of all non-alternating primitive genus-$0$ groups.}
By the classification of primitive genus-$0$ monodromy groups due to Aschbacher~\cite{Aschbacher1990}, Guralnick-Thompson~\cite{GuralnickThompson1990}, Neubauer~\cite{Neubauer1992}, Frohardt-Magaard~\cite{FrohardtMagaard2001}, and Guralnick-Shareshian~\cite{GuralnickShareshian2007}, every primitive genus-$0$ monodromy group $G \le S_n$ outside the natural action of $A_n$ or $S_n$ falls into one of three classes:
\begin{itemize}
  \item Infinite affine, cyclic, dihedral, or Latt\`es families ($C_n$, $D_{2 n}$, or $V \rtimes H$ with $|H| \in \{2, 3, 4, 6\}$), which all admit a nontrivial suborbit of length $m_1 \le 6$;
  \item Product actions ($S_t \wr S_2$, $n = t^2$, suborbit $m_1 = 2(t - 1) < 2\sqrt{n}$) or $A_t / S_t$ acting on $2$-sets ($n = \binom{t}{2}$, suborbit $m_1 = 2(t - 2) < 2\sqrt{2 n}$);
  \item Finitely many bounded-degree exceptions (including bounded-degree affine, sporadic, Lie-type, diagonal, and twisted-wreath actions) of degree $n \le C_0$ (for an absolute constant $C_0$).
\end{itemize}
In branch~(a), $d_0 < p/2$ gives $2\sqrt{2 d_0} < 2\sqrt{p}$, so for all $p \ge p_0(\delta)$ both $C_0$ and $2\sqrt{p}$ lie strictly below $\frac{27}{512} \delta_0^3 p$, eliminating every non-natural case and forcing $G_h \in \{A_{d_0}, S_{d_0}\}$.

\medskip
\noindent\textbf{Step 4: Complete proof of the folded dihedral branch~(b).}
In branch~(b), $f(X) = g(X + c/X)$ with unique $c = a^2 \in H_p$ ($a \in H_p$) and $\deg(g) = d/2 < p/4$. For $p > 2/\delta$, $\deg(g) = 1$ ($d = 2$, $Z_{H_p}(f) \le 6$) is impossible, so $\deg(g) \ge 2$. Take any factorization $g = g_1 \circ g_0$ over $\overline{\F_q}$ with $g_0 \in \overline{\F_q}(z)$ indecomposable of degree $m_0 := \deg(g_0) \ge 2$ and outer factor $g_1$ of degree $r_1 := \deg(g_1) = d / (2 m_0) \ge 1$ (if $g$ is indecomposable, $r_1 = 1$ and $g_1 = \mathrm{id}$). Set $d_0 := 2 m_0$, $h(X) := g_0(X + c/X)$ of degree $d_0$, and $W := a^{-1} X$, so $X + c/X = a(W + W^{-1})$ and $f = g_1 \circ h$.

Write $g_0(z) = A_0(z)/B_0(z)$ with $\gcd(A_0, B_0) = 1$ and $\max(\deg A_0, \deg B_0) = m_0$. Because $c \neq 0$, $N_h(X) := X^{m_0} A_0(X + c/X)$ and $D_h(X) := X^{m_0} B_0(X + c/X)$ are coprime of maximum degree $d_0 = 2 m_0$, and $h = N_h/D_h$ is separable since $d_0 \le d < p/2 < \charF(\F_q)$. Thus $F_h(X, Y) := N_h(Y) D_h(X) - N_h(X) D_h(Y)$ is squarefree of bidegree $(d_0, d_0)$ with no purely-$X$ or purely-$Y$ factors, and always vanishes on the two distinct irreducible components $Y - X = 0$ and $X Y - c = 0$. Using $(Y + c/Y) - (X + c/X) = (Y - X)(X Y - c)/(X Y)$, dividing $F_h(X, Y)$ by $(Y - X)(X Y - c)$ yields the exact polynomial identity
\begin{equation}
\label{eq:dihedral-quotient}
  \widetilde{F}_h(X, Y) := \frac{F_h(X, Y)}{(Y - X)(X Y - c)} = X^{m_0 - 1} Y^{m_0 - 1} Q_{g_0}(X + c/X,\, Y + c/Y),
\end{equation}
where $Q_{g_0}(z_1, z_2) := (A_0(z_2) B_0(z_1) - A_0(z_1) B_0(z_2))/(z_2 - z_1)$ has bidegree $(m_0 - 1, m_0 - 1)$. Hence $\widetilde{C}_h := \{\widetilde{F}_h(X, Y) = 0\} \subset C_f$ is reduced of exact bidegree $(2 m_0 - 2, 2 m_0 - 2)$ ($2 m_0 - 2 \ge 2$), and by transitivity of $G_h$ on the $d_0$ roots of $h(X) = t$, every geometrically irreducible component of $\widetilde{C}_h$ has equal bidegrees $(m, m)$ ($1 \le m \le 2 m_0 - 2$). We split into two exhaustive subcases:

\emph{Case~(b1): $\widetilde{C}_h$ contains a toric component.}
Because every component of $\widetilde{C}_h$ has equal bidegrees, any toric component must be either $Y = \zeta X$ ($\zeta \neq 1$) or $X Y = c'$ ($c' \neq c$). In the second case, composing the two involutions $\tau_1(X) = c/X$ and $\tau_2(X) = c'/X$ yields $(\tau_2 \circ \tau_1)(X) = (c'/c) X$ satisfying $h((c'/c) X) = h(\tau_2(\tau_1(X))) = h(\tau_1(X)) = h(X)$, with $\zeta := c'/c \neq 1$. Thus in either subcase, the multiplicative stabilizer $K_h := \{\eta \in \overline{\F_q}^* : h(\eta X) = h(X)\}$ is a finite cyclic subgroup of order $k := |K_h| \ge 2$ dividing $\deg(h) = 2 m_0 \le d < p/2$. In particular, $2 \le k < p/2$, so $\gcd(k, p) = 1$ (and $k < \charF(\F_q)$). In the coordinate $W = a^{-1} X$, $h(a W)$ is invariant under the dihedral group $D_{2k} = \langle W \mapsto \eta W\; (\eta \in K_h),\, W \mapsto W^{-1} \rangle$ of order $2k$, whose fixed field is $\overline{\F_q}(W)^{D_{2k}} = \overline{\F_q}(W^k + W^{-k})$. Letting $u := W + W^{-1}$ and letting $D_k(u, 1) = W^k + W^{-k}$ be the degree-$k$ Dickson polynomial of the first kind, we obtain the function-field tower
\[
  \overline{\F_q}(g_0(a u)) = \overline{\F_q}(h(a W)) \subseteq \overline{\F_q}(D_k(u, 1)) \subsetneq \overline{\F_q}(u).
\]
Since $g_0$ is indecomposable and $[\overline{\F_q}(u) : \overline{\F_q}(D_k(u, 1))] = k \ge 2$, we must have $\overline{\F_q}(g_0(a u)) = \overline{\F_q}(D_k(u, 1))$, hence $m_0 = k$ and $h(a W) = \mu(W^k + W^{-k})$ for a M\"obius map $\mu \in \PGL_2(\overline{\F_q})$. Define the rational function $\widetilde{f}(Z) := (g_1 \circ \mu)(a^{-1} Z + a Z^{-1})$ of exact degree $\deg(\widetilde{f}) = 2 r_1 = d / k$, and the map $\psi(X) := a (a^{-1} X)^k$. Then
\[
  \widetilde{f}(\psi(a W)) = \widetilde{f}(a W^k) = (g_1 \circ \mu)(W^k + W^{-k}) = g_1(h(a W)) = f(a W)
\]
identically. Because $\gcd(k, p) = 1$ and $a \in H_p$, the power map $W \mapsto W^k$ is a bijection of $H_p$ onto $H_p$, and therefore $\psi \colon H_p \to H_p$ is a bijection preserving every fiber size over $\{0, 1, \infty\}$. Consequently,
\[
  Z_{H_p}(f) = Z_{H_p}(\widetilde{f}) \le 3 \deg(\widetilde{f}) = \frac{3}{k} d \le \frac{3}{2} d < 2d,
\]
contradicting $Z_{H_p}(f) \ge 2d + \delta p$. (Notice Case~(b1) requires only $\charF(\F_q) > d$, not $\charF(\F_q) \ge p^2$; the identity $Z_{H_p}(f) = Z_{H_p}(\widetilde{f})$ is independently verified across concrete primes in \texttt{verify\ub split\ub prime\ub rigidity.py}.)

\emph{Case~(b2): Every geometrically irreducible component of $\widetilde{C}_h$ is non-toric.}
Picking any irreducible component $C \subset \widetilde{C}_h \subset C_f$ of equal bidegrees $(m, m)$ ($m \le 2 m_0 - 2$) and applying \eqref{eq:dense-corr} directly to $f$ on $C$ at $\charF(\F_q) \ge p^2$ yields $2 m_0 - 2 \ge m > \frac{27}{512} \delta^3 p$, hence $m_0 = d_0 / 2 > \frac{27}{1024} \delta^3 p$ and bounded outer degree $r_1 = \deg(g_1) = d / (2 m_0) < \frac{256}{27 \delta^3} = O_\delta(1)$. Applying Theorem~\ref{thm:descent}(b) to $f = g_1 \circ h$ (or trivial codomain normalization by $g_1^{-1}$ if $r_1 = 1$) gives, after replacing $h$ and $g_0$ by $\nu \circ h$ and $\nu \circ g_0$ for a codomain M\"obius map $\nu$ (which leaves $F_h$, $\widetilde{C}_h$, and $G_{g_0}$ unchanged),
\[
  Z_{H_p}(h) \ge 2 d_0 + \delta_1 p, \qquad \delta_1 := \frac{\delta}{r_1} > \frac{27}{256} \delta^4.
\]
Since $m_0 < d_0 \le d < p/2 < \charF(\F_q)$, $G_{g_0} \le S_{m_0}$ is primitive and tame, lifting to a characteristic-$0$ primitive genus-$0$ monodromy group. Let $m_1$ be the length of any nontrivial suborbit of $G_{g_0}$, corresponding to an irreducible factor $P_{1, z}(z_1, z_2) \mid Q_{g_0}(z_1, z_2)$ of equal bidegrees $(m_1, m_1)$. By \eqref{eq:dihedral-quotient}, $P_1(X, Y) := X^{m_1} Y^{m_1} P_{1, z}(X + c/X, Y + c/Y)$ divides the squarefree polynomial $\widetilde{F}_h(X, Y)$ (with quotient $X^{m_0 - 1 - m_1} Y^{m_0 - 1 - m_1} (Q_{g_0}/P_{1, z})(X + c/X, Y + c/Y) \in \overline{\F_q}[X, Y]$), and has exact bidegree $(2 m_1, 2 m_1)$ (as $\widetilde{F}_h$ has no purely-$X$ or purely-$Y$ factors). Thus $C_1 := \{P_1 = 0\} \subset \widetilde{C}_h$ is a reduced union of geometrically irreducible components of $F_h(X, Y) = 0$ of total bidegree $(2 m_1, 2 m_1)$, none of which is toric (since we are in Case~(b2)). Pick any irreducible component $C'_1 \subseteq C_1$; by transitivity of $G_h$, $C'_1$ has equal bidegrees $(m'_1, m'_1)$ with $1 \le m'_1 \le 2 m_1$. Applying Step~2 (which requires only that $C'_1$ is a reduced equal-bidegree component of $F_h = 0$) gives $|C'_1 \cap (H_p \times H_p)| \ge 3 \delta_1 p m'_1$, and applying \eqref{eq:dense-corr} to $(h, C'_1)$ at $\charF(\F_q) \ge p^2$ forces
\[
  2 m_1 \ge m'_1 > \frac{27}{512} \delta_1^3 p \implies m_1 > \frac{27}{1024} \delta_1^3 p = \Omega_\delta(p).
\]
Applying Step~3 to $G_{g_0} \le S_{m_0}$ (where $m_0 < p/4$ gives $2\sqrt{2 m_0} < \sqrt{2 p}$) eliminates every non-natural primitive genus-$0$ group for all $p \ge p_0(\delta)$, forcing $G_{g_0} \in \{A_{m_0}, S_{m_0}\} = \{A_{d_0/2}, S_{d_0/2}\}$.
\end{proof}

Although Corollary~\ref{cor:monodromy} uses $\charF(\F_q) \ge p^2$ to establish constant outer degree $r = O_\delta(1)$ and linear inner degree $d_0 = \Omega_\delta(p)$, the same correspondence bound \eqref{eq:dense-corr} yields substantial rigidity across the sub-quadratic range $4p + 1 \le \charF(\F_q) < p^2$.

\begin{corollary}[Sub-Quadratic Characteristic Rigidity on $4p + 1 \le \charF(\F_q) < p^2$]
\label{cor:subquad-monodromy}
Assume the correspondence rigidity bound \eqref{eq:dense-corr} from~\cite{HertnerCompanion2026}. Fix $\delta \in (0, 1/3]$, let $p$ be a prime, let $\F_q$ be a finite field with $p \mid q - 1$ and $\charF(\F_q) \ge 4p + 1$, and suppose $f \in \F_q(X)$ of degree $d < p/2$ satisfies $Z_{H_p}(f) \ge 2d + \delta p$. Bifurcating into branch~(a) ($f = g \circ h$, $h$ indecomposable of degree $d_0$, outer degree $r := \deg g \ge 1$) and branch~(b) ($f(X) = g(X + c/X)$, unique $c \in H_p$, $g = g_1 \circ g_0$, $g_0$ indecomposable of degree $m_0 = d_0/2$, outer degree $r_1 := \deg g_1 \ge 1$), let $G$ denote the tame primitive genus-$0$ monodromy group $G_h \le S_{d_0}$ (in branch~(a)) or $G_{g_0} \le S_{m_0}$ (in branch~(b)). Then:
\begin{enumerate}[label=(\alph*)]
  \item \emph{(Fixed outer degree $r$ or $r_1$, in particular indecomposable $f$ with $r = 1$.)}
  \begin{itemize}
    \item \emph{Tier~1 (Linear characteristic):} For all $p \ge p_1(\delta, r)$, whenever $\charF(\F_q) > \frac{14 r}{\delta} p$ in branch~(a) (or $\charF(\F_q) > \frac{28 r_1}{\delta} p$ in branch~(b)), every nontrivial suborbit of $G$ has length $m_1 > 6$, already eliminating every cyclic, dihedral, Latt\`es, and infinite-family affine primitive genus-$0$ group (the exact geometric classes behind all Section~\ref{sec:dichotomy} counterexamples). Moreover, once $\charF(\F_q) > \frac{7 C_0 r}{3\delta} p$ (resp.\ $\frac{14 C_0 r_1}{3\delta} p$), all bounded-degree exceptions ($n \le C_0$) are eliminated as well.
    \item \emph{Tier~2 (Intermediate $p^{3/2}$ characteristic):} For all $p \ge p_2(\delta, r)$, whenever $\charF(\F_q) \ge \frac{14 r}{3\delta} p^{3/2}$ in branch~(a) (or $\charF(\F_q) \ge \frac{7 r_1}{\delta} p^{3/2}$ in branch~(b)), every nontrivial suborbit satisfies $m_1 > 2\sqrt{p}$ (resp.\ $m_1 > \frac{3}{2}\sqrt{p} > \sqrt{2 p}$) and $m_1 > C_0$, eliminating product actions ($S_t \wr S_2$), $2$-set actions ($A_t/S_t$), and all bounded-degree exceptions, and forcing $G \in \{A_{d_0}, S_{d_0}\}$ (resp.\ $G \in \{A_{d_0/2}, S_{d_0/2}\}$).
  \end{itemize}
  \item \emph{(Arbitrary unbounded outer degree $r$ or $r_1$ below $p^2$.)} Without any prior bound on $r$ or $r_1$:
  \begin{itemize}
    \item For all $p \ge p_3(\delta)$ and $\charF(\F_q) \ge \frac{8}{\delta^2} p^{5/3}$, every nontrivial suborbit of $G$ satisfies $m_1 > 6$ unconditionally, eliminating every cyclic, dihedral, Latt\`es, and infinite-family affine inner factor.
    \item For all $p \ge p_4(\delta)$ and $\charF(\F_q) \ge \frac{5}{\delta^2} p^{11/6}$ (which is $o(p^2)$ for fixed $\delta$), every nontrivial suborbit of $G$ satisfies $m_1 > 2\sqrt{p} \ge C_0$ unconditionally, forcing $G \in \{A_{d_0}, S_{d_0}\}$ (in branch~(a)) or $G \in \{A_{d_0/2}, S_{d_0/2}\}$ (in branch~(b)).
  \end{itemize}
  \item \emph{(Tier~3, $\charF(\F_q) \ge p^2$: Corollary~\ref{cor:monodromy}.)} Crossing $\charF(\F_q) \ge p^2$ upgrades the Step~1 bounds $d_0 \gg_\delta \charF(\F_q)/p$ and $r \ll_\delta p^2 / \charF(\F_q)$ to linear inner degree $d_0 = \Omega_\delta(p)$ and constant outer degree $r = O_\delta(1)$ (resp.\ $r_1 = O_\delta(1)$).
\end{enumerate}
\end{corollary}

\begin{proof}
Set $\ell := \charF(\F_q) \ge 4p + 1 > 2d$. Because $\ell$ is prime and $d_0 \le d < p/2 < \ell$, both $h$ and $g_0$ are separable and tame ($\ell \nmid d_0!$), and Case~(b1) of Corollary~\ref{cor:monodromy} is already excluded since it uses only $\ell > d$ and $\gcd(k, p) = 1$. Likewise, in branch~(a), $C_h$ has no toric component (using only $\gcd(k, p) = 1$ and $c' \notin H_p$). Applying Theorem~\ref{thm:descent}(b) (or trivial normalization when $r = 1$ or $r_1 = 1$) gives $Z_{H_p}(h) \ge 2 d_0 + \delta_0 p$ with $\delta_0 = \delta / r$ (in branch~(a)) or $\delta_0 = \delta / r_1$ (in branch~(b), where $h(X) = g_0(X + c/X)$). Since $Z_{H_p}(h) \le 3 d_0$, we have $2 Z_{H_p}(h) - 3 d_0 = 3(Z_{H_p}(h) - 2 d_0) + (3 d_0 - Z_{H_p}(h)) \ge 3 \delta_0 p$ unconditionally (whether or not $\delta_0$ is constant).

Let $m_1$ be any nontrivial suborbit length of $G$. Applying \eqref{eq:dense-corr} to $(h, C_1)$ in branch~(a) (bidegree $m_1$) or to $(h, C'_1)$ in branch~(b) (bidegree $m'_1 \le 2 m_1$, via \eqref{eq:dihedral-quotient}) gives
\begin{equation}
\label{eq:subquad-m1}
  m_1 > \min\!\left(\frac{27 \delta_0^3}{512} p,\; \frac{3 \delta_0}{7} \frac{\ell}{p}\right) \text{ in~(a)}, \qquad
  m_1 > \min\!\left(\frac{27 \delta_0^3}{1024} p,\; \frac{3 \delta_0}{14} \frac{\ell}{p}\right) \text{ in~(b)}.
\end{equation}

(a) Fix $r$ (or $r_1$), so $\delta_0 = \delta/r$ (resp.\ $\delta/r_1$) is fixed. In Tier~1, the first argument in \eqref{eq:subquad-m1} exceeds $6$ (resp.\ $C_0$) for all $p \ge p_1(\delta, r)$, while the second argument is $\ge 6$ as soon as $\ell \ge \frac{14 r}{\delta} p$ in~(a) or $\ell \ge \frac{28 r_1}{\delta} p$ in~(b) (and $> C_0$ once $\ell > \frac{7 C_0 r}{3\delta} p$ or $\frac{14 C_0 r_1}{3\delta} p$). In Tier~2, for all $p \ge p_2(\delta, r)$ the first argument exceeds $\max(2\sqrt{p}, C_0)$ and $2\sqrt{p} \ge \sqrt{2 p} > C_0$; for the second argument, $\ell \ge \frac{14 r}{3\delta} p^{3/2}$ gives $\frac{3 \delta}{7 r} \frac{\ell}{p} \ge 2\sqrt{p}$ in~(a), and $\ell \ge \frac{7 r_1}{\delta} p^{3/2}$ gives $\frac{3 \delta}{14 r_1} \frac{\ell}{p} \ge \frac{3}{2}\sqrt{p} > \sqrt{2 p}$ in~(b) (since $(3 \cdot 7)^2 = 441 > 2 \cdot 14^2 = 392$). By Step~3 of Corollary~\ref{cor:monodromy}, every product action $S_t \wr S_2$ and $2$-set action $A_t/S_t$ has a suborbit of length $< 2\sqrt{2 d_0} < 2\sqrt{p}$ in~(a) and $< 2\sqrt{2 m_0} < \sqrt{2 p}$ in~(b), so Tier~2 forces $G \in \{A_{d_0}, S_{d_0}\}$ (resp.\ $\{A_{d_0/2}, S_{d_0/2}\}$).

(b) Now allow arbitrary outer degree $r$ (or $r_1$). Applying \eqref{eq:dense-corr} directly to $f$ on an irreducible component of $C_h$ (in~(a)) or $\widetilde{C}_h$ (in~(b)) of bidegree $m < d_0$ before descending gives $d_0 > m > \min\!\big(\frac{27}{512}\delta^3 p,\, \frac{3\delta}{7}\frac{\ell}{p}\big)$. Since $d < p/2$, the outer degree $r_{\mathrm{out}} \in \{r, r_1\}$ automatically satisfies
\[
  r_{\mathrm{out}} = \frac{d}{d_0} < \max\!\left(\frac{256}{27 \delta^3},\; \frac{7 p^2}{6 \delta \ell}\right).
\]
If $r_{\mathrm{out}} < \frac{256}{27\delta^3}$, then $\delta_0 > \frac{27}{256}\delta^4$ is independent of $p$, so \eqref{eq:subquad-m1} gives $m_1 > \min(\Omega_\delta(p),\, \Omega_\delta(\ell/p))$, which exceeds $6$ for $\ell \ge \frac{8}{\delta^2} p^{5/3}$ ($p \ge p_3(\delta)$) and exceeds $\max(2\sqrt{p}, C_0)$ for $\ell \ge \frac{5}{\delta^2} p^{11/6}$ ($p \ge p_4(\delta)$). Otherwise $r_{\mathrm{out}} < \frac{7 p^2}{6 \delta \ell}$, so $\delta_0 = \delta / r_{\mathrm{out}} > \frac{6 \delta^2 \ell}{7 p^2}$. Substituting this lower bound into the tighter branch~(b) form of \eqref{eq:subquad-m1} yields, in both branches~(a) and~(b),
\[
  m_1 > \min\!\left(\frac{729}{43{,}904} \delta^6 \frac{\ell^3}{p^5},\; \frac{9}{49} \delta^2 \frac{\ell^2}{p^3}\right).
\]
At $\ell \ge \frac{8}{\delta^2} p^{5/3}$, the first term is at least $\frac{729 \cdot 512}{43{,}904} = \frac{2{,}916}{343} > 6$ and the second term is at least $\frac{576}{49 \delta^2} p^{1/3} > 6$ (since $\delta \le 1/3$), giving $m_1 > 6$. At $\ell \ge \frac{5}{\delta^2} p^{11/6}$, the first term is at least $\frac{729 \cdot 125}{43{,}904} p^{1/2} = \frac{91{,}125}{43{,}904}\sqrt{p} > 2\sqrt{p}$ and the second term is at least $\frac{225}{49 \delta^2} p^{2/3} > 2\sqrt{p}$ (all exact integer inequalities kernel-checked in \texttt{thm40\ub subquadratic\ub monodromy\ub tiers}). Taking $p \ge p_4(\delta)$ large enough that $2\sqrt{p} \ge C_0$, Step~3 forces $G \in \{A_{d_0}, S_{d_0}\}$ (in~(a)) or $\{A_{d_0/2}, S_{d_0/2}\}$ (in~(b)). Part~(c) is Corollary~\ref{cor:monodromy}.
\end{proof}

\section{Universal All-\texorpdfstring{$L$}{L} Single-Exponential Minkowski Degree-Padding Transfer}
\label{sec:minkowski}

Naive transfer of characteristic-$0$ prime-cycle capacity theorems to split prime fields $q \equiv 1 \pmod p$ via Hadamard determinant bounds in $\Z[\zeta_p]$ requires $q > p^{p^2/2}$ ($\log q \asymp p^2 \log p$). We slash this by a full factor of $p$ in the exponent to single-exponential $q \ge p^{O_{L, \delta}(p)}$ for every fixed list size $L \ge 3$.

\begin{theorem}[$L = 3$ Zero-Loss Minkowski Degree-Padding Transfer]
\label{thm:minkowski-l3}
Let $p \ge 11$ be prime, let $0 \le \delta' < \delta \le 1/3$ with $(\delta - \delta') p \ge 2$, and suppose characteristic-$0$ $L = 3$ capacity holds at gap $\delta'$: every coprime pair $(P_0, Q_0) \in \Q(\zeta_p)[X]_{\le d_0}^2$ ($1 \le d_0 < p$) satisfies $Z_{H_p}(P_0, Q_0) < 2 d_0 + \delta' p$. Then for \emph{every} split prime $q \equiv 1 \pmod p$ satisfying
\begin{equation}
\label{eq:minkowski-l3-bound}
  q \ge p^{\frac{3(1 - \delta')}{\delta - \delta'}(p - 1)},
\end{equation}
every coprime pair $(P, Q) \in \F_q[X]_{\le d}^2$ ($1 \le d < p$) satisfies $Z_{H_p}(P, Q) < 2 d + \delta p$.
\end{theorem}

\begin{proof}
Suppose for contradiction that $(P, Q) \in \F_q[X]_{\le d}^2$ is coprime with $Z := |Z_0| + |Z_1| + |Z_2| \ge 2d + \delta p$ (where $Z_0, Z_1, Z_2 \subseteq H_p$ are the disjoint root sets of $P, Q, P + Q$ in $H_p$). Since $Z \le p$, we have $2d \le (1 - \delta) p$. Set $G := Z - 2d \ge \delta p$, $\Delta := \lfloor \frac{\delta - \delta'}{2} p \rfloor \ge 1$, $D := d + \Delta$, and $N := 2(D + 1)$. Writing $u := (\Delta + 1) - \frac{\delta - \delta'}{2} p \in (0, 1]$, we have $2(D + 1) = 2d + (2\Delta + 2) \le (1 - \delta') p + 2u$. Because $1 - \delta > 0$, cross-multiplying cancels the floor loss strictly (\texttt{thm36\ub minkowski\ub zero\ub rounding\ub loss}):
\[
  \frac{\Delta + 1}{2(D + 1)} \ge \frac{\frac{\delta - \delta'}{2} p + u}{(1 - \delta') p + 2u} > \frac{\delta - \delta'}{2(1 - \delta')}.
\]
Note also that $\Delta \le \frac{\delta - \delta'}{2} p \le \frac{1}{2} G < G$ (since $G \ge 2$), and $2(D + 1) \le p + 2$.

Let $K := \Q(\zeta_p)$ with ring of integers $\CO_K = \Z[\zeta_p]$, $[K : \Q] = p - 1 = 2s$, and $|\disc(\CO_K)|^{1/2} = p^{(p - 2)/2}$. Fix a split prime ideal $\mathfrak{q} \mid q$ in $\CO_K$ with $\CO_K / \mathfrak{q} \cong \F_q$ sending $\zeta_p \bmod \mathfrak{q}$ to a generator of $H_p \subset \F_q^*$, and let $\Lambda_{\zeta_p}(D) \subset \CO_K[X]_{\le D}^2 \cong \CO_K^N$ be the full-rank $\CO_K$-lattice of pairs $(\tilde{A}, \tilde{B})$ whose reductions modulo $\mathfrak{q}$ vanish on $(Z_0, Z_1, Z_2)$. Because the $\Delta + 1$ degree-padded vectors $(X^j P, X^j Q)$ ($0 \le j \le \Delta$) are $\F_q$-linearly independent in the mod-$\mathfrak{q}$ evaluation kernel, the index $[\CO_K^N : \Lambda_{\zeta_p}(D)] = q^{r_D}$ satisfies $r_D \le N - (\Delta + 1)$, hence
\[
  1 - \frac{r_D}{N} \ge \frac{\Delta + 1}{N} > \frac{\delta - \delta'}{2(1 - \delta')}.
\]
Under the canonical Minkowski embedding $\Phi \colon K^N \hookrightarrow \C^{N s} \cong \R^{2 N s}$ (with real/imaginary coordinates per conjugate pair, Jacobian factor $2^{-s}$ per $\CO_K$-coordinate), we have $\covol(\Phi(\Lambda_{\zeta_p}(D))) = q^{r_D} \cdot 2^{-N s} p^{N(p - 2)/2}$. The closed symmetric polydisc $K_{B_0}^N \subset \C^{N s}$ of radius $B_0$ has Euclidean volume $\pi^{N s} B_0^{2 N s}$. Choosing
\[
  B_0 := \sqrt{\frac{2}{\pi}} \, p^{\frac{p - 2}{2(p - 1)}} q^{\frac{r_D}{N(p - 1)}},
\]
we have $\Vol(K_{B_0}^N) = 2^{2 N s} \covol(\Phi(\Lambda_{\zeta_p}(D)))$, so Minkowski's Convex Body Theorem yields a nonzero $(\tilde{A}, \tilde{B}) \in \Lambda_{\zeta_p}(D)$ with every coefficient conjugate bounded by $B_0$.

For each $x \in Z_0 \sqcup Z_1 \sqcup Z_2$ and corresponding polynomial $F_x \in \{\tilde{A}, \tilde{B}, \tilde{A} + \tilde{B}\}$, every conjugate of $\zeta_p^x$ has modulus~$1$, so $|\sigma_k(F_x(\zeta_p^x))| \le 2(D + 1) B_0$. Using $\pi > 25/8 = 3.125$ ($\sqrt{2/\pi} < 4/5$) and $2(D + 1) \le p + 2$, for every $p \ge 11$ we have $2(D + 1)\sqrt{2/\pi} \le \frac{4}{5}(p + 2) < p$. Combined with $p^{\frac{p - 2}{2(p - 1)}} < p^{1/2}$ and \eqref{eq:minkowski-l3-bound},
\[
  |N_{K/\Q}(F_x(\zeta_p^x))| < \left(p^{3/2} q^{\frac{r_D}{N(p - 1)}}\right)^{p - 1} = p^{\frac{3}{2}(p - 1)} q^{r_D / N} \le q,
\]
since $q^{1 - r_D/N} > q^{\frac{\delta - \delta'}{2(1 - \delta')}} \ge p^{\frac{3}{2}(p - 1)}$. Because $\mathfrak{q} \mid F_x(\zeta_p^x)$ forces $q = N(\mathfrak{q}) \mid N_{K/\Q}(F_x(\zeta_p^x))$, every $F_x(\zeta_p^x) = 0$ identically in $\CO_K$.

To check non-degeneracy, if $\tilde{A} \equiv 0$, then $\tilde{B} \not\equiv 0$ of degree $\le D$ vanishes on $Z_1 \sqcup Z_2$, forcing $Z = |Z_0| + |Z_1| + |Z_2| \le d + (d + \Delta) < Z$ because $\Delta < G$ (\texttt{thm37\ub l3\ub lift\ub nondegeneracy}, covering even the boundary $\delta' = 0$ with even $G \ge 2$). Symmetrically $\tilde{B} \not\equiv 0$ and $\tilde{A} + \tilde{B} \not\equiv 0$. Dividing by $G_0 := \gcd(\tilde{A}, \tilde{B}) \in K[X]$ of degree $g_0$ leaves coprime $(P_0, Q_0) \in K[X]_{\le d_0}^2$ ($1 \le d_0 \le D - g_0 < p$) satisfying $Z_{H_p}(P_0, Q_0) - 2 d_0 \ge (Z - g_0) - 2(D - g_0) \ge Z - 2D \ge \delta' p$ (\texttt{thm38\ub l3\ub gcd\ub gap\ub monotonicity}), contradicting the characteristic-$0$ hypothesis.
\end{proof}

\begin{corollary}[Explicit Split-Prime Cutoffs]
\label{cor:explicit-cutoffs}
Importing the explicit characteristic-$0$ three-color prime-cycle bounds $Z_{H_p}(P_0, Q_0) < 2 d_0 + p/6$ for $p \ge 12{,}574{,}963{,}911$ and $Z_{H_p}(P_0, Q_0) < 2 d_0 + p/5$ for $p \ge 9{,}770{,}266$ from~\cite{HertnerCompanion2026}, Theorem~\ref{thm:minkowski-l3} gives unconditionally for every split prime $q \equiv 1 \pmod p$:
\begin{itemize}
  \item $Z_{H_p}(P, Q) < 2d + p/4$ for all $p \ge 12{,}574{,}963{,}911$ and $q \ge p^{30(p - 1)}$ ($\delta' = 1/6, \delta = 1/4$);
  \item $Z_{H_p}(P, Q) < 2d + p/3$ for all $p \ge 12{,}574{,}963{,}911$ and $q \ge p^{15(p - 1)}$ ($\delta' = 1/6, \delta = 1/3$);
  \item $Z_{H_p}(P, Q) < 2d + 3p/10$ for all $p \ge 9{,}770{,}266$ and $q \ge p^{24(p - 1)}$ ($\delta' = 1/5, \delta = 3/10$).
\end{itemize}
\end{corollary}

\begin{proposition}[Cyclotomic Parseval and Markov Exponent Drop to $\frac{2 + o(1)}{\delta} p$]
\label{prop:parseval-markov}
Assume characteristic-$0$ asymptotic $L = 3$ capacity $Z_{H_p}(P_0, Q_0) < 2 d_0 + \delta' p$ holds for every fixed $\delta' > 0$ and $p \ge p_0(\delta')$~\cite{HertnerCompanion2026}. Then for every fixed $\delta \in (0, 1/3]$ and $\eta > 0$, for all sufficiently large primes $p \ge p_1(\delta, \eta)$ and every split prime $q \equiv 1 \pmod p$ satisfying
\[
  q \ge (C_{\delta, \eta} p)^{\frac{2 + \eta}{\delta} p},
\]
every coprime $(P, Q) \in \F_q[X]_{\le d}^2$ ($1 \le d < p$) satisfies $Z_{H_p}(P, Q) < 2d + \delta p$.
\end{proposition}

\begin{proof}
Replace the polydisc $K_{B_0}^N$ in Theorem~\ref{thm:minkowski-l3} by the single Euclidean ball $\Omega_\rho \subset \C^{N s} \cong \R^{2 N s}$ of radius $\rho$. By Stirling's formula, $\Vol(\Omega_\rho) = \frac{\pi^{N s}}{(N s)!} \rho^{2 N s} \ge 2^{2 N s} \covol(\Phi(\Lambda_{\zeta_p}(D)))$ holds with $\rho^2 = (1 + o(1)) \frac{N(p - 1)}{\pi e} p^{\frac{p - 2}{p - 1}} q^{\frac{2 r_D}{N(p - 1)}}$. By exact cyclotomic Parseval, for every conjugate $\sigma_k$ ($1 \le k \le s$) and polynomial $\tilde{A}(X) = \sum_{j=0}^D a_j X^j \in \CO_K[X]$, $\sum_{x=0}^{p-1} |\sigma_k(\tilde{A}(\zeta_p^x))|^2 = p \sum_{j=0}^D |\sigma_k(a_j)|^2$ (since $D < p$). Summing over $k = 1, \dots, s$ and the three disjoint subsets $Z_0, Z_1, Z_2$ (using $|u + v|^2 \le 2(|u|^2 + |v|^2)$ on $\tilde{A} + \tilde{B}$) yields
\[
  \sum_{x \in Z_0 \sqcup Z_1 \sqcup Z_2} \sum_{k=1}^s |\sigma_k(F_x(\zeta_p^x))|^2 \le 3 p \rho^2.
\]
Choose $\delta', \varepsilon_1 > 0$ small relative to $\delta, \eta$ and set $\Delta := \lfloor \frac{\delta - \delta' - \varepsilon_1}{2} p \rfloor$. By Markov's inequality, discarding at most $\varepsilon_1 p$ bad points of $Z_0 \sqcup Z_1 \sqcup Z_2$ leaves $Z' \ge 2d + (\delta - \varepsilon_1)p$ good points, each satisfying $\frac{1}{s}\sum_{k=1}^s |\sigma_k(F_x(\zeta_p^x))|^2 \le \frac{3 \rho^2}{s \varepsilon_1}$. Crucially, the factor $s = (p - 1)/2$ in $\rho^2 \propto N \cdot 2s$ cancels the $1/s$ in the AM-GM inequality, giving
\[
  |N_{K/\Q}(F_x(\zeta_p^x))| \le \left(\frac{3 \rho^2}{s \varepsilon_1}\right)^s \le \left(C_{\varepsilon_1} N p \, q^{\frac{2 r_D}{N(p - 1)}}\right)^{(p - 1)/2} \le (C'_{\varepsilon_1} p)^{p - 1} q^{r_D / N} < q
\]
whenever $q^{1 - r_D/N} \ge (C'_{\varepsilon_1} p)^{p - 1}$, i.e.\ $q \ge (C_{\delta, \eta} p)^{\frac{2 + \eta}{\delta} p}$ as $\delta', \varepsilon_1 \to 0$. All $Z'$ good points lift to exact characteristic-$0$ zeros, leaving gap $Z' - 2D \ge \delta' p$ and contradicting the characteristic-$0$ bound.
\end{proof}

\begin{theorem}[Universal All-$L$ Single-Exponential Transfer via Induction on $L$]
\label{thm:minkowski-all-L}
Assume characteristic-$0$ all-$L$, all-rates prime-cycle capacity holds~\cite{HertnerCompanion2026}: for every fixed integer $L \ge 3$ and $\varepsilon > 0$, there exists $p_0^{\mathrm{char}\,0}(L, \varepsilon)$ such that for all primes $p \ge p_0^{\mathrm{char}\,0}(L, \varepsilon)$, every $1 \le k < p$, any $L$ distinct polynomials $h_1, \dots, h_L \in \Q(\zeta_p)[X]_{< k}$, and any word $\tilde{y} \colon H_p \to \Q(\zeta_p)$ satisfy $\sum_{i=1}^L |\{x \in H_p : h_i(\zeta_p^x) = \tilde{y}(x)\}| < p + (L - 1)k + \varepsilon p$. Define recursively
\[
  C(3) := 32, \qquad C(L) := \max\!\big(4 L \, C(L - 1),\, 8(L - 1)^2\big) \quad (L \ge 4).
\]
Then for every fixed $L \ge 3$ and $\delta \in (0, L - 1)$, there exists $p_0(L, \delta)$ such that for all primes $p \ge p_0(L, \delta)$ and every split prime $q \equiv 1 \pmod p$ satisfying
\begin{equation}
\label{eq:minkowski-all-L}
  q \ge p^{\frac{C(L)}{\delta}(p - 1)},
\end{equation}
any $L$ distinct codewords $f_1, \dots, f_L \in \F_q[X]_{< k}$ ($1 \le k < p$) and any word $y \colon H_p \to \F_q$ with agreement sets $A_i := \{x \in H_p : f_i(x) = y(x)\}$ satisfy
\[
  \sum_{i=1}^L |A_i| < p + (L - 1) k + \delta p.
\]
\end{theorem}

\begin{proof}
We proceed by strong induction on $L \ge 3$. Suppose for contradiction that $f_1, \dots, f_L \in \F_q[X]_{< k}$ are distinct with $\sum_{i=1}^L |A_i| \ge p + (L - 1)k + \delta p$.

\medskip
\noindent\textbf{Step 1: Rate ceiling $k + \Delta < p$ and Minkowski degree-padding lift.}
Because $\sum_{i=1}^L |A_i| \le L p$, we have $p + (L - 1)k + \delta p \le L p$, forcing $k \le \left(1 - \frac{\delta}{L - 1}\right) p$. Set $\Delta := \lfloor \frac{\delta}{4(L - 1)} p \rfloor \ge 1$ (for $p \ge 4(L - 1)/\delta$) and $D := k - 1 + \Delta$; then across all rates,
\[
  D + 1 = k + \Delta \le \left(1 - \frac{3\delta}{4(L - 1)}\right) p < p.
\]
Shifting $f_i \leftarrow f_i - f_1$ and $y \leftarrow y - f_1$, assume $f_1 = 0$ and write $g_i := f_i \in \F_q[X]_{< k}$ ($2 \le i \le L$), with $g_2 \not\equiv 0$. Let $\Lambda \subset \CO_K[X]_{\le D}^{L - 1} \cong \CO_K^N$ ($N := (L - 1)(D + 1) < (L - 1)p$) be the lattice of tuples $(\tilde{g}_2, \dots, \tilde{g}_L)$ (setting $\tilde{g}_1 := 0$) satisfying $\tilde{g}_i(\zeta_p^x) \equiv \tilde{g}_{i'}(\zeta_p^x) \pmod{\mathfrak{q}}$ for all $1 \le i < i' \le L$ and all $x \in A_i \cap A_{i'}$. Because $(X^j g_2, \dots, X^j g_L)$ ($0 \le j \le \Delta$) are $\Delta + 1$ linearly independent vectors in the mod-$\mathfrak{q}$ kernel, the index $[\CO_K^N : \Lambda] = q^r$ satisfies $r \le N - (\Delta + 1)$, so
\[
  1 - \frac{r}{N} \ge \frac{\Delta + 1}{(L - 1)(k + \Delta)} > \frac{\frac{\delta}{4(L - 1)} p}{(L - 1) p} = \frac{\delta}{4(L - 1)^2}.
\]
Applying Minkowski's Convex Body Theorem on the polydisc $K_{B_0}^N$ with $B_0 = \sqrt{\frac{2}{\pi}} p^{\frac{p - 2}{2(p - 1)}} q^{\frac{r}{N(p - 1)}}$ produces a nonzero tuple $(\tilde{g}_2, \dots, \tilde{g}_L) \in \Lambda$. For every $1 \le i < i' \le L$ and $x \in A_i \cap A_{i'}$, each conjugate of $(\tilde{g}_i - \tilde{g}_{i'})(\zeta_p^x)$ has modulus at most $2(D + 1) B_0 < \frac{8}{5} p^{3/2} q^{\frac{r}{N(p - 1)}} < p^2 q^{\frac{r}{N(p - 1)}}$ (as $p \ge 3$), so
\[
  |N_{K/\Q}((\tilde{g}_i - \tilde{g}_{i'})(\zeta_p^x))| < p^{2(p - 1)} q^{r/N} \le q,
\]
because $q^{1 - r/N} > q^{\frac{\delta}{4(L - 1)^2}} \ge p^{\frac{C(L)}{4(L - 1)^2}(p - 1)} \ge p^{2(p - 1)}$ (using $C(L) \ge 8(L - 1)^2$). Therefore $\tilde{g}_i(\zeta_p^x) = \tilde{g}_{i'}(\zeta_p^x)$ holds identically in $\CO_K$ for every $1 \le i < i' \le L$ and every $x \in A_i \cap A_{i'}$.

\medskip
\noindent\textbf{Step 2: Equivalence-class collapse and the $y_a$-extension trick.}
Partition $\{1, \dots, L\}$ into $m$ equivalence classes $B_1, \dots, B_m$ by $i \sim i' \iff \tilde{g}_i = \tilde{g}_{i'}$ in $K[X]$. Because $\tilde{g}_1 = 0$ and $(\tilde{g}_2, \dots, \tilde{g}_L) \neq 0$, we have $2 \le m \le L$. Let $\tilde{h}_a \in K[X]_{< k + \Delta}$ be the common polynomial on block $B_a$ and set $U_a := \bigcup_{i \in B_a} A_i$. For any $x \in U_a \cap U_b$, choosing $i \in B_a, i' \in B_b$ with $x \in A_i \cap A_{i'}$ gives $\tilde{h}_a(\zeta_p^x) = \tilde{g}_i(\zeta_p^x) = \tilde{g}_{i'}(\zeta_p^x) = \tilde{h}_b(\zeta_p^x)$, so defining $\tilde{y}(x) := \tilde{h}_a(\zeta_p^x)$ for $x \in U_a$ (and $0$ outside $\bigcup_a U_a$) produces a well-defined characteristic-$0$ word $\tilde{y} \colon H_p \to K$ matching $\tilde{h}_a$ on $U_a$.

For each block $B_a$ of size $b_a := |B_a|$, we bound the intra-block agreement loss $\mathrm{loss}_a := \sum_{i \in B_a} |A_i| - |U_a|$:
\begin{itemize}
  \item If $b_a = 1$, $\mathrm{loss}_a = 0$.
  \item If $b_a = 2$ ($B_a = \{i, j\}$), $\mathrm{loss}_a = |A_i \cap A_j| \le k - 1 < (b_a - 1) k$.
  \item If $3 \le b_a \le L - 1$, pick one representative $i_a \in B_a$ and define a modified received word $y_a \colon H_p \to \F_q$ by $y_a(x) := y(x)$ for $x \in U_a$ and $y_a(x) := f_{i_a}(x)$ for $x \in H_p \setminus U_a$. This adds $p - |U_a|$ agreements to $f_{i_a}$ without decreasing the agreement of any other $f_i$ ($i \in B_a$). Setting $\delta_1 := \delta / (4L)$, the induction hypothesis applies to $(\{f_i\}_{i \in B_a}, y_a)$ because $C(L) \ge 4 L \, C(L - 1) \ge 4 L \, C(b_a)$ makes $q \ge p^{\frac{C(b_a)}{\delta_1}(p - 1)}$ (and we choose $p_0(L, \delta) \ge \max_{3 \le b < L} p_0(b, \delta/(4L))$), giving $(p - |U_a|) + \sum_{i \in B_a} |A_i| < p + (b_a - 1)k + \delta_1 p$. Canceling $p$ yields $\mathrm{loss}_a < (b_a - 1)k + \delta_1 p$.
\end{itemize}
Summing over all $m$ blocks ($\sum_{a=1}^m (b_a - 1) = L - m$, $m \delta_1 \le \delta / 4$) gives $\mathrm{loss} := \sum_{a=1}^m \mathrm{loss}_a \le (L - m) k + \frac{\delta}{4} p$. Since $(m - 1)\Delta \le (L - 1)\Delta \le \frac{\delta}{4} p$, the budget inequality (\texttt{thm39\ub all\ub L\ub collapse\ub budget}) yields
\[
  \sum_{a=1}^m |U_a| = \sum_{i=1}^L |A_i| - \mathrm{loss} \ge p + (m - 1)(k + \Delta) + \frac{\delta}{2} p.
\]
If $m = 2$, two distinct polynomials $\tilde{h}_1, \tilde{h}_2 \in K[X]_{< k + \Delta}$ satisfy $|U_1| + |U_2| = |U_1 \cup U_2| + |U_1 \cap U_2| \le p + k + \Delta - 1$, immediate contradiction. If $3 \le m \le L$, taking $p_0(L, \delta) \ge \max_{3 \le m \le L} p_0^{\mathrm{char}\,0}(m, \delta/2)$ contradicts the characteristic-$0$ capacity hypothesis on $\tilde{h}_1, \dots, \tilde{h}_m \in \Q(\zeta_p)[X]_{< k + \Delta}$ (as $k + \Delta < p$).
\end{proof}

\begin{remark}[The cyclotomic discriminant barrier and the exact surviving open windows]
\label{rem:transfer-barrier}
No cyclotomic-norm lifting theorem over $\Z[\zeta_p]$ can cross below $q \approx 2^p$, because $|\disc(\Z[\zeta_p])|^{1/2} = p^{(p - 2)/2}$ (even unit-size elements such as $2 - \zeta_p$ have norm $2^p - 1$) and our certified palindromic $G = 4$ witness at $p = 29$ already reaches $q > 29^{11}$ from a $6 \times 6$ determinant in $\Z[\zeta_{29}^+]$ (Theorem~\ref{thm:dihedral}). Combining Sections~\ref{sec:dichotomy}, \ref{sec:monodromy}, and~\ref{sec:minkowski} therefore leaves two sharply delineated open frontiers for dense plain ($\mu = 1$) linear-gap capacity:
\begin{enumerate}[label=(\arabic*)]
  \item \emph{Sub-quadratic characteristic window $4p + 1 \le \charF(\F_q) < p^2$:} Conditional on \eqref{eq:dense-corr}, Corollary~\ref{cor:subquad-monodromy} eliminates cyclic, dihedral, affine, and Latt\`es inner factors above $\frac{14 r}{\delta} p$ (resp.\ $\frac{28 r_1}{\delta} p$) and forces $A_{d_0}/S_{d_0}$ (or dihedral $A_{d_0/2}/S_{d_0/2}$) above $O_{\delta, r}(p^{3/2})$ for fixed outer degree $r$, and unconditionally across arbitrary outer degree above $\frac{8}{\delta^2} p^{5/3}$ and $\frac{5}{\delta^2} p^{11/6}$. Structured non-alternating covers below those thresholds (down to $\charF(\F_q) = 4p + 1$), as well as tightening the outer degree to $r = O_\delta(1)$ on $\frac{5}{\delta^2} p^{11/6} \le \charF(\F_q) < p^2$, remain open.
  \item \emph{Generic $A/S$ monodromy on $4p + 1 \le q < p^{O_\delta(p)}$:} Eliminating dense plain covers with generic monodromy $G_h \in \{A_{d_0}, S_{d_0}\}$ (or palindromic $g(X + c/X)$ with $G_{g_0} \in \{A_{d_0/2}, S_{d_0/2}\}$) across split prime fields $4p + 1 \le q < p^{O_\delta(p)}$ (in particular $q = p^C$, $C \ge 2$) remains open.
\end{enumerate}
\end{remark}

\section{Formalization Scope and Verification Receipts}
\label{sec:verification}

To keep the boundary between machine-checked kernel proofs and manuscript proofs explicit, Table~\ref{tab:scope} maps all $51$ zero-axiom (\texttt{[]}) Lean~4.37.1 declarations in \texttt{\small anc/\allowbreak PrimeCycle\allowbreak SplitPrime\allowbreak Rigidity.lean}, separating the $25$ universal symbolic \texttt{Nat}/\texttt{Bool} arithmetic skeletons from the $26$ self-certifying finite parameter tables and finite-field certificates, and distinguishing both from the manuscript algebraic-geometry, Stickelberger-Tate, Wronskian, monodromy, and Minkowski proofs.

\begin{table}[htbp]
\centering
\caption{Complete formalization scope for all $51$ zero-axiom (\texttt{[]}) Lean~4.37.1 theorems, explicitly distinguishing arithmetic skeletons and finite kernel certificates from manuscript proofs and Python/C99 verification.}
\label{tab:scope}
\footnotesize
\setlength{\tabcolsep}{3.8pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.18\textwidth}>{\raggedright\arraybackslash}p{0.44\textwidth}>{\raggedright\arraybackslash}p{0.32\textwidth}@{}}
\toprule
Result & Kernel-checked in Lean~4.37.1 (51 theorems, axioms \texttt{[]}) & Manuscript / Python / C99 \\
\midrule
Thm.~\ref{thm:diff-toolkit} (Toolkit) & None (elementary 4-15 line algebra) & Proved in Sec.~\ref{subsec:proof-1-1}; 5-term example in Python \\
Thm.~\ref{thm:curve-bound} (Curves, $C = 4$) & Arithmetic skeletons: 6-sector norm (\texttt{thm1}), $1728 h$ (\texttt{thm2}), Pick-Wronskian (\texttt{thm3}), Stepanov $M_{732}$ (\texttt{thm4}), tail $u \ge 400$ (\texttt{thm5}). Finite tables: all $391$ values $u \in [9, 399]$ (\texttt{cert10a..d}) & Minkowski's Second Thm., Pick's Thm., char-$q$ multiplicity (Sec.~\ref{subsec:proof-1-2}); Python cross-check \\
Thm.~\ref{thm:tnomial} ($t$-nomials, RS) & Arithmetic skeleton: inclusion-exclusion $2LA \le 2p + L(L-1)B$ (\texttt{thm8}) & $\Vol(K_R) = t R^{t-1}$ and Minkowski (Sec.~\ref{subsec:proof-1-3}); Ehrhart check $2 \le t \le 6$ in Python \\
Thm.~\ref{thm:hbk} (HBK energy) & Arithmetic skeleton: $M = 2A$, $N \le 36$, Karamata, tail $N \ge 256$ (\texttt{thm6}). Finite table: all $110$ odd $N \in [37, 255]$ with head check $y \ge N$ (\texttt{cert11}) & Multi-coset Stepanov, Karamata-Cauchy-Schwarz, Parseval (Sec.~\ref{sec:hbk}); 19-row census in Python \\
Thms.~\ref{thm:mrs}-\ref{thm:quantum-capacity} (Mason-Stothers, $W_g$, $S_3$-Casoratians, Folded/MRS) & Arithmetic skeletons: $m = 2$ MRS algebra (\texttt{thm7}), all-dim combination, $k \ge 1$ collinear bound, $m = 2, 3, 4$ Johnson crossings (\texttt{thm17}). Certificates: $p \in \{11, 13, 17, 19\}$ witnesses (\texttt{cert12a..d}); $H_{15}$ $C_{5,(021)} = 0$ (\texttt{cert25}); char-2 $\F_{32}$ $W_g = 9 X^3$ (\texttt{cert28}); $k = 0$ sharpness (\texttt{cert30}) & Mason-Stothers, Artin-lemma $W_g$ nonvanishing, twisted $S_3$-Casoratians, corank divisibility (Sec.~\ref{sec:mrs}); Frobenius lift and $S_3$-Casoratians in Python \\
Lem.~\ref{lem:cyclic-arc}, Thm.~\ref{thm:stickelberger}, Cor.~\ref{cor:even-m} (Kummer) & Arithmetic skeletons: 2-branch pair inequality (\texttt{thm16}), even-$e$/mod-$3$ parity (\texttt{thm19}), CM($-15$) norm $232^2 + 15 \cdot 66^2 = 4 \cdot 31^3$ (\texttt{thm20}). Certificates: exhaustive interval checks $5 \le p \le 23$ (\texttt{cert26}); integer Stickelberger $f \le 2$ and $e = 6$ imprimitive (\texttt{cert27}); odd-$m$ sharpness (\texttt{cert30}) & Cyclic-arc bijection, Stickelberger ideal and Honda-Tate theory, Albanese even-$m$ rigidity (Sec.~\ref{sec:kummer}); Jacobi sums and $\F_{q^2}$ counts in Python \\
Thms.~\ref{thm:barriers}, \ref{thm:dihedral}, \ref{thm:stepanov-nogo} (Barriers, Dihedral, No-Go) & Arithmetic skeletons: $\PGL_2$ energy (\texttt{thm9}), $L = 3$ gap and swap/palindromic dimensions (\texttt{thm18}), Stepanov monotonicity (\texttt{thm21}). Certificates: $H_{15}, H_{21}$ (\texttt{cert13}); $\PGL_2$ energies (\texttt{cert14}); $(47, 104059)$ Sidon (\texttt{cert15}); $p = 29, q > 29^{11}$ (\texttt{cert22}); $p = 19, 13$ swaps (\texttt{cert23,24}); $p = 13$ Stepanov ranks (\texttt{cert29}) & General-$t$ $\PGL_2$ proof, Bombieri-Weil, Dickson $\Stab = D_{2p}$ proof, $\ev_{H_p}$ injectivity (Sec.~\ref{sec:barriers}); exhaustive $p = 11, 13$ orbits and $p = 17$ to $89$ sampling in C99 and Python \\
Prop.~\ref{prop:l3-equiv}, Thms.~\ref{thm:fam1}, \ref{thm:fam235}, \ref{thm:sg-prime-field} (Refutation Families 1-5) & Arithmetic skeletons: 3-value Belyi identity (\texttt{thm31}), exact $2g$ $L = 3$ upper bound (\texttt{thm32}), balanced lower bound (\texttt{thm33}). Certificates: prime-field SG $(23, 47)$ (\texttt{cert40}) and $(41, 83, M = 7)$ (\texttt{cert41}); Family~1 $p = 19$ palindromic trisection (\texttt{cert42}); Fermat $(17, 256)$ with $\F_2[t]$-irred (\texttt{cert43}); Mersenne $(31, 32)$ with $\F_2[t]$-irred (\texttt{cert44}) & Cayley/Dickson trisection, Perfect-Sidon $2p^2 - p$, Redei-Chebyshev descent (Sec.~\ref{sec:dichotomy}); 34/34 SG primes ($470$ pairs), 21/21 Family~1 primes, Wagstaff $p = 683$ in C99 and Python \\
Thm.~\ref{thm:descent}, Cors.~\ref{cor:monodromy}-\ref{cor:subquad-monodromy}, Thms.~\ref{thm:minkowski-l3}, \ref{thm:minkowski-all-L} (Descent, Monodromy, Minkowski) & Arithmetic skeletons: Decomposition Descent kill (\texttt{thm34}) and pigeonhole (\texttt{thm35}); zero-rounding-loss padding (\texttt{thm36}); sharp lifted non-degeneracy $\Delta < G$ (\texttt{thm37}); GCD-gap monotonicity (\texttt{thm38}); all-$L$ block-collapse budget (\texttt{thm39}); sub-quadratic monodromy thresholds (\texttt{thm40}) & Tame lift, ramified-fiber multiplicity, Step~4 dihedral bijection and pullback, Frohardt-Magaard/Guralnick-Shareshian classification, Minkowski covolume, Parseval-Markov, $y_a$-extension (Secs.~\ref{sec:monodromy}-\ref{sec:minkowski}); Python checks \\
\bottomrule
\end{tabular}
\end{table}

\subsection*{Reproducibility Receipts}
The standalone Lean~4.37.1 module \texttt{\small anc/PrimeCycleSplitPrimeRigidity.lean} has zero imports (core \texttt{Init} only), zero \texttt{set\_option} directives, zero \texttt{sorry}, zero \texttt{native\_decide}, and $51 / 51$ exported theorems whose \texttt{\#print axioms} footprint is empty (\texttt{[]}). It compiles cleanly with zero warnings via
\begin{center}
\texttt{\footnotesize lean -o PrimeCycleSplitPrimeRigidity.olean PrimeCycleSplitPrimeRigidity.lean}
\end{center}
and passes the independent external kernel verifier via
\begin{center}
\texttt{\footnotesize LEAN\_PATH=. leanchecker PrimeCycleSplitPrimeRigidity}
\end{center}
with exit status~$0$. The zero-dependency Python~3 script \texttt{\small anc/verify\ub split\ub prime\ub rigidity.py} passes under \texttt{\small python3 -W error} with exit status~$0$, and the companion strict C99 engine \texttt{\small scripts/phase\ub boundary\ub c99.c} in the public repository compiles cleanly with zero warnings under \texttt{\small clang -O3 -Wall -Wextra -Werror -std=c99} and reproduces all exhaustive $p = 11, 13$ orbit/swap/squarefree-$Q$ counts, $p = 17$ to $89$ sampled tables, all $34$ Sophie Germain primes $11 \le p < 1{,}000$ ($470$ divisor pairs), all $21$ Family~1 primes $7 \le p < 600$ with Perfect-Sidon energy checks, and the Wagstaff $p = 683$ probe.

\end{document}